\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{longtable}
\usepackage{booktabs}
\usepackage{needspace}
\newcommand{\versiondate}{December 22, 2026}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Ball quotients and abc inequalities for points on the line},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \versiondate},
  pdfkeywords={Vojta's conjecture, heights, configurations of points, moduli of pointed rational curves, ball quotients, Deligne-Mostow}
}
\usepackage[nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{corollaryA}{Corollary A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{corollaryB}{Corollary B}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Mbar}{\overline{M}_{0,5}}
\newcommand{\Rs}{R_5^{*}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}

\title[Ball quotients and $abc$ inequalities for points on the line]{Ball quotients and $abc$ inequalities for points on the line}
\author{Dakota Charles Baker}
\subjclass[2020]{Primary 11G50; Secondary 11J97, 14G40, 14H10, 22E40}
\keywords{Vojta's conjecture, heights, configurations of points, moduli of pointed rational curves, ball quotients, Deligne--Mostow}

\begin{document}

\begin{abstract}
For five distinct points on the projective line over a number field $K$, let $H$
be one tenth of the sum of the logarithmic heights of the five cross-ratios.
Let $\Rs$ count, with logarithmic weights, the finite places where some cross-ratio
meets $0$, $1$ or $\infty$ to an order not divisible by $5$.  In bounded degree
we prove $(2-\varepsilon)H\le d(K)+\tfrac45\Rs+O(1)$, where $d(K)$ is the
logarithmic root discriminant.  The slope improves to $3-\varepsilon$ off a
proper Zariski-closed subset of $M_{0,5}$.  For degree bounds at least two,
the coefficient $4/5$ is optimal in both inequalities.  An explicit elliptic Belyi map gives
witnesses over $\Q(\sqrt{70})$.  The corresponding fixed-field ceiling
coefficients are $2/5$ and $4/15$, with an arbitrarily small loss, and at the
exact slopes $2$ and $3$ the deficit can grow at least logarithmically in $H$.
The upper bound applies Vojta's inequality for algebraic points of bounded
degree, as proved by OpenAI (2026), to the degree-$5^5$ covering obtained by
extracting fifth roots of the units of $M_{0,5}$.  The cover is Hirzebruch's compact
ball quotient for the complete quadrilateral.

For $N\ge4$ and rational weights $\mu_i\in(0,1)$ summing to $2$, the
same slope $2-\varepsilon$ bounds the height $H_\mu$ in terms of $d(K)$ and
the angular defect $J_\mu$.  This defect charges a contact of order $a$
with a boundary divisor of cone angle $2\pi\alpha$ by $(1-a\alpha)_+$, with
the largest charge used at each place.  The slope is $N-2-\varepsilon$
off a proper Zariski-closed subset.  The logarithmic height inequality
used here is derived by a covering argument from the empty-boundary case
of Vojta's inequality.  We give ceilings and compute geometric invariants
for the $94$ weight systems satisfying $\Sigma$INT found in a computer
search, included as ancillary files, with $5\le N\le20$ and least common
denominator $m\le400$.
For the filtered radical at weights $(1,5,7,7)/10$,
the optimal fixed-field ceiling coefficient is $1/5$.  For the two
Deligne--Mostow systems $(2,3,3,3,9)/10$ and $(3,3,3,3,8)/10$,
the fixed-field ceiling improves from $9/20$ to $27/80$.
\end{abstract}

\maketitle

\begin{center}
\small Version 3 (\versiondate)
\end{center}

\begin{quote}
\small Version~1 appeared on December~16, 2026 under the title
\emph{abc ceilings for weighted points on the line}.  In Version~2
(December~21, 2026) the configurations in Theorem~B come from an explicit
elliptic Belyi map, with witnesses over $\Q(\sqrt{70})$ and error term
$O(1)$; Version~1 obtained them over an unspecified number field, from a
Belyi map given by the Riemann existence theorem, with error term
$O(H^{1/2}+1)$.  Theorem~D, Corollary~B and
Theorems~\ref{thm:four-weights} and~\ref{thm:two-rows} were new in
Version~2.  Version~3 adds the computer search of
\Cref{ss:DM-results} as ancillary files, with a description of the
search, precise references for several cited results, including
resolution of singularities, and a proof of the vertex description used
in \Cref{lem:coupling}, with short justifications at four other places in
the text.  No statement is changed.
\end{quote}

\section{Introduction}
\label{sec:intro}

\subsection{Five points}
Let $K$ be a number field.  For a finite place $v$ of $K$ we write $v\colon
K^\times\to\Z$ for the normalized valuation, $Nv$ for the norm of $v$ and
$\lambda_v=\log Nv/[K:\Q]$.  We write
\[
d(K)=\frac{\log|\Disc K|}{[K:\Q]}
\]
for the logarithmic root discriminant and $h\colon\PP^1(\Qbar)\to\R_{\ge0}$ for the
absolute logarithmic Weil height.  For $t\in K\smallsetminus\{0,1\}$ and a finite
place $v$ of $K$ put
\begin{equation}\label{eq:contact}
c_v(t)=\max\{0,\ v(t),\ v(1-t),\ -v(t)\}.
\end{equation}
At most one of $v(t)$, $v(1-t)$, $-v(t)$ is positive, so $c_v(t)$ is the order of
contact at $v$ of the point $t$ with the set $\{0,1,\infty\}$.  The function $c_v$ is
invariant under $t\mapsto 1-t$ and $t\mapsto 1/t$, hence under the group of six
M\"obius transformations permuting $\{0,1,\infty\}$.

A \emph{configuration} over $K$ is an ordered quintuple $P=(p_1,\dots,p_5)$ of
distinct points of $\PP^1(K)$.  For $m\in\{1,\dots,5\}$ let $i<j<k<l$ be the other
four indices, let $g\in\mathrm{PGL}_2(K)$ be the M\"obius transformation with
$g(p_i)=0$, $g(p_j)=1$, $g(p_k)=\infty$, and put $t_m(P)=g(p_l)$, the cross-ratio of
the four points other than $p_m$.  Thus $t_m(P)\in K\smallsetminus\{0,1\}$.  We put
\begin{equation}\label{eq:H-R}
H(P)=\frac1{10}\sum_{m=1}^5 h\bigl(t_m(P)\bigr),\qquad
\Rs(P)=\sum_{v\in S_5(P)}\lambda_v,
\end{equation}
where $S_5(P)$ is the set of finite places $v$ of $K$ such that $c_v(t_m(P))$ is not
divisible by $5$ for some $m$.  Both quantities depend only on the orbit of $P$
under $\mathrm{PGL}_2(K)$, that is, on the point of the moduli surface $M_{0,5}$
defined by $P$.  A different choice of the order of the four points in the definition
of $t_m$ replaces $t_m$ by its image under one of the six M\"obius transformations
above; this does not change $c_v(t_m)$, and it changes $h(t_m)$ by at most $\log 2$.
The quantity $\Rs(P)$ depends on $K$: over an extension of $K$ in which $v$ is
ramified with index divisible by $5$, every contact order above $v$ becomes divisible
by~$5$.

For four points the configuration is determined by one cross-ratio $t$, and Vojta's
conjecture for $\PP^1$ and the divisor $[0]+[1]+[\infty]$ predicts the abc inequality
$h(t)\le(1+\varepsilon)\bigl(d(K)+\sum_{c_v(t)>0}\lambda_v\bigr)+O(1)$ for $t$ of bounded
degree.  Theorem~A is an inequality of the same shape for five points: the height of the
configuration is bounded by the root discriminant and a count of the places at which the
configuration degenerates, and the count $\Rs$ omits the places at which every contact
order is divisible by $5$.

\begin{theoremA}
Let $b\ge1$ be an integer and $\varepsilon>0$.  There are a constant
$C=C(\varepsilon,b)$ and a proper Zariski-closed subset $Z=Z(\varepsilon,b)$ of
$M_{0,5}$ such that for every number field $K$ with $[K:\Q]\le b$ and every
configuration $P$ of five distinct points of $\PP^1(K)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(2-\varepsilon)\,H(P)\le d(K)+\tfrac45\,\Rs(P)+C$;
\item if the point of $M_{0,5}$ defined by $P$ does not lie in $Z$, then
$(3-\varepsilon)\,H(P)\le d(K)+\tfrac45\,\Rs(P)+C$.
\end{enumerate}
\end{theoremA}

The proof gives no explicit value of $C$ and no explicit description of $Z$; both
depend on $\varepsilon$ and $b$.  The set $Z$ can be taken to be defined over $\Q$
(\Cref{ss:proofA}), and the same holds for the exceptional set in Theorem~C(b)
(\Cref{ss:descent}).  Taking $b=[K:\Q]$ for a fixed field $K$ we obtain:

\begin{corollaryA}
Let $K$ be a number field and $\varepsilon>0$.  There is a constant $C'=C'(\varepsilon,K)$
such that $H(P)\le\bigl(\tfrac25+\varepsilon\bigr)\Rs(P)+C'$ for every configuration $P$ of
five distinct points of $\PP^1(K)$.
\end{corollaryA}

For each degree bound $b\ge2$, both bounds in Theorem~A have
sharp radical coefficient $4/5$ with the stated $\varepsilon$ loss.

A fixed-field ceiling coefficient $a$ means that for every number
field $K$ and every $\eta>0$ one has
$H\le(a+\eta)\Rs+O_{K,\eta}(1)$ on the indicated locus.
In the generic assertion the proper closed exceptional set may depend
on $K$ and $\eta$.  Optimality refers to the infimum of such $a$.

\begin{theoremB}
Over $K_0=\Q(\sqrt{70})$ there is an explicit sequence of configurations
$P_n$ of five distinct points for which
\[
H(P_n)\longrightarrow\infty,\qquad \Rs(P_n)\le\tfrac52 H(P_n)+O(1).
\]
For each degree bound $b\ge2$, the coefficient $4/5$ in Theorem~A(a)
is optimal with the stated $\varepsilon$ loss.  The optimal all-points
fixed-field ceiling coefficient for $H$ in terms of $\Rs$ is $2/5$,
with an arbitrarily small loss, and is witnessed over $K_0$.
\end{theoremB}

\begin{theoremD}
For every $c<4/5$ there is an $\varepsilon>0$ such that for every proper
Zariski-closed subset $Z$ of $M_{0,5}$ and every $C$, there is a
configuration $P$ over $K_0=\Q(\sqrt{70})$ outside $Z$ with
\[
(3-\varepsilon)H(P)>d(K_0)+c\Rs(P)+C .
\]
Consequently the coefficient $4/5$ in Theorem~A(b) is optimal for
every degree bound $b\ge2$, with the stated $\varepsilon$ loss and with
$Z$ allowed to depend on $\varepsilon$.  The optimal generic
fixed-field ceiling coefficient for $H$ in terms of $\Rs$ is $4/15$,
with an arbitrarily small loss, and is witnessed over $K_0$.
\end{theoremD}

\begin{corollaryB}
Over $K_0$ the deficit $2H-\tfrac45\Rs$ is at least
$\tfrac25\log H-O(1)$ along a sequence with unbounded height.  For every proper
Zariski-closed subset of $M_{0,5}$ there is a sequence outside it,
also over $K_0$ and of unbounded height, on which
$3H-\tfrac45\Rs$ is at least $\tfrac25\log H-O(1)$.
In particular, the exact slopes $2$ and $3$ admit neither a bounded
error nor an $o(\log H)$ error in the respective assertions.
\end{corollaryB}

The configurations in Theorem~B have the form $(0,1,\infty,t,1-t)$.
For Theorem~D the last point is a rational parameter $u$ chosen after the
exceptional set.  In both families $t$ is obtained from multiples of a
point of infinite order on an elliptic curve by a degree-six Belyi map
with profile $(5,1)$ over each of $0,1,\infty$.  The obstruction in
Theorem~B also forces the exceptional set of Theorem~A(b), for $b\ge2$
and $\varepsilon<1$, to contain the harmonic curve
$(0,1,\infty,t,1-t)$ (\Cref{rem:consequences}).

\subsection{The ball quotient behind the coefficient}
Let $X=\Mbar$ be the moduli space of stable five-pointed curves of genus zero.  It is
the blow-up of $\PP^2$ at four points in general position, a del Pezzo surface of
degree five, and its boundary $D=X\smallsetminus M_{0,5}$ is the union of ten
smooth rational curves, with $D\sim-2K_X$.  The function $H$ is a Weil height for the
$\Q$-divisor $\tfrac1{10}D\sim-\tfrac15K_X$ (\Cref{lem:height}).

The units of $M_{0,5}$ form, modulo constants, a free abelian group of rank five.
Extracting fifth roots of five unit generators defines a degree-$5^5$ covering
$\pi\colon X'\to X$ over $\Q$, with geometric Galois group $(\Z/5)^5$.
It is unramified over $M_{0,5}$ and branched with index $5$ along
every component of $D$.  We show that $X'$ is smooth, that
\[
K_{X'}\sim_{\Q}3\,\pi^*\bigl(\tfrac1{10}D\bigr),\qquad
c_1^2(X')=9\cdot5^4=3\,c_2(X'),
\]
and hence, by Yau's theorem, that $X'$ is a compact quotient of the complex unit ball
in $\C^2$ (\Cref{prop:cover,prop:ball}).  This surface is the one constructed by
Hirzebruch from the complete quadrilateral with exponent five~\cite[\S\S1--3, arrangement~I and surface $Y_1$, pp.~133--134]{Hirzebruch}, and
the orbifold $(X,\tfrac45D)$ of which it is a smooth covering is the ball-quotient
orbifold attached by Deligne and Mostow~\cite[\S4, Example~1, p.~33, (9.10), (10.18.2), (10.19), (11.4)]{DeligneMostow} to the weights
$(\tfrac25,\tfrac25,\tfrac25,\tfrac25,\tfrac25)$ (\Cref{rem:DM}).

The three numbers in Theorem~A have the following origin.  The coefficient $\tfrac45=1-\tfrac15$
is the normalized tame different contribution at ramification index five.  The points of $X'$
above $P$ are defined over an extension of $K$ whose root discriminant exceeds $d(K)$
by at most $\tfrac45\Rs(P)+O(1)$ (\Cref{lem:lift}).  The coefficient $3$ is the ratio
of $K_{X'}$ to $\pi^*(\frac1{10}D)$, and enters through Vojta's inequality on $X'$.
The coefficient $2$ enters through Vojta's inequality on the curves of the exceptional
set: by the Gauss equation for holomorphic curves in the ball, every curve $B$ on $X'$
satisfies $\deg K_{\widetilde B}\ge 2\deg\pi^*(\tfrac1{10}D)|_{\widetilde B}$, with
equality exactly for totally geodesic curves (\Cref{lem:curves}).  Thus
$\tfrac25=\tfrac45\big/2$, and the sharp family of Theorem~B admits geometric lifts to a totally
geodesic curve on $X'$ (\Cref{rem:geodesic}).

\subsection{Weighted configurations}
\Cref{sec:angular} states the extension of Theorem~A to $N\ge4$ points with rational weights
$\mu=(\mu_1,\dots,\mu_N)$, $0<\mu_i<1$, $\sum\mu_i=2$ (Theorem~C).  The height $H_\mu$ is the
height of the price class $L_\mu$ (a boundary $\Q$-divisor built from the weights,
\Cref{ss:weights}) on $\overline M_{0,N}$, which is the Hodge line of the period map
of Deligne and Mostow (\Cref{lem:L-good}); for $\mu=(\tfrac25)^5$ it is $\tfrac1{10}D$.  A boundary
divisor $D_A$, $A$ the side of mass $\mu_A\le1$, has angle $\alpha_A=1-\mu_A$, and the angular
defect $J_\mu$ charges a contact place with boundary orders $a_{v,A}$ by
$(1-\min_{A:\,a_{v,A}>0}\alpha_Aa_{v,A})_+\lambda_v$.  Other places contribute zero.
Theorem~C gives $(2-\varepsilon)H_\mu\le d(K)+J_\mu+O(1)$ in bounded degree,
the coefficient $s+1-\varepsilon$ outside a proper closed subset of each irreducible
closed subvariety $V\subseteq\overline M_{0,N}\otimes\Qbar$ of dimension $s\ge1$
meeting $M_{0,N}$, and $N-2-\varepsilon$ generically.
No integrality or discreteness condition on $\mu$ is assumed.  Over a fixed field this gives
$H_\mu\le(c(\mu)+\varepsilon)R^*_\mu+O(1)$ with $c(\mu)=\tfrac12(1-h_0(\mu))$ and $R^*_\mu$ an order-filtered
count of the places of contact (\Cref{cor:C}).  In particular the ceiling is $\tfrac12$ for six points of
weight $\tfrac13$ (\Cref{cor:six}) and for $2r$ points of weight $\tfrac1r$ with $r\ge3$
(\Cref{cor:even}).  \Cref{tab:DM} lists the coefficients for the $94$ systems satisfying $\Sigma$INT
found in the search with $5\le N\le20$ and least common denominator $m\le400$
(\Cref{cor:catalogue}).

For the weight system $(1,5,7,7)/10$ the optimal fixed-field ceiling is $1/5$.
For $(2,3,3,3,9)/10$ and $(3,3,3,3,8)/10$ the fixed-field ceiling can be lowered
from $9/20$ to $27/80$ (\Cref{thm:four-weights,thm:two-rows}).

\subsection{Related work}
Vojta's conjecture~\cite[Conjecture~2.1 and the remark following (2.1.1)]{Vojta98} predicts, for a smooth projective variety $Y$ over a
number field, a big divisor $A$ and algebraic points of bounded degree, the inequality
$h_{K_Y}\le d+\varepsilon h_A+O(1)$ outside a proper Zariski-closed subset, $d$ being
the logarithmic root discriminant of the field of definition of the point.
The earlier formulation~\cite[Conjecture~5.2.6]{Vojta87} had a factor
$\dim Y$ on the discriminant term, as Vojta records immediately after
(2.1.1) in~\cite{Vojta98}.  In the convention of that later paper, division
by $[k:\Q]$ gives $d_k(P)/[k:\Q]=d(k(P))-d(k)$, so the fixed base field
contributes only a constant.
For algebraic points of $\PP^1$ of arbitrary degree,
OpenAI~\cite[Theorem~2.1]{OpenAISpectral} bounds, under a balance condition, the
approximation to rational targets at several finite places by absolute
heights, with no error term depending on the degree.
For our upper bounds we apply the empty-boundary case of the
truncated inequality proved in~\cite{OpenAIVojta} (\Cref{thm:vojta})
to fixed varieties and with a fixed degree bound.  Theorem~B of that work
\cite[(1.2)--(1.3)]{OpenAIVojta} formulates a height bound in terms of
pseudo-effective thresholds on resolved subvarieties and applies the
truncated inequality successively on exceptional subvarieties.
Its Theorem~2.3 also counts a prime once across several marked lines.
In Theorem~A the ramification of the cover gives the simultaneous
order-five filter.
Wu and Peng~\cite[Theorem~III and \S9.1, (19)]{WuPeng} derive from the truncated inequality
of~\cite{OpenAIVojta} a bounded-degree height estimate for smooth projective
orbifold pairs of log general type with simple normal crossings boundary,
with coefficient one on the logarithmic root discriminant and a defect term
at the places where a contact condition fails; they work with general
orbifold pairs and do not consider moduli of weighted points on the line.
Their estimate overlaps our arithmetic step (\Cref{prop:logvojta}); it does
not give the slopes of Theorems~A and~C, which come from the geometry of the
complex ball, or the optimality results of Theorems~B and~D and Corollary~B.
Pasten~\cite[Theorems~1.6--1.7]{Pasten} studies truncation for
rational points on smooth projective varieties over $\Q$ under a
linear dependence hypothesis on the prime divisors, and gives a
numerical criterion for this hypothesis.  For function fields and
orbifold variants see Rousseau, Turchet and
Wang~\cite[Conjectures~7--9 of the preprint]{RousseauTurchetWang}.
Elkies~\cite[pp.~100--104]{Elkies} used Belyi maps to deduce, from abc over a number
field $K$, finiteness of the $K$-rational points of curves of genus at least two over $K$.
Darmon and Granville~\cite[\S3, Propositions~3.1 and~3.2 and the proof
of Theorem~2, pp.~525--527]{DarmonGranville} treat $Ax^p+By^q=Cz^r$
through Galois coverings of $\PP^1$ ramified only over $0,1,\infty$, with
indices $p,q,r$ there; by a result of Beckmann that they reproduce, the field
generated by the fibre over a point is unramified at every place of good
reduction at which the orders of contact with $0$, $1$ and $\infty$ are
divisible by $p$, $q$ and $r$, and they note that their finiteness theorem
also follows from $abc$~\cite[p.~527 and \S5.2]{DarmonGranville}.
\Cref{lem:lift} is a ramification test of the same kind for the covering
$X'\to X$, and the orbifold line of \Cref{thm:four-weights} has signature
$(5,5,5)$.
Mochizuki~\cite[Theorem~2.1]{Mochizuki} relates the bounded-degree
inequality for a smooth proper geometrically connected curve over a
number field with reduced boundary and hyperbolic complement to the
three-point inequality on compactly bounded sets with prescribed
support conditions.  His factor $1+\varepsilon$ multiplies the sum
of the logarithmic different and conductor.  We do not use this
reduction.  The sharpness construction in
\Cref{sec:sharp} uses a Belyi map as a source of configurations.
Lower bounds for the ordinary $abc$ deficit are studied in~\cite[Theorem~1]{BakerABCLower}.

Maculan applies geometric invariant theory to Roth approximation at a
fixed finite set of places, including moving targets
\cite[Theorems~1.5, 1.11 and~2.6]{MaculanRoth}.  His quotient height
formula~\cite[Theorem~1.6]{MaculanKN} sums local instability over
all places, with almost all terms zero.  In Theorems~1.6--1.8 of~\cite{Levin},
Levin studies bounded-degree approximation to fixed points on $\PP^1$
at a fixed finite set of places, with an exceptional set and sharp
thresholds in specific cases.  In Theorem~A all five points
move, and the upper bound involves the root discriminant and primes
of degeneration.  Salami~\cite[Theorem~A and Definition~5.9]{Salami}
treats Roth approximation on a weighted projective line with coprime
weights and formulates a weighted abc conjecture for
$Ax^p+By^q=c$.  The weights in Theorem~C encode cone angles for
$N\ge4$ moving points.

Nasserden and Xiao~\cite[\S3, before Proposition~3.13]{NasserdenXiao}
use a radical on stacky lines that detects orders indivisible by the
stack order.  Their local weights also retain the nonzero residues.

The integrality conditions for ball-quotient uniformizations of moduli of points on
$\PP^1$ are due to Deligne and Mostow~\cite{DeligneMostow} and
Mostow~\cite{MostowSigma}, with an interpretation by cone metrics due to
Thurston~\cite[Theorem~0.2 and \S3]{Thurston}.
For five points, Barthel, Hirzebruch and H\"ofer~\cite[\S5.4, pp.~195--201]{BHH}
determine the proportional weights $n_{ij}$ on the ten boundary curves of
$\overline M_{0,5}$, written as $1-\mu_i-\mu_j=1/n_{ij}$ in the parameters of
Deligne and Mostow, and tabulate for the $27$ solutions with $0<\mu_j<1$ the
ratio $c_2/N$ of the Euler number of an adapted covering to its degree; for
$\mu=(\tfrac25,\dots,\tfrac25)$ all weights are $5$ and $c_2/N=\tfrac35$.
Roulleau~\cite[Theorem~4, parts A and B]{Roulleau} exhibits a different
ball-quotient structure attached to the same del Pezzo surface: the complement of
twelve disjoint elliptic curves on a degree-$81$ abelian covering of it, the Fano
surface of the Fermat cubic threefold.  The volumes of the Deligne--Mostow orbifolds
were computed by McMullen~\cite[\S8, Table~3]{McMullen} through a Gauss--Bonnet formula for cone
manifolds, and related to intersection numbers of boundary divisors on
$\overline M_{0,N}$ by Koziarz and Nguyen~\cite[Theorem~1.1, (1) and Remark~1.4]{KoziarzNguyen}.
The computations from the weight vectors and the five-point intersection
comparison are given in \Cref{sec:DM}.

Xu~\cite[Theorems~1.1--1.2 and Corollary~1.3]{XuArakelov} studies
a sharp Arakelov inequality for rank-one Hodge subsheaves and gives
conditions under which equality forces compact ball uniformization.
Here the geometry of the Hodge line enters through the canonical
degree bound for curves and the divisor inequality on arbitrary
subvarieties, which are used to bound heights over number fields.

\section{Proof of Theorem A}
\label{sec:proofA}

\subsection{Heights and root discriminants}
\label{ss:heights}
For a projective variety $Y$ over $\Qbar$ and a Cartier divisor $E$ on $Y$ we write
$h_E\colon Y(\Qbar)\to\R$ for a Weil height attached to $E$; it is well defined up to
a bounded function.  For a $\Q$-Cartier divisor $E$ with $kE$ Cartier we put
$h_E=k^{-1}h_{kE}$.  We use the Weil height machine on line bundle classes, with pullback
in the Picard group in~\ref{W:funct}.  Additivity extends to rational
classes by clearing denominators, a globally generated positive power
gives the ample lower bound, and the identity embedding gives the
normalization on $\PP^1$.  See~\cite[Theorem~2.3.8 and \S2.4]{BombieriGubler}
and~\cite[Definition~9.6, Theorem~9.7 and Corollary~9.8]{VojtaCIME}.
\begin{enumerate}[label=\textup{(W\arabic*)}]
\item\label{W:funct} if $\phi\colon Y'\to Y$ is a morphism, then
$h_{\phi^*E}=h_E\circ\phi+O(1)$;
\item\label{W:add} $h_{E+E'}=h_E+h_{E'}+O(1)$, and if $E\sim E'$ then
$h_E=h_{E'}+O(1)$; the same holds for $\Q$-linear equivalence of $\Q$-divisors;
\item\label{W:pos} if $E$ is ample, then $h_E$ is bounded below on $Y(\Qbar)$;
\item\label{W:P1} on $\PP^1$, $h_{\cO(1)}=h+O(1)$.
\end{enumerate}

For a number field $F$, a rational prime $p$ and a place $u\mid p$ of $F$ we write
$F_u$ for the completion, $e_u$ and $f_u$ for the ramification index and residue
degree of $F_u/\Q_p$, and
\[
\delta_u(F)=\frac{v_u(\mathfrak D_{F_u/\Q_p})}{e_u},
\]
where $\mathfrak D_{F_u/\Q_p}$ is the different and $v_u$ the normalized valuation of
$F_u$.  Since the different of $F/\Q$ is the product of the local differents and
$|\Disc F|$ is its norm~\cite[Chapter~III, \S3, Proposition~6 and \S4, Proposition~10 and its corollary]{SerreLF},
\begin{equation}\label{eq:dlocal}
d(F)=\sum_p\log p\sum_{u\mid p}\frac{[F_u:\Q_p]}{[F:\Q]}\,\delta_u(F).
\end{equation}

\begin{lemma}\label{lem:disc}
Let $F\subseteq F'$ and $F''$ be number fields.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $d(F)\le d(F')$.
\item $d(FF'')\le d(F)+d(F'')$.
\item Let $L/K$ be a finite Galois extension of number fields.  For a finite place $v$ of
$K$ let $e_v$ be its ramification index in $L$ and $w$ a place of $L$ above $v$.  Then
\[
d(L)=d(K)+\sum_{v}\lambda_v\,\frac{v_w(\mathfrak D_{L/K})}{e_v},
\]
where $\lambda_v=\log Nv/[K:\Q]$.  If $e_v$ is prime to the residue characteristic of
$v$, the summand equals $(1-1/e_v)\lambda_v$; in general it is at most
$(1-1/e_v+v_{K_v}(e_v))\lambda_v$, where $v_{K_v}$ is the normalized valuation of $K_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a finite extension $L/K$ of number fields, the transitivity of the discriminant~\cite[Chapter~III, \S4, Proposition~8]{SerreLF}
gives $|\Disc L|=|\Disc K|^{[L:K]}\,N_{K/\Q}(\mathfrak d_{L/K})$ with
$\mathfrak d_{L/K}=N_{L/K}(\mathfrak D_{L/K})$, so
\begin{equation}\label{eq:tower}
d(L)=d(K)+\sum_v\lambda_v\,\frac1{[L:K]}\sum_{w\mid v}f_{w/v}\,v_w(\mathfrak D_{L/K}),
\end{equation}
where $f_{w/v}$ is the residue degree of $w$ over $v$.
Every summand is non-negative, which proves~(i).  If $L/K$ is Galois, the places
$w\mid v$ are conjugate, so they have the same ramification index $e_v$, residue
degree $f_v$ and different exponent; their number $g_v$ satisfies $e_vf_vg_v=[L:K]$,
and the inner sum in~\eqref{eq:tower} equals $v_w(\mathfrak D_{L/K})/e_v$.  The local
different satisfies $v_w(\mathfrak D)=e_v-1$ if $e_v$ is prime to the residue
characteristic, and $v_w(\mathfrak D)\le e_v-1+v_w(e_v)=e_v-1+e_v\,v_{K_v}(e_v)$ in
general~\cite[Chapter~III, \S6, Proposition~13 and Remark~1]{SerreLF}.  This proves~(iii).

For~(ii) put $E=FF''$.  Let $w$ be a place of $E$ above $p$, and let $u$ and $u''$ be
the places of $F$ and $F''$ below $w$.  Inside $E_w$ we have
$E_w=F_uF''_{u''}$, since this finite local compositum is closed and
contains the dense subfield $E$.  The residue extension of
$F_u/\Q_p$ is separable, so $\cO_{F_u}=\Z_p[\alpha]$ for some
$\alpha$ by~\cite[Chapter~III, \S6, Proposition~12]{SerreLF}.
For its monic minimal polynomial $G$ over $\Q_p$ we have
$\mathfrak D_{F_u/\Q_p}=(G'(\alpha))$ by
\cite[Chapter~III, \S6, Corollary~2 to Proposition~11]{SerreLF}.

In general, for a finite separable extension $M/N$ of local fields,
let $\beta\in\cO_M$ generate $M$ over $N$, with monic minimal
polynomial $\phi$.  For an $\cO_N$-lattice $T$ in $M$ write
$T^\vee=\{z\in M:\operatorname{Tr}_{M/N}(zT)\subseteq\cO_N\}$.
The powers of $\beta$ up to degree $[M:N]-1$ form an integral basis
of the order $\cO_N[\beta]$ over $\cO_N$.  The trace pairing gives
\[
 \mathfrak D_{M/N}^{-1}=\cO_M^\vee
 \ \subseteq\ \cO_N[\beta]^\vee
 =\phi'(\beta)^{-1}\cO_N[\beta]
 \ \subseteq\ \phi'(\beta)^{-1}\cO_M
\]
by~\cite[Chapter~III, \S6, Proposition~11(ii) and Lemma~2]{SerreLF}.
Inverting the outer fractional ideals gives
$(\phi'(\beta))\subseteq\mathfrak D_{M/N}$.

Apply this with $M=E_w$, $N=F''_{u''}$ and $\beta=\alpha$.
Its minimal polynomial $g$ over $N$ has integral coefficients since
$\alpha$ is integral and $\cO_N$ is integrally closed.  Monic division
gives $G=gq$ with $q\in\cO_N[T]$, so
$G'(\alpha)=g'(\alpha)q(\alpha)\ne0$.  Hence
\[
v_w(\mathfrak D_{E_w/F''_{u''}})\le v_w(g'(\alpha))\le v_w(G'(\alpha))
=e(E_w/F_u)\,v_u(\mathfrak D_{F_u/\Q_p}),
\]
and by transitivity of the different~\cite[Chapter~III, \S4,
Proposition~8]{SerreLF}
\[
\delta_w(E)=\frac{v_w(\mathfrak D_{E_w/F''_{u''}})}{e(E_w/\Q_p)}+\delta_{u''}(F'')
\le\delta_u(F)+\delta_{u''}(F'').
\]
Insert this into~\eqref{eq:dlocal} for $E$, and use that for a fixed place $u$ of $F$
one has $\sum_{w\mid u}[E_w:\Q_p]/[E:\Q]=[F_u:\Q_p]/[F:\Q]$, and the same for $u''$.
This gives $d(E)\le d(F)+d(F'')$.
\end{proof}

\subsection{Vojta's inequality}
\label{ss:vojta}
For a variety $Y$ over a number field $k$ and $y\in Y(\Qbar)$ we write $k(y)$ for the
field generated over $k$ by the coordinates of $y$.

\begin{theorem}[{\cite[Theorem~A]{OpenAIVojta}}, case of empty boundary]
\label{thm:vojta}
Let $Y$ be a smooth, proper and integral variety over a number field $k$, let $A$ be a
big divisor on $Y$, let $r\ge1$ be an integer and let $\varepsilon>0$ be rational.  There
are a proper Zariski-closed subset $Z_Y\subsetneq Y$ and a constant $C_Y$ such that
\[
h_{K_Y}(y)\le d\bigl(k(y)\bigr)+\varepsilon\,h_A(y)+C_Y
\]
for all $y\in Y(\Qbar)\smallsetminus Z_Y(\Qbar)$ with $[k(y):k]\le r$.
\end{theorem}

In~\cite{OpenAIVojta} the inequality is stated for a pair $(Y,D_Y)$ with $D_Y$ a
reduced normal crossings divisor, with $K_Y+D_Y$ on the left and the truncated
counting function of $D_Y$ added on the right; we use only $D_Y=0$.  For $D_Y=0$ it is
the inequality conjectured by Vojta~\cite[Conjecture~2.1 and the remark following (2.1.1)]{Vojta98} for algebraic points of bounded
degree.  In \Cref{sec:proofA} we apply \Cref{thm:vojta} to a single surface $X'$ and to finitely many
curves on it, and in \Cref{sec:prop2} to the components of finitely many coverings of a fixed variety;
in each case the variety, the number field and the degree bound $r$ are fixed.

\subsection{The surface}
\label{ss:surface}
Let $(\xi:\eta:\zeta)$ be homogeneous coordinates on $\PP^2$ over $\Q$, and consider
the four points
\[
q_1=(1:0:0),\quad q_2=(0:1:0),\quad q_3=(0:0:1),\quad q_4=(1:1:1)
\]
and the six lines joining them,
\[
\ell_1=\{\xi=0\},\ \ell_2=\{\eta=0\},\ \ell_3=\{\zeta=0\},\ 
\ell_4=\{\xi=\zeta\},\ \ell_5=\{\eta=\zeta\},\ \ell_6=\{\xi=\eta\}.
\]
The line $\ell_1$ contains $q_2,q_3$; $\ell_2$ contains $q_1,q_3$; $\ell_3$ contains
$q_1,q_2$; $\ell_4$ contains $q_2,q_4$; $\ell_5$ contains $q_1,q_4$; $\ell_6$ contains
$q_3,q_4$.  Each point $q_i$ lies on exactly three of the lines, and the remaining
points of intersection are the three points $\ell_1\cap\ell_5=(0:1:1)$,
$\ell_2\cap\ell_4=(1:0:1)$ and $\ell_3\cap\ell_6=(1:1:0)$, each of which lies on exactly
two of the lines.  We call $\ell_1,\ell_5$, and $\ell_2,\ell_4$, and $\ell_3,\ell_6$ the
three pairs of \emph{opposite} lines.

Let $X$ be the blow-up of $\PP^2$ at $q_1,\dots,q_4$, with exceptional curves
$E_1,\dots,E_4$, let $\ell$ be the pullback of the class of a line, and let
$\tilde\ell_1,\dots,\tilde\ell_6$ be the strict transforms of the six lines.  Put
\[
D=E_1+E_2+E_3+E_4+\tilde\ell_1+\dots+\tilde\ell_6,\qquad U=X\smallsetminus D.
\]
With the affine coordinates $x=\xi/\zeta$, $y=\eta/\zeta$, the surface $U$ is the
complement in $\mathbb A^2$ of the five lines $x=0$, $x=1$, $y=0$, $y=1$, $x=y$.  A
configuration $P=(p_1,\dots,p_5)$ over a field $F$ of characteristic zero is moved by a
unique element of $\mathrm{PGL}_2(F)$ to $(0,1,\infty,x,y)$ with
$x,y\in F\smallsetminus\{0,1\}$ and $x\ne y$; this identifies the set of
$\mathrm{PGL}_2(F)$-orbits of configurations over $F$ with $U(F)$, and in this
identification $x=t_5(P)$ and $y=t_4(P)$.  We write $M_{0,5}=U$.  (The pair $(X,D)$ is the stable five-pointed genus-zero moduli space
with its boundary.  For the blow-up of a projective frame and the
four exceptional curves and six transforms of joining lines
see~\cite[Theorem~4.3.3 and Remark~4.3.4]{KapranovChow}
and~\cite[\S\S6.1--6.2]{Hassett}.  We do not use this identification.)

We compute $e$ using compactly supported cohomology over $\Q$.
It is additive for a closed subset and its open complement by the
long exact sequence.  It agrees with ordinary Euler characteristic
on compact spaces and also on the smooth complex strata below by
Poincar\'e duality, since their real dimensions are even.

\begin{lemma}\label{lem:X}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X$ is a smooth projective rational surface; $\Pic X$ is free on
$\ell,E_1,\dots,E_4$ with $\ell^2=1$, $E_i^2=-1$, $\ell\cdot E_i=0=E_i\cdot E_j$ $(i\ne j)$;
$K_X=-3\ell+\sum_iE_i$, $K_X^2=5$, and the topological Euler number of $X(\C)$ is $7$.
\item The ten components of $D$ are smooth rational curves of self-intersection $-1$.
Two of them meet if and only if they are $E_i$ and $\tilde\ell_j$ with $q_i\in\ell_j$, or
two opposite lines; in that case they meet transversally in exactly one point.  No point
lies on three components.  There are fifteen such crossing points, and each component
meets exactly three others.
\item $D\sim-2K_X$, $D^2=20$, and $D$ is ample.
\item The Euler numbers satisfy $e(D(\C))=5$, $e(U(\C))=2$ and $e(D^\circ(\C))=-10$, where
$D^\circ$ is $D$ minus the fifteen crossing points.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) These are the standard formulae for a blow-up of points on a smooth
surface~\cite[Chapter~V, \S3]{Hartshorne}; blowing up a point raises the Euler number by
one, and $e(\PP^2(\C))=3$.

(b) The curve $E_i$ is a projective line with $E_i^2=-1$.  The line $\ell_j$ passes
through exactly two of the points $q_a,q_b$, each with multiplicity one, so
$\tilde\ell_j\sim\ell-E_a-E_b$, $\tilde\ell_j\cong\ell_j\cong\PP^1$ and
$\tilde\ell_j^2=1-2=-1$.  We have $\tilde\ell_j\cdot E_i=1$ if $q_i\in\ell_j$ and $0$
otherwise; in the first case $\tilde\ell_j$ meets $E_i$ transversally in the point
corresponding to the tangent direction of $\ell_j$ at $q_i$.  Two distinct lines through
$q_i$ have distinct tangent directions there, so their strict transforms meet $E_i$ in
distinct points; two lines $\ell_j,\ell_k$ through a common point $q_i$ meet in $\PP^2$
only at $q_i$, so $\tilde\ell_j\cdot\tilde\ell_k=1-1=0$ and their strict transforms are
disjoint.  Two opposite lines meet in $\PP^2$ in one of the three points listed above,
which is not blown up and lies on no other line, so their strict transforms meet
transversally in exactly one point, and $\tilde\ell_j\cdot\tilde\ell_k=1$.  The curves
$E_i$ are pairwise disjoint.  The three lines through $q_i$ meet $E_i$ in three
distinct points, which lie on no other component.  Hence no point lies on three
components, the crossing points are the twelve points $E_i\cap\tilde\ell_j$ with
$q_i\in\ell_j$ and the three points of intersection of opposite lines, and each
component meets exactly three others.

(c) Each $q_i$ lies on three lines, so
$\sum_j\tilde\ell_j\sim6\ell-3\sum_iE_i$ and $D\sim6\ell-2\sum_iE_i=-2K_X$.  From~(b),
$D^2=10\cdot(-1)+2\cdot15=20$.  For a component $\Gamma$ of $D$,
$D\cdot\Gamma=\Gamma^2+3=2>0$.  Let $\Gamma\subset X$ be an irreducible curve not contained
in $D$.  Then $\Gamma\cap D\neq\emptyset$: otherwise $\Gamma$ would be a complete curve
contained in the affine surface $U$.  As $\Gamma\not\subset D$, all local intersection
multiplicities of $\Gamma$ with $D$ are non-negative and at least one is positive, so
$D\cdot\Gamma>0$.  By the Nakai--Moishezon criterion~\cite[Chapter~V,
Theorem~1.10]{Hartshorne}, $D$ is ample.

(d) $D(\C)$ is the union of ten $2$-spheres meeting in fifteen points, each on exactly
two spheres, so $e(D(\C))=20-15=5$, $e(D^\circ(\C))=5-15=-10$ and
$e(U(\C))=7-5=2$.
\end{proof}

\begin{lemma}\label{lem:height}
For $m=1,\dots,5$, the cross-ratio $t_m$, viewed as a function on $U$, is
\[
t_1=\frac{1-y}{x-y},\quad t_2=\frac{y}{y-x},\quad t_3=\frac{y(x-1)}{x-y},\quad
t_4=y,\quad t_5=x,
\]
and extends to a morphism $f_m\colon X\to\PP^1$.  The divisors $f_m^*([0])$, $f_m^*([1])$,
$f_m^*([\infty])$ are the following reduced sums of two components of $D$:
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{c|ccc}
m & f_m^*([0]) & f_m^*([1]) & f_m^*([\infty])\\\hline
1 & \tilde\ell_5+E_1 & \tilde\ell_4+E_2 & \tilde\ell_6+E_3\\
2 & \tilde\ell_2+E_1 & \tilde\ell_1+E_2 & \tilde\ell_6+E_4\\
3 & \tilde\ell_2+\tilde\ell_4 & \tilde\ell_1+\tilde\ell_5 & \tilde\ell_3+\tilde\ell_6\\
4 & \tilde\ell_2+E_3 & \tilde\ell_5+E_4 & \tilde\ell_3+E_2\\
5 & \tilde\ell_1+E_3 & \tilde\ell_4+E_4 & \tilde\ell_3+E_1
\end{array}
\]
Each of the ten components of $D$ occurs in exactly three rows, so
$\sum_{m=1}^5f_m^*([0]+[1]+[\infty])=3D$.  Consequently
\[
H(P)=\tfrac1{10}h_D(P)+O(1)\qquad\text{for }P\in U(\Qbar).
\]
\end{lemma}

\begin{proof}
For $m=5$, the remaining points are $(p_1,p_2,p_3,p_4)=(0,1,\infty,x)$ and
$g=\mathrm{id}$, so $t_5=x$; similarly $t_4=y$.  For $m=3$ the remaining points are
$(0,1,x,y)$, the M\"obius transformation $g(z)=z(1-x)/(z-x)$ sends $0,1,x$ to
$0,1,\infty$, and $t_3=g(y)$.  For $m=2$ the remaining points are $(0,\infty,x,y)$ and
$g(z)=z/(z-x)$; for $m=1$ they are $(1,\infty,x,y)$ and $g(z)=(z-1)/(z-x)$.  This gives
the formulae.

In homogeneous coordinates $t_5=\xi/\zeta$, $t_4=\eta/\zeta$, $t_2=\eta/(\eta-\xi)$ and
$t_1=(\zeta-\eta)/(\xi-\eta)$ are the pencils of lines through $q_2$, $q_1$, $q_3$ and
$q_4$ respectively, and $t_3=\eta(\xi-\zeta)/\bigl((\xi-\eta)\zeta\bigr)$ is the pencil of
conics through $q_1,\dots,q_4$.  In each case two members of the pencil meet
transversally, exactly at the base points (one point for the pencils of lines, four for
the pencil of conics), so the blow-up of the base points resolves the pencil: $t_m$
extends to a morphism $f_m\colon X\to\PP^1$, and the fibre over a point is the total
transform of the corresponding member minus the exceptional curves over the base points,
each with multiplicity one.  For instance $f_5^*([0])$ is the total transform
$\tilde\ell_1+E_2+E_3$ of $\ell_1=\{\xi=0\}$ minus $E_2$; $f_5^*([1])$ comes from
$\ell_4=\{\xi=\zeta\}$ and $f_5^*([\infty])$ from $\ell_3$.  The member of the pencil of
conics over $0$ is $\eta(\xi-\zeta)=0$, that is $\ell_2\cup\ell_4$, whose total transform
is $\tilde\ell_2+\tilde\ell_4+E_1+E_2+E_3+E_4$; the member over $\infty$ is
$\ell_6\cup\ell_3$; and the member over $1$ is
$\eta(\xi-\zeta)-(\xi-\eta)\zeta=\xi(\eta-\zeta)=0$, that is $\ell_1\cup\ell_5$.  The other
rows of the table are obtained in the same way: the fibres of $f_4$ come from
$\ell_2,\ell_5,\ell_3$, those of $f_2$ from $\ell_2$ (where $\eta=0$), $\ell_1$ (where
$\eta=\eta-\xi$) and $\ell_6$, and those of $f_1$ from $\ell_5$, $\ell_4$ (where
$\zeta-\eta=\xi-\eta$) and $\ell_6$.  Reading the table, each $E_i$ and each
$\tilde\ell_j$ occurs exactly three times.

By~\ref{W:P1} and~\ref{W:funct}, $h(t_m(P))=h_{f_m^*\cO(1)}(P)+O(1)$.  Since
$\cO_{\PP^1}(3)\cong\cO([0]+[1]+[\infty])$,~\ref{W:add} gives
$3h(t_m(P))=h_{f_m^*([0]+[1]+[\infty])}(P)+O(1)$.  Summing over $m$,
$3\sum_mh(t_m(P))=h_{3D}(P)+O(1)=3h_D(P)+O(1)$.
\end{proof}

\subsection{Units}
\label{ss:units}
Put
\[
u_1=x,\quad u_2=1-x,\quad u_3=y,\quad u_4=1-y,\quad u_5=x-y .
\]

\begin{lemma}\label{lem:units}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\cO(U)=\Q[x,y][(u_1u_2u_3u_4u_5)^{-1}]$, and $\cO(U)^\times$ is the direct product of
$\Q^\times$ and the free abelian group on $u_1,\dots,u_5$.  The same holds over every
field $k$ of characteristic zero, with $k^\times$ in place of $\Q^\times$.
\item Each of the ten functions $t_m,1-t_m$ $(1\le m\le5)$ is $\pm1$ times a monomial in
$u_1,\dots,u_5$, and each $u_i$ is a monomial in these ten functions:
$u_1=t_5$, $u_2=1-t_5$, $u_3=t_4$, $u_4=1-t_4$, $u_5=t_5/(1-t_2)$.  Hence for every field
$F\supseteq\Q$ and $P\in U(F)$, the subgroup of $F^\times$ generated by $-1$ and
$u_1(P),\dots,u_5(P)$ equals the subgroup generated by $-1$ and the $t_m(P)$,
$1-t_m(P)$.
\item The orders of $u_1,\dots,u_5$ along the components of $D$ are:
\[
\renewcommand{\arraystretch}{1.1}
\begin{array}{c|rrrrr}
 & u_1 & u_2 & u_3 & u_4 & u_5\\\hline
E_1 & -1&-1&0&0&-1\\
E_2 & 0&0&-1&-1&-1\\
E_3 & 1&0&1&0&1\\
E_4 & 0&1&0&1&1
\end{array}
\qquad
\begin{array}{c|rrrrr}
 & u_1 & u_2 & u_3 & u_4 & u_5\\\hline
\tilde\ell_1 & 1&0&0&0&0\\
\tilde\ell_2 & 0&0&1&0&0\\
\tilde\ell_3 & -1&-1&-1&-1&-1\\
\tilde\ell_4 & 0&1&0&0&0\\
\tilde\ell_5 & 0&0&0&1&0\\
\tilde\ell_6 & 0&0&0&0&1
\end{array}
\]
In particular every row contains an entry $\pm1$.
\item For each crossing point $\Gamma\cap\Gamma'$ of two components of $D$, there are
$i\ne j$ such that the $2\times2$ minor
$\ord_\Gamma(u_i)\ord_{\Gamma'}(u_j)-\ord_\Gamma(u_j)\ord_{\Gamma'}(u_i)$ equals $\pm1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $U$ is the complement in $\mathbb A^2=\Spec\Q[x,y]$ of the zero sets of the five
linear polynomials $u_i$, so $\cO(U)$ is the stated localization.  The $u_i$ are pairwise
non-associate prime elements of the factorial ring $k[x,y]$, so the units of the
localization are the elements $c\prod_iu_i^{n_i}$ with $c\in k^\times$ and $n_i\in\Z$, and
this representation is unique.

(b) By \Cref{lem:height}: $t_1=(1-y)/(x-y)=u_4u_5^{-1}$, $1-t_1=(x-1)/(x-y)=-u_2u_5^{-1}$,
$t_2=y/(y-x)=-u_3u_5^{-1}$, $1-t_2=x/(x-y)=u_1u_5^{-1}$, $t_3=y(x-1)/(x-y)=-u_2u_3u_5^{-1}$,
$1-t_3=x(1-y)/(x-y)=u_1u_4u_5^{-1}$, $t_4=u_3$, $1-t_4=u_4$, $t_5=u_1$, $1-t_5=u_2$.  The
expressions for the $u_i$ follow, and with them the statement about subgroups.

(c) Write $u_i=\lambda_i/\zeta$ with $\lambda_i\in\{\xi,\ \zeta-\xi,\ \eta,\ \zeta-\eta,\
\xi-\eta\}$.  The order of $u_i$ along $\tilde\ell_j$ is $1$ if $\lambda_i$ is a multiple of
the equation of $\ell_j$, minus $1$ if $j=3$, and $0$ otherwise.  The order of $u_i$ along
$E_a$ is the multiplicity of $\lambda_i$ at $q_a$ minus the multiplicity of $\zeta$ at
$q_a$, that is $[\lambda_i(q_a)=0]-[\zeta(q_a)=0]$.  Evaluating gives the table.

(d) The fifteen crossings are listed in \Cref{lem:X}(b).  For each we give a pair
$(u_i,u_j)$ and the value of the minor, read off from the table in~(c):
\[
\renewcommand{\arraystretch}{1.1}
\begin{array}{lll}
E_2\cap\tilde\ell_1:\ (u_1,u_3),\ 1 & E_3\cap\tilde\ell_1:\ (u_1,u_3),\ -1 & E_1\cap\tilde\ell_2:\ (u_1,u_3),\ -1\\
E_3\cap\tilde\ell_2:\ (u_1,u_3),\ 1 & E_1\cap\tilde\ell_3:\ (u_1,u_3),\ 1 & E_2\cap\tilde\ell_3:\ (u_1,u_3),\ -1\\
E_2\cap\tilde\ell_4:\ (u_2,u_3),\ 1 & E_4\cap\tilde\ell_4:\ (u_2,u_4),\ -1 & E_1\cap\tilde\ell_5:\ (u_1,u_4),\ -1\\
E_4\cap\tilde\ell_5:\ (u_2,u_4),\ 1 & E_3\cap\tilde\ell_6:\ (u_1,u_5),\ 1 & E_4\cap\tilde\ell_6:\ (u_2,u_5),\ 1\\
\tilde\ell_1\cap\tilde\ell_5:\ (u_1,u_4),\ 1 & \tilde\ell_2\cap\tilde\ell_4:\ (u_2,u_3),\ -1 & \tilde\ell_3\cap\tilde\ell_6:\ (u_1,u_5),\ -1
\end{array}
\]
For example, at $E_2\cap\tilde\ell_1$ the orders of $(u_1,u_3)$ are $(0,-1)$ along $E_2$ and
$(1,0)$ along $\tilde\ell_1$, and $0\cdot0-(-1)\cdot1=1$.
\end{proof}

\subsection{The Kummer covering}
\label{ss:cover}
Let $\Q(X)=\Q(x,y)$ be the function field of $X$ and
\[
F'=\Q(x,y)[z_1,\dots,z_5]/(z_1^5-u_1,\dots,z_5^5-u_5).
\]

\begin{proposition}\label{prop:cover}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $F'$ is a field of degree $5^5$ over $\Q(X)$, and $F'\otimes_\Q\Qbar$ is a field; in
particular $\Q$ is algebraically closed in $F'$.
\item Let $\pi\colon X'\to X$ be the normalization of $X$ in $F'$.  Then $X'$ is a smooth,
projective and geometrically integral surface over $\Q$, $\pi$ is finite of degree $5^5$,
$\pi^{-1}(U)=\Spec\cO(U)[z_1,\dots,z_5]/(z_i^5-u_i)$, and $\pi$ is \'etale over $U$.
\item Let $p\in X(\Qbar)$, and let $\rho(p)=0$ if $p\in U$, $\rho(p)=1$ if $p$ lies on exactly
one component of $D$, and $\rho(p)=2$ if $p$ is a crossing point.  Then $p$ has exactly
$5^{5-\rho(p)}$ preimages in $X'(\Qbar)$, and at each of them there are formal
coordinates $\sigma_1,\sigma_2$ on $X'$ and $s_1,s_2$ on $X$ such that $\pi$ is given by
$s_j=\sigma_j^5$ for $j\le\rho(p)$ and $s_j=\sigma_j$ for $j>\rho(p)$.
For $1\le j\le\rho(p)$, $s_j$ is a local equation of the corresponding component
of $D$ through $p$, and the remaining $s_j$ complete the regular system of parameters.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $k=\Qbar$; it contains the fifth roots of unity.  By \Cref{lem:units}(a) applied
over $k$, a product $\prod_iu_i^{n_i}$ is a fifth power in $k(x,y)$ only if every $n_i$
is divisible by $5$: compare orders along the prime elements $u_i$ of $k[x,y]$.  By
Kummer theory the field $k(x,y)(u_1^{1/5},\dots,u_5^{1/5})$ therefore has degree $5^5$ over
$k(x,y)$.  The $k(x,y)$-algebra $k(x,y)[z]/(z_i^5-u_i)$ has dimension $5^5$ and maps
onto this field, so it is a field.  In fact $\Q(x,y)\otimes_\Q k=k(x,y)$.  The left side is the
localization of $k[x,y]$ at the nonzero polynomials over $\Q$.
Every nonzero polynomial over $k=\Qbar$ divides a nonzero polynomial
over $\Q$, by taking the product of its conjugates over a finite
Galois field of coefficients.  Thus $F'\otimes_\Q k$ is exactly
the field just obtained.  Faithful flatness embeds $F'$ in this
field, and the monic equations give $F'$ dimension $5^5$ over
$\Q(x,y)$, so $F'$ is a field.  If it contained an element of
degree $d>1$ over $\Q$, tensoring the inclusion of the generated
number field with $k$ would embed $k^d$ in a field, a contradiction.

(b) The normalization of the projective variety $X$ in the finite extension $F'$ of its
function field is finite over $X$, hence projective.  The algebra
$V=\cO(U)[z]/(z_i^5-u_i)$ is free of rank $5^5$ over $\cO(U)$, and it is \'etale over
$\cO(U)$ because the derivative $5z_i^4$ of $z_i^5-u_i$ is a unit in $V$ ($z_i^5=u_i$ is a
unit and $5$ is invertible).  Hence $V$ is regular, in particular normal.  Since $V$ is
free over $\cO(U)$ it embeds in $V\otimes_{\cO(U)}\Q(X)=F'$, so $V$ is a domain with
fraction field $F'$, integral over $\cO(U)$; being normal, it is the integral closure of
$\cO(U)$ in $F'$, that is $\pi^{-1}(U)=\Spec V$.  Put $k=\Qbar$.  The normal scheme $X'$ stays normal over $k$
by separability~\cite[Corollary~(6.14.2)]{EGAIV2}.  On any
nonempty affine $\Spec R\subset X$ write its inverse image as
$\Spec T$.  Since $T\subset F'$ and $(R\smallsetminus\{0\})^{-1}T=F'$,
flatness and localization give
\[
 T\otimes_\Q k\ \subseteq\ F'\otimes_\Q k,\qquad
 (R\smallsetminus\{0\})^{-1}(T\otimes_\Q k)=F'\otimes_\Q k .
\]
By~(a) this is a field.  The rings $T\otimes_\Q k$ are therefore
domains with this common generic point, so $X'_k$ is integral.
Each is finite over $R\otimes_\Q k$ and integrally closed in its
fraction field, hence is the integral closure of $R\otimes_\Q k$
there.  This identifies the normalization on $X_k$.
Smoothness of $X'$ over $\Q$ follows from regularity of $X'_k$,
already proved over $U$ and proved over $D$ in~(c).

(c) Work over $k=\Qbar$, and let $\hat\cO=\hat\cO_{X,p}\cong k[[s_1,s_2]]$, where
$s_j$ is a local equation of the corresponding component of $D$ through $p$ for
$1\le j\le\rho(p)$, and the remaining $s_j$ complete the regular system of
parameters.  For $\rho(p)=2$ the two components meet transversally
at $p$, so $s_1,s_2$ is such a system.  The local ring $\cO_{X,p}$ is factorial and the
divisor of $u_i$ near $p$ is supported on the components of $D$ through $p$, so
$u_i=w_is_1^{a_i}s_2^{b_i}$ with $w_i\in\hat\cO^\times$, where $(a_i,b_i)$ are the orders of
$u_i$ along these components (and $a_i=0$ if $\rho(p)=0$, $b_i=0$ if $\rho(p)\le1$).  Every
unit of $\hat\cO$ has a fifth root in $\hat\cO^\times$ by Hensel's lemma.

Let $A$ be the completion of the semilocal ring of $X'_k$ along $\pi^{-1}(p)$; it is the
product of the complete local rings $\hat\cO_{X',q}$ for $q\in\pi^{-1}(p)$.  Since $X'_k$
is normal and of finite type over a field, each $\hat\cO_{X',q}$ is a normal
domain~\cite[(7.8.3)(ii), (iii), (v)]{EGAIV2}.  Completion is flat, so the finite torsion-free algebra over
$\cO_{X,p}$ remains torsion-free over $\hat\cO$ (embed the module
in a finite free module by clearing denominators).  Thus $A$ embeds
in its generic algebra, which is a product of fields since the
cover is generically \'etale.  This localization is the total ring
of fractions of $A$, since every non-zero-divisor becomes a unit
in the product of fields.  Finiteness and normality now identify
$A$ with the integral closure of $\hat\cO$ in
\[
\mathcal F=A\otimes_{\hat\cO}\Frac(\hat\cO)=\Frac(\hat\cO)[z]/(z_i^5-u_i).
\]
The isomorphism class of the algebra $\Frac(\hat\cO)[z]/(z_i^5-u_i)$ depends only on the
subgroup of $\Frac(\hat\cO)^\times$ generated by $u_1,\dots,u_5$ together with its basis:
for $\gamma\in\mathrm{GL}_5(\Z)$ and $u'_j=\prod_iu_i^{\gamma_{ji}}$, the assignment
$z'_j\mapsto\prod_iz_i^{\gamma_{ji}}$ defines an isomorphism from
$\Frac(\hat\cO)[z']/(z_j'^5-u'_j)$ onto $\Frac(\hat\cO)[z]/(z_i^5-u_i)$, both algebras being
the quotient of the group algebra of $\Z^5$ by the relations identifying $5e_i$ with $u_i$.
Let $M$ be the $5\times\rho$ integer matrix whose $i$-th row is $a_i$ if $\rho=1$ and
$(a_i,b_i)$ if $\rho=2$.  Its rows generate $\Z^\rho$: for $\rho=1$ because some $a_i$ equals
$\pm1$ (\Cref{lem:units}(c)), and for $\rho=2$ because some $2\times2$ minor equals $\pm1$
(\Cref{lem:units}(d)), and the index in $\Z^2$ of the lattice generated by the rows of a
rank-two integer matrix with two columns is the greatest common divisor of its $2\times2$
minors.  Choose a basis of $\Z^5$ consisting of $\rho$ vectors that the map
$n\mapsto nM$ sends to the standard basis of $\Z^\rho$, followed by a basis of its kernel;
the corresponding $\gamma\in\mathrm{GL}_5(\Z)$ gives a new basis with
$u'_j=w'_js_j$ for $j\le\rho$ and $u'_j=w'_j$ for $j>\rho$, where $w'_j\in\hat\cO^\times$.
Choosing $r_j\in\hat\cO^\times$ with $r_j^5=w'_j$ and putting
$y_j=z'_j/r_j$ for $j\le\rho$, we find
\[
\mathcal F\cong\Bigl(\Frac(\hat\cO)[y_1,\dots,y_\rho]/(y_j^5-s_j)_{j\le\rho}\Bigr)^{5^{5-\rho}},
\]
because for $j>\rho$ the polynomial $z_j'^5-w'_j$ splits into five distinct linear
factors over $\hat\cO$.  The factor in brackets is the fraction field of
$k[[\sigma_1,\sigma_2]]$, where $\sigma_j=s_j^{1/5}$ for $j\le\rho$ and $\sigma_j=s_j$ for
$j>\rho$; this ring is regular, hence normal, and finite over $\hat\cO$, so it is the
integral closure of $\hat\cO$ in that field.  Thus $A\cong k[[\sigma_1,\sigma_2]]^{5^{5-\rho}}$,
which proves~(c), and every point of $X'_k$ is regular.
\end{proof}

By \Cref{prop:cover}(c), for every component $\Gamma$ of $D$ the pullback $\pi^*\Gamma$ is
$5\Gamma'$, where $\Gamma'$ is the reduced inverse image of $\Gamma$.  Let $D'$ be the
reduced inverse image of $D$, so that $\pi^*D=5D'$.

\begin{proposition}\label{prop:canonical}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K_{X'}=\pi^*K_X+4D'$, and $10K_{X'}\sim3\pi^*D$.  In particular $K_{X'}$ is ample.
\item $c_1^2(X')=K_{X'}^2=9\cdot5^4$ and $c_2(X')=e(X'(\C))=3\cdot5^4$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $\pi$ is a finite surjective morphism of smooth surfaces over a field of
characteristic zero, the map $\pi^*\Omega^2_X\to\Omega^2_{X'}$ induced by $d\pi$ is an
injective map of invertible sheaves, and $K_{X'}=\pi^*K_X+R$, where $R$ is its divisor of
zeros.  The multiplicity of $R$ along a prime divisor of $X'$ can be computed at a
general point of it, in formal coordinates.  Over $U$ the map $\pi$ is \'etale, so $R$ is
supported on $D'$.  At a general point of a component of $D'$, \Cref{prop:cover}(c) with
$\rho=1$ gives $\pi(\sigma_1,\sigma_2)=(\sigma_1^5,\sigma_2)$, whose Jacobian determinant
$5\sigma_1^4$ vanishes to order $4$ along $\sigma_1=0$.  Hence $R=4D'$.  Using $\pi^*D=5D'$
and $D\sim-2K_X$ (\Cref{lem:X}(c)),
\[
10K_{X'}=10\pi^*K_X+8\pi^*D\sim\pi^*(-5D+8D)=3\pi^*D .
\]
The divisor $D$ is ample and $\pi$ is finite, so $\pi^*D$ is ample, and so is $K_{X'}$.

(b) By~(a) and the projection formula,
$K_{X'}^2=\tfrac9{100}(\pi^*D)^2=\tfrac9{100}\,5^5D^2=\tfrac9{100}\cdot5^5\cdot20=9\cdot5^4$.
For the Euler number use the decomposition of $X(\C)$ into $U(\C)$, $D^\circ(\C)$ and the
fifteen crossing points.  Over $U$, $\pi$ is finite \'etale of degree $5^5$, hence a
topological covering.  Over $D^\circ$, the reduced inverse image is a smooth curve, and
by \Cref{prop:cover}(c) the map from it to $D^\circ$ is unramified with all fibres of
cardinality $5^4$, hence a topological covering of degree $5^4$.  Each crossing point has
$5^3$ preimages.
The compact real analytic manifold $X(\C)$ has a finite
triangulation compatible with these three strata.  Indeed it is
second countable, and the strata are semianalytic, being given
locally by vanishing and nonvanishing of analytic equations.
Apply \L{}ojasiewicz's triangulation theorem~\cite[\S3, Theorem~2,
property~(c), p.~464]{Lojasiewicz} and use compactness to pass
from local finiteness to finiteness.  Each open real $j$-simplex
lies in a single stratum.  Its inverse image is a disjoint union of
as many copies as the sheet number there, since a covering over a
contractible simplex is trivial.  Each copy contributes $(-1)^j$
to $e$, by the compactly supported cohomology of $\R^j$.
Filter $X'(\C)$ by the closed inverse images of the skeleta.
Successive differences are finite disjoint unions of these lifted
open simplices, open and closed in their respective differences.
Additivity gives the sum of their contributions.  Applying the
same filtration on each base stratum groups that sum by stratum,
with multipliers $5^5$, $5^4$ and $5^3$, respectively.
With \Cref{lem:X}(d),
\[
e(X'(\C))=5^5\cdot2+5^4\cdot(-10)+5^3\cdot15=3\cdot5^4 .
\]
Finally $c_2(X')=e(X'(\C))$ for a compact complex surface.
\end{proof}

\begin{proposition}\label{prop:ball}
There are a discrete, torsion-free, cocompact subgroup $\Gamma$ of the group of
holomorphic automorphisms of the unit ball $\mathbb B=\{z\in\C^2:|z_1|^2+|z_2|^2<1\}$ and a
biholomorphic map $X'(\C)\cong\Gamma\backslash\mathbb B$.
\end{proposition}

\begin{proof}
By \Cref{prop:canonical}, $X'$ is a smooth projective surface with ample canonical
divisor and $c_1^2(X')=3c_2(X')$.  By Yau's theorem~\cite[Theorem~4]{Yau}, such a surface is a
quotient of the unit ball by a discrete, torsion-free, cocompact group of holomorphic
automorphisms.
\end{proof}

\begin{remark}\label{rem:DM}
Dividing the numbers of \Cref{prop:canonical} by $\deg\pi=5^5$ gives the orbifold
invariants of the pair $(X,\tfrac45D)$:
\[
\bigl(K_X+\tfrac45D\bigr)^2=\tfrac95,\qquad
e_{\mathrm{orb}}=e(U)+\tfrac15e(D^\circ)+\tfrac1{25}\cdot15=2-2+\tfrac35=\tfrac35,
\]
so $(K_X+\tfrac45D)^2=3e_{\mathrm{orb}}$ by division of the Chern
numbers of the smooth cover.  For the inequality on smooth surfaces
see~\cite{Miyaoka} and for the equality criterion used here
see~\cite[Theorem~4 and Remark~{\rm(i)}]{Yau}.  With $L_0=\tfrac1{10}D$ one has $L_0^2=\tfrac15$ and
$K_X+\tfrac45D\sim_\Q-\tfrac35K_X\sim_\Q3L_0$.  The orbifold weight $5$ along every
component of $D$ equals $(1-\mu_i-\mu_j)^{-1}$ for the weights
$\mu=(\tfrac25,\tfrac25,\tfrac25,\tfrac25,\tfrac25)$, which satisfy the integrality
condition of Deligne and Mostow; these numbers agree with the uniformization of
$(X,\tfrac45D)$ by the ball for these weights in~\cite[\S4, Example~1, p.~33, (9.10), (10.18.2), (10.19), (11.4)]{DeligneMostow}, and with
Hirzebruch's computation for the Kummer covering of the plane branched along the complete
quadrilateral with exponent five~\cite[\S\S1--3, arrangement~I and surface $Y_1$, pp.~133--134]{Hirzebruch}, which is the surface $\hat X_{\mathrm I}$ of Barthel, Hirzebruch and
H\"ofer, a $5^5$-sheeted covering of the plane blown up in four points,
with $e=15\cdot125$ and $K^2=45\cdot125$~\cite[\S3.1, D, pp.~108--109]{BHH}.  The values $L_0^2=\tfrac15$ and
$e_{\mathrm{orb}}=\tfrac35$ are the entries for these weights in \Cref{tab:DM}.  The proofs
in this paper use only \Cref{prop:canonical,prop:ball}.
\end{remark}

\subsection{Curves on the ball quotient}
\label{ss:curves}

For the induced Ricci bound on submanifolds of the ball, see
Cadorel~\cite[Propositions~2.4 and 3.1]{Cadorel}.

\begin{lemma}\label{lem:curves}
Let $B\subset X'_{\C}$ be an irreducible curve, $\nu\colon\widetilde B\to X'_{\C}$ its
normalization and $g$ the genus of $\widetilde B$.  Then
\[
2g-2\ \ge\ 2\deg\nu^*\pi^*\bigl(\tfrac1{10}D\bigr)\ =\ \tfrac15\deg\nu^*\pi^*D\ >\ 0 .
\]
Equality holds if and only if $\nu$ is an immersion and $\nu(\widetilde B)$ is totally
geodesic for the metric of constant holomorphic sectional curvature of
\Cref{prop:ball}.  In particular $g\ge2$.
\end{lemma}

\begin{proof}
Let $g_{\mathbb B}$ be the invariant Kähler metric on $\mathbb B$
with constant holomorphic sectional curvature $-1$.  In this
normalization the Ricci tensor on the complex $n$-ball is
$-(n+1)/2$ times the metric~\cite[\S7.4, p.~1585, after (20)]{KoziarzNguyen}.
Thus $\mathrm{Ric}(g_{\mathbb B})=-\tfrac32g_{\mathbb B}$.
By \Cref{prop:ball} the metric descends
to a Kähler metric on $X'(\C)$, which we denote by the same letter, with Kähler form
$\omega$.  Its Ricci form is $-\tfrac32\omega$ and represents $2\pi c_1(X')$, so
\begin{equation}\label{eq:c1K}
c_1(K_{X'})=\tfrac3{4\pi}[\omega]\quad\text{in }H^2(X'(\C),\R).
\end{equation}

Let $z$ be a local coordinate on $\widetilde B$.  Write
$\nu^*g_{\mathbb B}=\rho\,|dz|^2$ with $\rho\ge0$, where
$|dz|^2=(d\operatorname{Re}z)^2+(d\operatorname{Im}z)^2$; then
$\nu^*\omega=\tfrac i2\rho\,dz\wedge d\bar z$, and $\rho$ is the squared length of the
image under $d\nu$ of the real tangent vector $\partial/\partial\operatorname{Re}z$.  Since
$\nu$ is holomorphic and nonconstant, the zeros of $d\nu$ are isolated; if $d\nu$ vanishes
to order $k$ at $z=0$, then the holomorphic tangent vector $d\nu(\partial_z)$ equals $z^kV$
with $V$ a nonvanishing holomorphic vector field along $\nu$, and $\rho=|z|^{2k}\rho_1$ with
$\rho_1$ smooth and positive near $0$.  Under a change of coordinate $\rho$ is multiplied by $|dz/dz'|^2$, so the local
functions $\rho$ define a singular Hermitian metric on the tangent bundle of
$\widetilde B$, and the current $\Theta=\tfrac i{2\pi}\partial\bar\partial\log\rho$ is
globally defined.  If $\rho_0$ is a smooth Hermitian metric on the tangent bundle, then
$\tfrac i{2\pi}\partial\bar\partial\log\rho_0$ represents $c_1(K_{\widetilde B})$, and
$\log(\rho/\rho_0)$ is a global integrable function, so that
$\Theta-\tfrac i{2\pi}\partial\bar\partial\log\rho_0=\tfrac i{2\pi}\partial\bar\partial\log(\rho/\rho_0)$
is $\partial\bar\partial$ of a distribution on the compact surface $\widetilde B$ and has
integral zero (pair it with the constant function $1$); hence
\[
\int_{\widetilde B}\Theta=\deg K_{\widetilde B}=2g-2 .
\]
Near a zero of order $k$ of $d\nu$, the Poincar\'e--Lelong formula
$\tfrac i{2\pi}\partial\bar\partial\log|z|^2=\delta_0$ gives
$\Theta=k\,\delta_0+\tfrac i{2\pi}\partial\bar\partial\log\rho_1$.  Hence
$\Theta=\sum_pk_p\delta_p+\theta$, where $k_p$ is the order of vanishing of $d\nu$ at $p$
and $\theta$ is a continuous $(1,1)$-form.  Away from the zeros of $d\nu$, the metric
$\rho|dz|^2$ has Gaussian curvature $\kappa=-\tfrac2\rho\,\partial_z\partial_{\bar z}\log\rho$,
and therefore
\[
\theta=\tfrac i{2\pi}\bigl(\partial_z\partial_{\bar z}\log\rho\bigr)\,dz\wedge d\bar z
=-\tfrac{\kappa}{2\pi}\,\nu^*\omega .
\]
At an immersion point of $\nu$, take a unit $(1,0)$ tangent vector
$u$ on the local embedded branch.  The Gauss equation~\ref{GH}
in the form used by Mok and Ng~\cite[\S2.2, proof of Proposition~2.1,
p.~6]{MokNg} gives
$\kappa=-1-\|\sigma(u,u)\|^2$,
where $\sigma$ is the complex second fundamental form.  Since $u$
spans the tangent line, $\kappa\le-1$ with equality precisely when
$\sigma$ vanishes at that point.  Hence
$\theta\ge\tfrac1{2\pi}\nu^*\omega$ away from the zeros of $d\nu$, and by continuity on all
of $\widetilde B$.  Integrating,
\[
2g-2=\sum_pk_p+\int_{\widetilde B}\theta\ \ge\ \frac1{2\pi}\int_{\widetilde B}\nu^*\omega
=\frac23\deg\nu^*K_{X'} ,
\]
the last equality by~\eqref{eq:c1K}.  By \Cref{prop:canonical}(a),
$\deg\nu^*K_{X'}=\tfrac3{10}\deg\nu^*\pi^*D$, so
$2g-2\ge\tfrac15\deg\nu^*\pi^*D=2\deg\nu^*\pi^*(\tfrac1{10}D)$.  This is positive because
$\pi^*D$ is ample.  Equality holds if and only if $\sum_pk_p=0$ and $\kappa\equiv-1$, that
is, if and only if $\nu$ is an immersion with vanishing second fundamental form, which
means that $\nu(\widetilde B)$ is totally geodesic.
\end{proof}

\subsection{Fields of definition of lifts}
\label{ss:lifts}

For a comparison with discriminant bounds on normalized point closures in
Vojta's inequality for stacks, see Abramovich and V\'arilly-Alvarado
\cite[Propositions~2.3 and 3.2]{AbramovichVarillyLevel}.
Here the five unit characters give an explicit ramification test.

\begin{lemma}\label{lem:lift}
Let $K$ be a number field and $P\in U(K)$.  Let $L=K(\zeta_5,\alpha_1,\dots,\alpha_5)$, where
$\zeta_5$ is a primitive fifth root of unity and $\alpha_i^5=u_i(P)$.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L/K$ is Galois of degree dividing $4\cdot5^5$, and every point $Q\in X'(\Qbar)$ with
$\pi(Q)=P$ satisfies $\Q(Q)\subseteq L$;
\item for a finite place $v$ of $K$ not above $5$, the ramification index of $v$ in $L$ is
$5$ if $v\in S_5(P)$ and $1$ otherwise;
\item $d(L)\le d(K)+\tfrac45\Rs(P)+6\log5$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $L$ is the splitting field over $K$ of $\prod_i(T^5-u_i(P))$, so $L/K$ is Galois;
$[K(\zeta_5):K]$ divides $4$ and $[L:K(\zeta_5)]$ divides $5^5$ by Kummer theory.  By
\Cref{prop:cover}(b), the points of $X'$ above $P$ correspond to the tuples
$(z_1,\dots,z_5)\in\Qbar^5$ with $z_i^5=u_i(P)$; each $z_i$ is $\zeta_5^{c_i}\alpha_i$ for
some $c_i$, so these points are defined over $L$.

(b) Let $v\nmid5$, and let $K_v^{\mathrm{ur}}$ be the maximal unramified extension of the
completion $K_v$; it contains $\zeta_5$.  Let $\varpi$ be a uniformizer of $K_v$.  Write
$u_i(P)=\epsilon_i\varpi^{n_i}$ with $\epsilon_i$ a unit and $n_i=v(u_i(P))$.  Each
$\epsilon_i$ has a fifth root in $K_v^{\mathrm{ur}}$ by Hensel's lemma, since the residue
characteristic is not $5$.  Hence the compositum of $L$ with $K_v^{\mathrm{ur}}$ is
$K_v^{\mathrm{ur}}(\varpi^{n_1/5},\dots,\varpi^{n_5/5})$, which is $K_v^{\mathrm{ur}}$ if
$5\mid n_i$ for all $i$ and $K_v^{\mathrm{ur}}(\varpi^{1/5})$, totally ramified of degree $5$,
otherwise.  So the ramification index is $1$ or $5$, and it is $1$ exactly when every
$v(u_i(P))$ is divisible by $5$.  By \Cref{lem:units}(b) this holds if and only if
$v(t_m(P))$ and $v(1-t_m(P))$ are divisible by $5$ for every $m$.  For
$t\in K\smallsetminus\{0,1\}$ one has $\{v(t),v(1-t)\}\subseteq\{0,c_v(t),-c_v(t)\}$ and
$c_v(t)\in\{0,v(t),v(1-t),-v(t)\}$: if $v(t)>0$ then $v(1-t)=0$ and $c_v(t)=v(t)$; if
$v(t)<0$ then $v(1-t)=v(t)=-c_v(t)$; if $v(t)=0$ then $v(1-t)\ge0$ and $c_v(t)=v(1-t)$.
Hence $v(t)$ and $v(1-t)$ are both divisible by $5$ if and only if $c_v(t)$ is.  So the
ramification index is $1$ exactly when $v\notin S_5(P)$.

(c) Apply \Cref{lem:disc}(iii) to $L/K$.  For $v\nmid5$ the summand is $\tfrac45\lambda_v$ if
$v\in S_5(P)$ and $0$ otherwise, by~(b); these summands add up to at most $\tfrac45\Rs(P)$.
For $v\mid5$ the ramification index $e_v$ divides $4\cdot5^5$, so $v_{K_v}(e_v)\le5\,e(K_v/\Q_5)$
and the summand is at most $(1+5e(K_v/\Q_5))\lambda_v$.  With $\lambda_v=f(K_v/\Q_5)\log5/[K:\Q]$
and $\sum_{v\mid5}e(K_v/\Q_5)f(K_v/\Q_5)=[K:\Q]$, the sum over $v\mid5$ is at most $6\log5$.
\end{proof}

\subsection{Proof of Theorem A and Corollary A}
\label{ss:proofA}
Let $b\ge1$ and $\varepsilon>0$.  Since the inequalities become stronger as $\varepsilon$
decreases, we may assume that $\varepsilon\le1$ and that $\varepsilon$ is rational.  Put
$r=4\cdot5^5\,b$.  All constants below depend only on $\varepsilon$ and $b$.

\emph{The surface.}  Apply \Cref{thm:vojta} to $Y=X'$ over $k=\Q$, which is smooth,
projective and integral by \Cref{prop:cover}(b), with the ample divisor $A=\pi^*D$, the
degree bound $r$ and $\varepsilon/20$.  This gives a proper Zariski-closed subset
$Z_0\subsetneq X'$ and a constant $C_0$.

\emph{The exceptional curves.}  Let $B_1,\dots,B_s$ be the irreducible components of
$Z_0\otimes\Qbar$ of dimension one, and $F_0$ the finite set of its components of
dimension zero.  Choose a number field $K_1$ over which every $B_j$, its normalization
$\nu_j\colon\widetilde B_j\to X'$ and every point of $F_0$ are defined; each $\widetilde B_j$ is
then a smooth, projective and geometrically integral curve over $K_1$.  By
\Cref{lem:curves}, the $\Q$-divisor
\[
G_j=K_{\widetilde B_j}-\bigl(2-\tfrac\varepsilon4\bigr)\nu_j^*\pi^*\bigl(\tfrac1{10}D\bigr)
\]
on $\widetilde B_j$ has degree at least $\tfrac\varepsilon4\deg\nu_j^*\pi^*(\frac1{10}D)>0$, so it
is ample and $h_{G_j}\ge-c_j$ on $\widetilde B_j(\Qbar)$ by~\ref{W:pos}.  Apply
\Cref{thm:vojta} to $Y=\widetilde B_j$ over $k=K_1$, with the ample divisor
$A_j=\nu_j^*\pi^*D$, the degree bound $r$ and $\varepsilon/40$; this gives a finite set
$Z_j\subset\widetilde B_j$ and a constant $C_j$.  Let $F_1$ be the finite set of points of
$X'(\Qbar)$ consisting of $F_0$, the images $\nu_j(Z_j)$ and the singular points of the
curves $B_j$.

\emph{Heights.}  For $Q\in X'(\Qbar)$ with $\pi(Q)=P\in U(\Qbar)$, \Cref{lem:height},
\Cref{prop:canonical}(a) and~\ref{W:funct},~\ref{W:add} give
\begin{equation}\label{eq:hts}
h_{K_{X'}}(Q)=\tfrac3{10}h_{\pi^*D}(Q)+O(1)=3H(P)+O(1),\qquad h_{\pi^*D}(Q)=10H(P)+O(1),
\end{equation}
and for $y\in\widetilde B_j(\Qbar)$ with $\nu_j(y)=Q$,
$h_{\nu_j^*\pi^*(\frac1{10}D)}(y)=H(P)+O(1)$ and $h_{A_j}(y)=10H(P)+O(1)$.

\emph{The inequalities.}  Let $K$ be a number field with $[K:\Q]\le b$ and $P\in U(K)$.  Let
$L$ be as in \Cref{lem:lift} and $Q\in X'(L)$ a point with $\pi(Q)=P$.  Then
$[\Q(Q):\Q]\le[L:\Q]\le r$ and, by \Cref{lem:disc}(i) and \Cref{lem:lift}(c),
\begin{equation}\label{eq:dQ}
d(\Q(Q))\le d(L)\le d(K)+\tfrac45\Rs(P)+6\log5 .
\end{equation}
\emph{Case 1: $Q\notin Z_0$.}  By the choice of $Z_0$, by~\eqref{eq:hts} and
by~\eqref{eq:dQ},
\[
3H(P)\le d(\Q(Q))+\tfrac\varepsilon{20}\cdot10H(P)+C_0+O(1)
\le d(K)+\tfrac45\Rs(P)+\tfrac\varepsilon2H(P)+O(1).
\]
The term $\tfrac\varepsilon{20}h_A(Q)$ is absorbed into the left-hand side because $h_A(Q)$ is,
up to a bounded error, the multiple $10H(P)$ of the left-hand side.  So
$(3-\tfrac\varepsilon2)H(P)\le d(K)+\tfrac45\Rs(P)+O(1)$.

\emph{Case 2: $Q\in F_1$.}  There are only finitely many such $Q$, hence finitely many such
$P$, and $H(P)$ is bounded on them.

\emph{Case 3: $Q\in B_j\smallsetminus F_1$ for some $j$.}  Since $Q$ is a smooth point of
$B_j$, there is a unique $y\in\widetilde B_j(\Qbar)$ with $\nu_j(y)=Q$; by uniqueness it is
fixed by the Galois group of $\Qbar$ over $K_1(Q)$, so $K_1(y)\subseteq K_1(Q)=K_1\Q(Q)$.
Thus $[K_1(y):K_1]\le[\Q(Q):\Q]\le r$, and $y\notin Z_j$ because $Q\notin\nu_j(Z_j)$.  By the
choice of $Z_j$ and $C_j$,
\[
h_{K_{\widetilde B_j}}(y)\le d(K_1(y))+\tfrac\varepsilon{40}h_{A_j}(y)+C_j .
\]
The left-hand side is at least $(2-\frac\varepsilon4)h_{\nu_j^*\pi^*(\frac1{10}D)}(y)-c_j
=(2-\frac\varepsilon4)H(P)-O(1)$.  By \Cref{lem:disc}(i),(ii) and~\eqref{eq:dQ},
$d(K_1(y))\le d(K_1\Q(Q))\le d(K_1)+d(\Q(Q))\le d(K)+\tfrac45\Rs(P)+O(1)$.  Hence
\[
\bigl(2-\tfrac\varepsilon4-\tfrac\varepsilon4\bigr)H(P)\le d(K)+\tfrac45\Rs(P)+O(1).
\]

Since $H(P)\ge0$ and $3-\frac\varepsilon2\ge2-\frac\varepsilon2\ge2-\varepsilon$, every
$P\in U(K)$ satisfies $(2-\varepsilon)H(P)\le d(K)+\tfrac45\Rs(P)+C$ for a constant $C$
depending only on $\varepsilon$ and $b$.  This is~(a).

For~(b) let $Z=\pi(Z_0)\cap U$.  As $\pi$ is finite and $Z_0\ne X'$, $\pi(Z_0)$ is a
Zariski-closed subset of $X$ of dimension at most one, so $Z$ is a proper Zariski-closed
subset of $U=M_{0,5}$, defined over $\Q$.  If $P\notin Z$, no point above $P$ lies in $Z_0$,
and Case~1 gives $(3-\varepsilon)H(P)\le(3-\frac\varepsilon2)H(P)\le d(K)+\frac45\Rs(P)+C$
after enlarging $C$.  This proves Theorem~A. \qed

\begin{proof}[Proof of Corollary~A]
Let $\varepsilon_1=\min(\varepsilon,1)$ and apply Theorem~A(a) with $b=[K:\Q]$ and $\varepsilon_1$:
$(2-\varepsilon_1)H(P)\le d(K)+\tfrac45\Rs(P)+C$.  Dividing by $2-\varepsilon_1\ge1$,
\[
H(P)\le\frac{4/5}{2-\varepsilon_1}\,\Rs(P)+d(K)+C,\qquad
\frac{4/5}{2-\varepsilon_1}-\frac25=\frac25\cdot\frac{\varepsilon_1}{2-\varepsilon_1}\le\varepsilon .
\]
Since $\Rs(P)\ge0$, this gives $H(P)\le(\tfrac25+\varepsilon)\Rs(P)+C'$ with $C'=d(K)+C$.
\end{proof}

\section{Sharpness for five points}
\label{sec:sharp}

\subsection{A curve of configurations}
For $t\in\Qbar\smallsetminus\{0,1,\tfrac12\}$ the points $0,1,\infty,t,1-t$ are distinct; put
$P(t)=(0,1,\infty,t,1-t)$.  Its point in $U$ is $(x,y)=(t,1-t)$, so these configurations
form the curve $C^\circ=\{x+y=1\}\cap U$.

\begin{lemma}\label{lem:Pt}
For $t\in\Qbar\smallsetminus\{0,1,\tfrac12\}$,
\[
t_1=\frac{t}{2t-1},\quad t_2=\frac{1-t}{1-2t},\quad t_3=\frac{(1-t)^2}{1-2t},\quad
t_4=1-t,\quad t_5=t,
\]
where $t_m=t_m(P(t))$, and
\[
1-t_1=\frac{t-1}{2t-1},\quad 1-t_2=\frac{-t}{1-2t},\quad 1-t_3=\frac{-t^2}{1-2t}.
\]
Moreover $H(P(t))=\tfrac35h(t)+O(1)$.
\end{lemma}

\begin{proof}
The formulae follow by substituting $x=t$, $y=1-t$ in \Cref{lem:height}; for instance
$1-t_3=\bigl(1-2t-(1-t)^2\bigr)/(1-2t)=-t^2/(1-2t)$.  For a rational function
$\phi\in\Qbar(T)$ of degree $d$, viewed as a morphism $\PP^1\to\PP^1$, one has
$\phi^*\cO(1)\cong\cO(d)$, so $h(\phi(t))=d\,h(t)+O_\phi(1)$ by~\ref{W:funct},~\ref{W:add}
and~\ref{W:P1}.  The functions $t_1,t_2,t_4,t_5$ have degree one in $t$, and $t_3$ has
degree two, its numerator $(1-T)^2$ and denominator $1-2T$ being coprime.  Hence
$\sum_mh(t_m)=6h(t)+O(1)$ and $H(P(t))=\tfrac6{10}h(t)+O(1)$.
\end{proof}

\begin{lemma}\label{lem:contactsPt}
Let $K$ be a number field, $t\in K\smallsetminus\{0,1,\tfrac12\}$, and $v$ a finite place
of $K$ not above $2$.  At most one of the numbers $v(t)$, $v(1-t)$, $-v(t)$, $v(1-2t)$ is
positive; let $a_v(t)$ be the positive one, or $0$ if there is none.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $a_v(t)=0$, then $c_v(t_m)=0$ for all $m$.
\item If $a_v(t)=a>0$, then every $c_v(t_m)$ lies in $\{0,a,2a\}$, and at least one of them
equals $a$.
\end{enumerate}
In particular $v\in S_5(P(t))$ if and only if $a_v(t)>0$ and $5\nmid a_v(t)$.
\end{lemma}

\begin{proof}
Since $v(2)=0$: if $v(t)>0$ then $v(1-t)=v(1-2t)=0$; if $v(1-t)>0$ then $v(t)=0$ and
$v(1-2t)=v(2(1-t)-1)=0$; if $v(t)<0$ then $v(1-t)=v(1-2t)=v(t)<0$; if $v(1-2t)>0$ then
$2t\equiv1$ modulo $v$, so $v(t)=v(1-t)=0$.  This proves the first assertion.  Recall
that $c_v(s)=0$ if and only if $v(s)=v(1-s)=0$.  We use \Cref{lem:Pt}.

If $a_v(t)=0$, then $t$, $1-t$ and $1-2t$ are $v$-units, hence so are all $t_m$ and
$1-t_m$, and all $c_v(t_m)$ vanish.

If $v(t)=a>0$: $c_v(t_5)=c_v(t_4)=a$; $v(t_1)=a$, so $c_v(t_1)=a$; $v(t_2)=0$ and
$v(1-t_2)=a$, so $c_v(t_2)=a$; $v(t_3)=0$ and $v(1-t_3)=2a$, so $c_v(t_3)=2a$.

If $v(1-t)=a>0$: $c_v(t_5)=c_v(t_4)=a$; $v(t_1)=0$ and $v(1-t_1)=a$; $v(t_2)=a$; $v(t_3)=2a$.
So the contacts are $a,a,a,a,2a$.

If $-v(t)=a>0$: $c_v(t_5)=c_v(t_4)=a$; $v(t_1)=v(1-t_1)=0$ and $v(t_2)=v(1-t_2)=0$, so
$c_v(t_1)=c_v(t_2)=0$; $v(t_3)=-2a+a=-a$, so $c_v(t_3)=a$.

If $v(1-2t)=a>0$: $t$ and $1-t$ are $v$-units with $t\equiv1-t\equiv\tfrac12\not\equiv0,1$, so
$c_v(t_4)=c_v(t_5)=0$; $v(t_1)=v(t_2)=v(t_3)=-a$, so $c_v(t_1)=c_v(t_2)=c_v(t_3)=a$.

For the last assertion: $5$ divides $2a$ if and only if it divides $a$.
\end{proof}

\subsection{An elliptic Belyi map}

The enumeration of degree-six genus-one Belyi passports is given by
Musty, Schiavone, Sijsling and Voight~\cite[\S\S1.2--1.3, Table~1.3.1]{MustyEtAl}.
The form of the map below is that of the quadratic correspondence of
Vid\=unas and He~\cite[\S2, (2.1)]{VidunasHe}.

\begin{lemma}\label{lem:belyi}
Let $B$ be the elliptic curve $Y^2=X(X^2-2X+5)$ with origin $O$ at infinity,
and put $T=(0,0)$.  The function
\[
s=\frac{Y(X^2-4X-1)}{8X},\qquad f=\frac{1+s}{2}
\]
has degree six and profile $(5,1)$ over $0,1,\infty$, and is unramified
elsewhere.  The point $Q=(7,2\sqrt{70})$ has infinite order over
$K_0=\Q(\sqrt{70})$.
\end{lemma}

\begin{proof}
The cubic on the right has distinct roots, so its smooth projective model
is elliptic.  The polynomial identity
\[
(X-1)^5(X-5)+64X=(X^2-4X-1)^2(X^2-2X+5)
\]
follows by expansion and gives $s^2-1=(X-1)^5(X-5)/(64X)$.
At $O$, $X$ and $Y$ have pole orders two and three, so $s$ has pole
order five.  At $T$, the equation shows that $Y$ is a uniformizer and
$X$ vanishes to order two, so $s$ has pole order one.  These are its
only poles.  At $X=1$ the two values $Y=\pm2$ give $s=1$ and $s=-1$.
The coordinate $X-1$ is a uniformizer at both points, since $2Y\ne0$.
At each of them one of $s-1,s+1$ is a unit, so the other has order
five.  At $X=5$ the same calculation with $Y=\pm10$ gives a
simple point in each finite fibre.  The three index-five points
contribute $3(5-1)=12=2\deg f$ to Riemann--Hurwitz.  Hence $f$ has no
further ramification.

Substitution verifies the equation for $Q$.  The duplication formula for
$Y^2=X^3-2X^2+5X$ gives
\[
X(2Q)=\frac{(7^2-5)^2}{4\cdot280}=\frac{121}{70}.
\]
The cubic stays squarefree modulo $7$, and $K_0$ has a unique place $v$
above $7$, of ramification index two and residue degree one, by
Eisenstein's criterion for $X^2-70$.  Thus $W=2Q$ has $v(X(W))=-2$
and reduces to $O$ on the good model.  In the formal parameter at
$O$, the formal logarithm converges and is an isometry on the maximal
ideal: a coefficient of degree $m$ in the logarithm belongs to
$m^{-1}\mathcal O_{K_0,v}$, by integration of the invariant differential,
and $m-1>2\,\operatorname{ord}_7(m)$ for $m\ge2$.  The linear term
therefore has strictly smallest valuation at a nonzero parameter
in the maximal ideal.  Since $e(K_{0,v}/\Q_7)=2<7-1$, the formal
logarithm is a homomorphism from the kernel of reduction to
$(K_{0,v},+)$~\cite[\S5.2.2, pp.~28--29, including Proposition~5.18]{CLXY}.
Since $W\ne O$, its logarithm is nonzero, proving infinite order.
\end{proof}

\subsection{The residual divisor}

For $\mathcal V=\{0,1,\infty\}$ or $\mathcal V=\{0,1,\infty,u\}$
with $u\in\Q\setminus\{0,1\}$,
write $\mathcal R_{\mathcal V}(t)$ for the sum of $\lambda_v$ over finite
places at which $t$ has positive contact with a point of $\mathcal V$
to an order not divisible by $5$.  Contact with $a\in\Q$ is computed by
the equation of its section on $\PP^1$, and contact with $\infty$ by
the equation of the section at infinity.  We ignore a fixed finite set
of places where these sections meet.  Changing the set by finitely
many places changes the count by a bounded amount.

\begin{lemma}\label{lem:residual}
With $f$ as above, let $B_5$ be the sum of its three index-five points and
put $D_{\mathcal V}=f^*(\sum_{a\in\mathcal V}[a])-5B_5$.  For
$R\in B(K_0)$ with $f(R)\notin\mathcal V$,
\[
\mathcal R_{\mathcal V}(f(R))\le h_{D_{\mathcal V}}(R)+O_{\mathcal V}(1)
=\bigl(|\mathcal V|-\tfrac52\bigr)h(f(R))+O_{\mathcal V}(1).
\]
\end{lemma}

\begin{proof}
Riemann--Hurwitz gives $4B_5\sim 2f^*[\infty]$, since $K_B\sim0$.
In particular $B_5\sim_{\Q}\tfrac12 f^*[\infty]$.
The divisor $D_{\mathcal V}$ is reduced and effective (for
$\mathcal V=\{0,1,\infty,u\}$, $f$ is unramified over $u$ by
\Cref{lem:belyi}) and satisfies
\[
D_{\mathcal V}\sim_{\Q}\bigl(|\mathcal V|-\tfrac52\bigr)f^*[\infty].
\]
The equality of heights up to $O_{\mathcal V}(1)$ follows by
functoriality and rational linear equivalence.

Spread out the morphism and the marked divisors on the source and
target over the integers of $K_0$ away from a finite set of finite
places.  After enlarging the set, the curves have smooth proper
models, the target marks have disjoint reductions, and the reduced
geometric points above them have disjoint reductions.  The identities
of pullback divisors hold on these models: the horizontal coefficients
are the generic ones and the images of the finitely many vertical
discrepancies can be deleted.  For distinctness and the local
equations one can first split the marked points over a finite
extension, and discard its ramified primes.  Computing a valuation
at a place above a retained place then preserves it, since the
ramification index is one.  The counting and height calculation
uses the divisor $D_{\mathcal V}$ over $K_0$.

At a retained place the section of $R$ can meet at most one point
of the geometric reduced fibre over the target mark met by $f(R)$.
A contact of multiplicity $m$ at an index-five point pulls back the
target equation with order $5m$.  A visible contact therefore lies
in $D_{\mathcal V}$ and costs at most the full count of its
intersection with that divisor.  The finitely many other places
contribute $O_{\mathcal V}(1)$ to the radical.  The full count is
at most $h_{D_{\mathcal V}}+O(1)$ by \Cref{lem:Nh}.
\end{proof}

\subsection{Proofs of Theorems B and D}

Write $W=2Q$ and $t_n=f([n]W)$, discarding finitely many $n$ over
any fixed finite set of target values.  We use the canonical height
$\hat h$ for $[O]$ on $B$ \cite[Chapter~9]{BombieriGubler},
\cite[Part~B]{HindrySilverman}.  Since $T$ is of order two,
$f^*[\infty]=5[O]+[T]\sim_{\Q}6[O]$.  Thus
\begin{equation}\label{eq:sharp-tate}
h(f(R))=6\hat h(R)+O(1).
\end{equation}
In particular $h(t_n)=6n^2\hat h(W)+O(1)\to\infty$.
The calculation uses the symmetric class $[O]$ and its quadratic
canonical height.

\begin{proof}[Proof of Theorem B]
Take $P_n=(0,1,\infty,t_n,1-t_n)$.  By \Cref{lem:Pt,lem:contactsPt},
$H(P_n)=\tfrac35h(t_n)+O(1)$ and $\Rs(P_n)$ agrees with
$\mathcal R_{\{0,1,\infty,1/2\}}(t_n)$ up to a bounded error.
The one value $t_n=1/2$, as well as $0,1,\infty$, is discarded
before forming a configuration.  \Cref{lem:residual} gives
\[
\Rs(P_n)\le\tfrac32 h(t_n)+O(1)=\tfrac52H(P_n)+O(1).
\]
If $c<0$, then $(2-\varepsilon)H-c\Rs\ge(2-\varepsilon)H$
for $0<\varepsilon<2$.  If $0\le c<4/5$, fix
$0<\varepsilon<2-\tfrac52c$.  In this case
$(2-\varepsilon)H(P_n)-c\Rs(P_n)\ge
(2-\varepsilon-\tfrac52c)H(P_n)-O_c(1)$ tends to infinity.
The fixed term $d(K_0)$ can be included in the constant.
For the fixed-field ceiling, Corollary~A gives the upper bound for
every field.  Along the same sequence, for $0\le a<2/5$,
$H-a\Rs\ge(1-\tfrac52a)H-O_a(1)\to\infty$.
For $a<0$, use $H-a\Rs\ge H$.  When testing an infimum of
ceilings with a loss, choose the loss so that the resulting coefficient
is still strictly below $2/5$.
\end{proof}

\begin{proof}[Proof of Theorem D]
Fix $c<4/5$.  If $c<0$, choose any $0<\varepsilon<3$.
If $0\le c<4/5$, choose $0<\varepsilon<3-\tfrac{15}4c$.
Now fix $Z$ and $C$ as in the statement.  In the affine coordinates
$(x,y)$ on $M_{0,5}$, infinitely many fibres $y=u$ with
$u\in\Q\setminus\{0,1\}$ have dense union.  For example a polynomial
vanishing on all these fibres would have each coefficient in $x$
vanishing at infinitely many $u$.  Choose one fibre not contained
in $Z$.  Its intersection with $Z$ is finite.

On $P_u(t)=(0,1,\infty,t,u)$ the cross-ratios of
\Cref{lem:height} are
\[
\frac{1-u}{t-u},\quad \frac{u}{u-t},\quad
\frac{u(t-1)}{t-u},\quad u,\quad t.
\]
Four have degree one in $t$, so $H(P_u(t))=\tfrac25h(t)+O_u(1)$.
At a place where $0,1,\infty,u$ have distinct reductions, the
three fractional linear functions have good reduction (their
determinants are units).  Their inverse images of $0,1,\infty$
are subsets of $\{0,1,\infty,u\}$.  Each such contact has the
same order as the parameter contact, by the fractional linear
change of local coordinate.  The cross-ratio $t$ detects all contacts
at $0,1,\infty$, and the first fractional linear function detects
the contact at $u$.  Hence $\Rs(P_u(t))$ equals
$\mathcal R_{\{0,1,\infty,u\}}(t)$ up to $O_u(1)$.

Using $t=t_n$ now gives
\[
\Rs(P_u(t_n))\le\tfrac32h(t_n)+O_u(1)
=\tfrac{15}4 H(P_u(t_n))+O_u(1).
\]
The heights tend to infinity and the sequence eventually avoids the
finitely many parameter values in $Z$ and at the deleted marks.
For $c<0$ use nonnegativity of $\Rs$.  For $c\ge0$ the difference
$(3-\varepsilon)H-c\Rs$ is bounded below by
$(3-\varepsilon-\tfrac{15}4c)H-O_{c,u}(1)$.
Both lower bounds tend to infinity.
Over a fixed field Theorem~A(b) gives the upper ceiling: for each
$\eta>0$ choose a small positive loss so that
$(4/5)/(3-\varepsilon)\le 4/15+\eta$.  For any actual coefficient
$a<4/15$ and any proper $Z$, on the chosen fibre one has
$H-a\Rs\ge (1-\tfrac{15}4a)H-O_{a,u}(1)$ if $a\ge0$, and
$H-a\Rs\ge H$ if $a<0$.  As in the all-points case a sufficiently
small loss tests every proposed ceiling below $4/15$.
\end{proof}

\subsection{Proof of Corollary B}

\begin{proof}
Take $R_j=T+[7^j]W$ and $t_j=f(R_j)$.  At the place $v$ over $7$,
the formal logarithm used in \Cref{lem:belyi} gives
\[
i_v(R_j,T)=v\bigl(\log_B([7^j]W)\bigr)=2j+O(1).
\]
Here translation by $T$ identifies the local parameter with the formal
parameter at $O$.  The point $T$ is a simple pole, hence belongs with
coefficient one to $D_{\mathcal V}$ for every $\mathcal V$ under
consideration.  As $R_j$ approaches $T$ in $K_{0,v}$, the local
height of this effective divisor is
$\lambda_v i_v(R_j,T)+O_{\mathcal V}(1)=j\log 7+O_{\mathcal V}(1)$.
Indeed, near $T$ a local equation of $D_{\mathcal V}$ is a parameter
at $T$ times a unit, and $\lambda_v=\log 7/2$.  The sum of the
local heights at the other excluded places is bounded below, by
effectivity and compactness at each such place.  At each retained
place the local height is the intersection term with the model.
We may therefore leave $v$ out of the full count in the proof of
\Cref{lem:residual}, paying at most $\lambda_v$ for the radical
there.  This gives
\[
\mathcal R_{\mathcal V}(t_j)\le\tfrac32h(t_j)-j\log7+O_{\mathcal V}(1)
\qquad (|\mathcal V|=4).
\]
The equality of the global height with the sum of local heights is used
with the same divisor and good model as in \Cref{lem:residual}
\cite[Propositions~2.3.9 and~2.7.18, Example~2.7.20]{BombieriGubler}.
By \eqref{eq:sharp-tate} and the invariance of $\hat h$ under translation
by torsion, $h(t_j)=6\cdot7^{2j}\hat h(W)+O(1)$.  On both families
$\log H=2j\log7+O(1)$, with a constant depending on the fixed $u$
for the family $P_u(t_j)$.  Substituting the two height degrees
and the respective four-point sets $\mathcal V$ gives
\[
\begin{aligned}
\Rs(0,1,\infty,t_j,1-t_j)
   &\le \tfrac52 H-\tfrac12\log H+O(1),\\
\Rs(P_u(t_j))
   &\le \tfrac{15}4 H-\tfrac12\log H+O_u(1).
\end{aligned}
\]
In the second line choose $u$ after the proposed exceptional
set as in Theorem~D.  Only finitely many $j$ are discarded,
since the heights tend to infinity.  Multiplying the two
inequalities by $4/5$ yields the asserted deficits.  On this
fixed field $d(K_0)$ is constant and does not affect either obstruction.
\end{proof}

\begin{remark}\label{rem:consequences}
Theorem~B implies that slope $2$ in Theorem~A(a) is optimal over $K_0$.
Indeed, $2H(P_n)-\tfrac45\Rs(P_n)\ge-O(1)$, so raising the slope by a
positive constant gives a difference tending to infinity.  Moreover, if
$0<\varepsilon<1$ and $b\ge2$, the harmonic sequence satisfies
\[
(3-\varepsilon)H(P_n)-\tfrac45\Rs(P_n)\ge
(1-\varepsilon)H(P_n)-O(1)\longrightarrow\infty .
\]
Thus eventually its points lie in the closed set $Z(\varepsilon,b)$ of
Theorem~A(b).  Since the height tends to infinity, there are infinitely many
distinct such points on the irreducible curve $C^\circ$, so $C^\circ$
is contained in that set.
\end{remark}

\begin{remark}\label{rem:geodesic}
Let $C$ be the closure of $C^\circ$ in $X$, the strict transform of the line
$\xi+\eta=\zeta$.  This line contains none of $q_1,\dots,q_4$, so $C\sim\ell$,
$D\cdot C=6$ and $\deg(\tfrac1{10}D)|_C=\tfrac35$.  The curve $C$ meets $D$ at the crossing
points $(0:1:1)=\tilde\ell_1\cap\tilde\ell_5$ (where $t=0$) and
$(1:0:1)=\tilde\ell_2\cap\tilde\ell_4$ (where $t=1$), and at the points $(1:-1:0)$ of
$\tilde\ell_3$ (where $t=\infty$) and $(1:1:2)$ of $\tilde\ell_6$ (where $t=\frac12$).  On
$C$ the units restrict to $u_1=u_4=t$, $u_2=u_3=1-t$ and $u_5=2t-1$.
Work over $\Qbar$ for the following covering calculations.
Let $C'$ be the
normalization of an irreducible component of $\pi^{-1}(C)$.  By \Cref{prop:cover}(b) its
function field is $\Qbar(t)(t^{1/5},(1-t)^{1/5},(2t-1)^{1/5})$, of degree $125$ over
$\Qbar(t)$, because $t$, $1-t$ and $2t-1$ are pairwise non-associate primes of $\Qbar[t]$.  The
covering $C'\to C\cong\PP^1$ is ramified with index $5$ exactly over $t=0,1,\infty,\frac12$,
so $2g(C')-2=125\cdot(-2)+4\cdot25\cdot4=150$, while $\deg\pi^*(\frac1{10}D)|_{C'}=125\cdot\frac35=75$.
Thus equality holds in \Cref{lem:curves}, and the image of $C'$ in $X'$ is a totally
geodesic curve.  Similarly, the curve $B'$ with function field
$\Qbar(B)(f^{1/5},(1-f)^{1/5},(2f-1)^{1/5})$ is a covering of $B$ of degree $125$:
at the simple point above $0$, the simple point above $1$ and any point above $\frac12$, the
orders of $(f,1-f,2f-1)$ are $(1,0,0)$, $(0,1,0)$ and $(0,0,1)$, so these three functions are
independent modulo fifth powers, and Kummer theory gives the degree.  It is ramified
with index $5$ exactly at the nine points of $D_{\{0,1,\infty,1/2\}}$.  At the other
three points above $0,1,\infty$, the orders of $f$, $1-f$ and $1-2f$ are divisible by $5$.
It follows that
$2g(B')-2=9\cdot25\cdot4=900=2\cdot125\cdot6\cdot\frac35$; by the Riemann--Hurwitz formula the
induced map $B'\to C'$ of degree six is unramified.  Thus the configurations of Theorem~B admit lifts over $\Qbar$ to the
totally geodesic image of $C'$ in $X'$, along which the inequality of
\Cref{lem:curves} is an equality.
\end{remark}

\section{The angular ceiling for weighted configurations}
\label{sec:angular}

\subsection{Weights, the price class and the height}
\label{ss:weights}
Let $N\ge4$, $n=N-3$, and let $X_N=\overline M_{0,N}$ be the moduli space of stable
$N$-pointed curves of genus zero over $\Q$: a smooth projective variety of dimension $n$
containing $M_{0,N}$ as a dense open subset, whose complement $\partial X_N$ is a divisor
with simple normal crossings.  The components of $\partial X_N$ are the divisors $D_A$,
indexed by the \emph{stable partitions} $\{A,A^c\}$ of $\{1,\dots,N\}$, that is the
partitions with $2\le|A|\le N-2$~\cite[pp.~545--549, 551--552, Facts~1--2]{Keel}.
For the projective model over $\Q$ use~\cite[Theorem~2.1]{Hassett}
with $g=0$ and all weights one.  An automorphism fixes the labelled
tree and then each component, since each has at least three special
points.  Thus the moduli stack here is the moduli scheme.
  For a field $F$ of characteristic
zero, $M_{0,N}(F)$ is the set of $\mathrm{PGL}_2(F)$-orbits of configurations of $N$
distinct points of $\PP^1(F)$.  For $N=5$ this is the surface of \Cref{ss:surface}.

A \emph{weight system} is a vector $\mu=(\mu_1,\dots,\mu_N)$ of rational numbers with
$0<\mu_i<1$ and $\sum_i\mu_i=2$.  For $A\subseteq\{1,\dots,N\}$ put $\mu_A=\sum_{i\in A}\mu_i$.
For a stable partition, the side $A$ with $\mu_A\le1$ is its \emph{light side} (if
$\mu_A=1$ both sides are light), and
\[
\alpha_A=|1-\mu_A|
\]
is its \emph{angle}; the partition is \emph{resonant} if $\alpha_A=0$.  For $\alpha_A>0$
write $\alpha_A=p_A/q_A$ in lowest terms.  Put
\[
h_0(\mu)=\min_{\{A,A^c\}\ \text{stable}}\alpha_A,\qquad C_\mu=1-h_0(\mu),\qquad
c(\mu)=\tfrac12\bigl(1-h_0(\mu)\bigr).
\]
No integrality condition of Deligne--Mostow type is imposed in this section.

A \emph{coupling} for $\mu$ is a family of rational numbers $c_{ij}=c_{ji}$ $(i\ne j)$ with
$\sum_{j\ne i}c_{ij}=\mu_i$ for every $i$; then $\sum_{i<j}c_{ij}=1$.  For a stable
partition with light side $A$ put $\ell_A=\sum_{\{i,j\}\subseteq A}c_{ij}$.  If $\mu_A=1$,
both sides give the same value: summing the relations $\sum_jc_{ij}=\mu_i$ over $i\in A$
and over $i\in A^c$ gives $\mu_A-\mu_{A^c}=2\bigl(\ell_A-\ell_{A^c}\bigr)$, which is $0$.
The \emph{price class} is
\[
L_\mu=\sum_{\{A,A^c\}}\ell_A\,D_A ,
\]
a $\Q$-divisor on $X_N$, and the \emph{height} of $P\in M_{0,N}(\Qbar)$ is
$H_\mu(P)=h_{L_\mu}(P)$.  By \Cref{lem:L-good} below, the class of $L_\mu$ in
$\Pic(X_N)_\Q$ does not depend on the coupling.  For $N=5$ and
$\mu=(\tfrac25,\dots,\tfrac25)$ the coupling $c_{ij}=\tfrac1{10}$ gives
$L_\mu=\tfrac1{10}D$, so that $H_\mu=H+O(1)$ by \Cref{lem:height}.

Pair weights of this kind occur in Kawamata's construction on the
universal pointed curve~\cite[Lemmas~2--3 and Theorem~4]{KawamataSubadjunction}.
Koziarz and Nguyen~\cite[\S\S8.1--8.3, Proposition~8.5 and (22)]{KoziarzNguyen}
give the pair contribution to the boundary class in the nonresonant setting.

\begin{lemma}\label{lem:coupling}
Every weight system has a coupling with all $c_{ij}>0$.
\end{lemma}

\begin{proof}
The set $\Delta=\{x\in[0,1]^N:\sum_ix_i=2\}$ is the convex hull of the vectors
$e_i+e_j$ $(i<j)$.  Indeed, $\Delta$ is a polytope, hence the convex hull of its vertices.  At a
vertex $x$, $N$ linearly independent constraints are active, at most one of them the equation
$\sum_ix_i=2$, so at least $N-1$ of the constraints $0\le x_i\le1$ are tight; so at most one coordinate lies in $(0,1)$.  As $\sum_ix_i=2$ is
an integer, none does, and $x$ is a $0/1$ vector with exactly two entries $1$.  Conversely each
$e_i+e_j$ lies in $\Delta$.  The point $\mu$ lies in the relative interior of $\Delta$, which is
$\{x:0<x_i<1,\ \sum x_i=2\}$.  Let $\beta=\binom N2^{-1}\sum_{i<j}(e_i+e_j)$, a point of $\Delta$
with all coordinates $2/N$.  For $\tau>0$ small, $y=\mu+\tau(\mu-\beta)$ still lies in $\Delta$,
so $y=\sum_{i<j}c'_{ij}(e_i+e_j)$ with $c'_{ij}\ge0$ and $\sum c'_{ij}=1$.  Then
$\mu=(1+\tau)^{-1}(y+\tau\beta)=\sum_{i<j}c_{ij}(e_i+e_j)$ with
$c_{ij}=(1+\tau)^{-1}\bigl(c'_{ij}+\tau\binom N2^{-1}\bigr)>0$; reading off coordinates,
$\sum_{j\ne i}c_{ij}=\mu_i$.  The couplings form the set of solutions of a system of linear
equations with rational coefficients, and those with all $c_{ij}>0$ form a nonempty
relatively open subset of it; so there is a rational one.
\end{proof}

\subsection{Contacts and the three defects}
\label{ss:defects}
Fix a finite set $S_0$ of rational primes and a smooth projective
model $\mathcal X$ of $X_N$ over $\Z[1/S_0]$ in which the closures
$\mathcal D_A$ of the $D_A$ form a divisor with relative simple normal
crossings.  To see existence, spread out a projective embedding and
the finitely many labelled closed immersions
by~\cite[(8.8.2)(i),(ii), (8.10.5)(iv)]{EGAIV3}.
Form all their scheme-theoretic intersections $\mathcal D_I$,
where $I$ is a set of distinct boundary labels and
$\mathcal D_\varnothing=\mathcal X$.  All are projective over
the base.  Discard the images of those with empty generic fibre.
For each remaining $I$, its generic fibre is smooth of pure
dimension $n-|I|$.  By~\cite[(17.7.8)(ii)]{EGAIV4} we may make
all these morphisms smooth by a single further localization.
Their sources are quasi-compact, and relative dimension is locally
constant for a smooth morphism.  Any locus of wrong relative
dimension is closed with empty generic fibre, so its image too
can be discarded by properness.  All discarded images consist of
finitely many closed points.  Flatness now makes the generic fibres
schematically dense, so the spread-out divisors are the indicated
closures.

Each $\mathcal D_A$ is Cartier, being a smooth closed subscheme of
relative codimension one in the smooth ambient scheme over this
regular base.  At a geometric point on precisely the divisors
indexed by $I$, the common kernel of the fibre differentials of
their local equations is the tangent space of the fibre of
$\mathcal D_I$, of dimension $n-|I|$.  Thus the differentials are
independent and the equations extend to relative \'etale coordinates
by the smooth coordinate criterion.  This proves the required
relative simple normal crossings assertion.

Let $K$ be a number field and $P\in M_{0,N}(K)$.  For a finite
place $v$ of $K$ not above $S_0$, the point $P$ extends to a section $\tilde P$ of
$\mathcal X$ over the local ring of $v$, by the valuative criterion of properness; let
$a_{v,A}\ge0$ be the multiplicity at $v$ of the pullback $\tilde P^*\mathcal D_A$, the
\emph{order of contact} of $P$ with $D_A$ at $v$.  For $v$ above $S_0$ put $a_{v,A}=0$.
A place $v$ is a \emph{contact place} if $a_{v,A}>0$ for some $A$.  With
$\lambda_v=\log Nv/[K:\Q]$ define, for a place that is not a contact place, $e_v=1$; for a
contact place at which some $A$ with $a_{v,A}>0$ is resonant, $e_v=\infty$; and otherwise
\[
e_v=\operatorname{lcm}_{a_{v,A}>0}\frac{q_A}{\gcd(q_A,a_{v,A})}.
\]
Then put
\begin{align}
R^*_\mu(P)&=\sum_{v:\,e_v>1}\lambda_v,\label{eq:Rmu}\\
W_\mu(P)&=\sum_v\bigl(1-1/e_v\bigr)\lambda_v\qquad(1/\infty=0),\label{eq:Wmu}\\
J_\mu(P)&=\sum_{v\ \text{contact}}\Bigl(1-\min_{A:\,a_{v,A}>0}\alpha_Aa_{v,A}\Bigr)_+\lambda_v,\label{eq:Jmu}
\end{align}
where $(y)_+=\max(y,0)$.  All three are sums over finitely many places.

Another choice of $(S_0,\mathcal X)$ changes these three sums by
bounded amounts independent of $K$ and $P$.  Indeed, over a common
localization the models are of finite presentation.  The specified
identity of their generic fibres extends to an isomorphism after
inverting a finite set $S_1$ of primes including both original
sets~\cite[(8.8.2)(i), (8.8.2.5), (8.10.5)(i)]{EGAIV3}.
It identifies the labelled closures, since scheme-theoretic closure
commutes with this localization.  Uniqueness of extension of $P$
therefore identifies all contact orders away from $S_1$.  For
each of the three sums each local contribution for either model lies
in $[0,\lambda_v]$.  Thus the absolute change of each sum is at most
\[
 \sum_{p\in S_1}\sum_{v\mid p}\lambda_v
 =\sum_{p\in S_1}\frac{\sum_{v\mid p}f_v}{[K:\Q]}\log p
 \le\sum_{p\in S_1}\log p ,
\]
since $\sum_{v\mid p}e(K_v/\Q_p)f_v=[K:\Q]$, with $f_v$ the
residue degree over $p$.  We call
$J_\mu$ the \emph{angular defect}.  A contact of order $a$ with a divisor of angle $\alpha$
is charged $(1-a\alpha)_+$ by $J_\mu$, and $1-1/e$ by $W_\mu$.

\begin{lemma}\label{lem:JWR}
$J_\mu\le W_\mu$ and $J_\mu\le C_\mu\,R^*_\mu$.
\end{lemma}

\begin{proof}
We compare the contributions of a contact place $v$.  If some $A$ with $a_{v,A}>0$ is
resonant, then $e_v=\infty$, the contribution to $W_\mu$ and to $R^*_\mu$ is $\lambda_v$,
the contribution to $J_\mu$ is $\lambda_v$, and $h_0(\mu)=0$, so $C_\mu=1$.  Otherwise every
$A$ with $a_{v,A}>0$ has $\alpha_A=p_A/q_A>0$, and
\[
\alpha_Aa_{v,A}=\frac{p_Aa_{v,A}}{q_A}\ \ge\ \frac{a_{v,A}}{q_A}\ \ge\ \frac{\gcd(q_A,a_{v,A})}{q_A}\ \ge\ \frac1{e_v},
\]
so $\min_{A:\,a_{v,A}>0}\alpha_Aa_{v,A}\ge1/e_v$ and
$(1-\min_{A:\,a_{v,A}>0}\alpha_Aa_{v,A})_+\le1-1/e_v$.  This proves the
first inequality.  If the contribution to $J_\mu$ is positive, some $A$ with $a_{v,A}>0$ has
$p_Aa_{v,A}<q_A$; then $q_A\nmid a_{v,A}$, so $e_v>1$ and $v$ is counted in $R^*_\mu$, and the
contribution is at most $1-\min_A\alpha_A\le1-h_0(\mu)=C_\mu$ times $\lambda_v$.
\end{proof}

\subsection{The theorem}

\begin{theoremC}\label{thm:C}
Let $\mu$ be a weight system with $N\ge4$, let $b\ge1$ be an integer and $\varepsilon>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a constant $C$ such that
$(2-\varepsilon)\,H_\mu(P)\le d(K)+J_\mu(P)+C$ for every number field $K$ with $[K:\Q]\le b$
and every $P\in M_{0,N}(K)$.
\item There are a constant $C$ and a proper Zariski-closed subset $Z\subsetneq M_{0,N}$ such
that $(N-2-\varepsilon)\,H_\mu(P)\le d(K)+J_\mu(P)+C$ for every such $K$ and every
$P\in M_{0,N}(K)\smallsetminus Z$.
\item More generally, let $V\subseteq X_N\otimes\Qbar$ be an irreducible closed subvariety of
dimension $s\ge1$ meeting $M_{0,N}$.  There are a constant $C_V$ and a proper Zariski-closed
subset $W_V\subsetneq V$ such that $(s+1-\varepsilon)\,H_\mu(P)\le d(K)+J_\mu(P)+C_V$ for every
such $K$ and every $P\in M_{0,N}(K)$ lying in $V\smallsetminus W_V$.
\end{enumerate}
The constants depend on $\mu$, $b$, $\varepsilon$ (and $V$) and on the choice of
$(S_0,\mathcal X)$.
\end{theoremC}

The only arithmetic input of the proof is \Cref{thm:vojta}, which enters through
\Cref{prop:logvojta}; the geometric input is the pseudo-effectivity statement
\Cref{thm:gain}, proved with the classical results of Deligne and Mostow on the period map,
the boundary charts of $\overline M_{0,N}$, the Gauss equation, the extension theorems for
plurisubharmonic functions and Demailly's characterization of pseudo-effectivity.  The
Vojta inequality with a nonempty boundary divisor is not assumed: the form of it that the
proof uses is derived from the empty-boundary case in \Cref{prop:logvojta}.

The uniformization enters the proof only locally.  What is used is the multivalued period map of
Deligne and Mostow from $M_{0,N}$ to the complex ball, which is a local biholomorphism, together with the
ball metric, which is invariant under the monodromy, so that its pullback is a well-defined Kähler metric
on $M_{0,N}$ (Thurston's complex hyperbolic metric on the moduli space of cone metrics), its
curvature, and the local expansions of the period map at the boundary (\Cref{sec:gain,sec:localform}).
The proof never uses that the monodromy group is discrete or arithmetic, or that a compactification of
$M_{0,N}$ is a ball quotient; this is why Theorem~C holds for every weight system.  Ball-quotient
structures exist only for special weights, such as the Deligne--Mostow systems of \Cref{sec:DM}.
For instance, for $N\ge9$ ordered points on $\PP^1$ and rational
weights $0<\mu_i<1$ with $\sum_i\mu_i=2$, Nakano and Matsukawa
exclude an algebraic isomorphism of the GIT quotient with the
Baily--Borel compactification of an arithmetic ball
quotient~\cite[(1.1) and Theorem~1.1]{NakanoMatsukawa}.

\begin{corollary}\label{cor:C}
Let $\mu$ be a weight system and $K$ a number field.  For every $\varepsilon>0$ there is a
constant $C'$ such that for all $P\in M_{0,N}(K)$
\[
H_\mu(P)\le\bigl(\tfrac12+\varepsilon\bigr)J_\mu(P)+C',\qquad
H_\mu(P)\le\bigl(\tfrac12+\varepsilon\bigr)W_\mu(P)+C',\qquad
H_\mu(P)\le\bigl(c(\mu)+\varepsilon\bigr)R^*_\mu(P)+C'.
\]
\end{corollary}

\begin{proof}
Apply Theorem~C(a) with $b=[K:\Q]$ and $\varepsilon_1=\min(\varepsilon,1)$, and divide by
$2-\varepsilon_1\ge1$: $H_\mu\le(2-\varepsilon_1)^{-1}J_\mu+d(K)+C$.  Since
$(2-\varepsilon_1)^{-1}-\tfrac12=\varepsilon_1/(2(2-\varepsilon_1))\le\varepsilon/2$ and $J_\mu\ge0$, the
first inequality follows, and the others follow from it by \Cref{lem:JWR}: the second because
$J_\mu\le W_\mu$, and the third because
$(\tfrac12+\varepsilon)C_\mu R^*_\mu=(c(\mu)+\varepsilon C_\mu)R^*_\mu\le(c(\mu)+\varepsilon)R^*_\mu$, using
$\tfrac12C_\mu=c(\mu)$, $C_\mu\le1$ and $R^*_\mu\ge0$.
\end{proof}

We record three cases.  In each, the inequalities of Theorem~C(a),(b) and
\Cref{cor:C} hold with the stated values of $N-2$, $h_0$ and $c(\mu)$.

\begin{corollary}[six points]\label{cor:six}
Let $\mu=(\tfrac13,\dots,\tfrac13)$, $N=6$.  The stable partitions with $|A|=2$ have angle
$\tfrac13$, and those with $|A|=3$ are resonant, so $h_0(\mu)=0$ and $c(\mu)=\tfrac12$.
Thus, for $[K:\Q]\le b$, $(2-\varepsilon)H_\mu\le d(K)+J_\mu+C$ on $M_{0,6}(K)$ and
$(4-\varepsilon)H_\mu\le d(K)+J_\mu+C$ outside a proper Zariski-closed subset, and over a fixed
number field
\[
H_\mu\le(\tfrac12+\varepsilon)J_\mu+O(1)\le(\tfrac12+\varepsilon)W_\mu+O(1),\qquad
H_\mu\le(\tfrac12+\varepsilon)R^*_\mu+O(1).
\]
At a contact place with a resonant contact the local contribution to $J_\mu$ is $\lambda_v$.
At a contact place where only two-mark partitions have positive contact, it is
$\bigl(1-\tfrac13\min_{A:\,a_{v,A}>0}a_{v,A}\bigr)_+\lambda_v$.
\end{corollary}

\begin{corollary}[even arity]\label{cor:even}
Let $r\ge3$ and $\mu=(\tfrac1r,\dots,\tfrac1r)$, $N=2r$.  A stable partition whose smaller side
has $k$ elements has angle $1-k/r$, and is resonant exactly when $k=r$; so $h_0(\mu)=0$ and
$c(\mu)=\tfrac12$.  Thus $(2-\varepsilon)H_\mu\le d(K)+J_\mu+C$ in bounded degree,
$(2r-2-\varepsilon)H_\mu\le d(K)+J_\mu+C$ outside a proper Zariski-closed subset, and over a fixed
number field $H_\mu\le(\tfrac12+\varepsilon)J_\mu+O(1)$, where
\[
J_\mu(P)=\sum_{v\ \text{contact}}\ \max_{A:\,a_{v,A}>0}\Bigl(1-\bigl(1-\tfrac{\min(|A|,2r-|A|)}r\bigr)a_{v,A}\Bigr)_+\lambda_v .
\]
\end{corollary}

\begin{proof}[Proof of \Cref{cor:six,cor:even}]
For $N=6$ and $\mu_i=\tfrac13$ the light side of a stable partition with $|A|=2$ has mass
$\tfrac23$, angle $\tfrac13$; a partition with $|A|=|A^c|=3$ has $\mu_A=1$.  For $N=2r$ and
$\mu_i=\tfrac1r$, the smaller side, with $k\le r$ elements, has mass $k/r\le1$ and angle
$1-k/r$, which vanishes exactly for $k=r$.  In both cases a resonant partition exists, so
$h_0(\mu)=0$.  The displayed formula for $J_\mu$ is~\eqref{eq:Jmu}, because
at each contact place $v$,
\[
\max_{A:\,a_{v,A}>0}(1-\alpha_Aa_{v,A})_+
=(1-\min_{A:\,a_{v,A}>0}\alpha_Aa_{v,A})_+ .
\]
The inequalities are Theorem~C(a),(b) and
\Cref{cor:C}.
\end{proof}

\begin{corollary}[the Deligne--Mostow systems]\label{cor:catalogue}
For each of the $94$ weight systems of \Cref{tab:DM}, every number
field $K$ and every $\varepsilon>0$,
$H_\mu(P)\le(c+\varepsilon)R^*_\mu(P)+O_{\mu,K,\varepsilon}(1)$ on $M_{0,N}(K)$,
where $c$ is the entry in column $c$.  The general coefficient
$c(\mu)=\tfrac12(1-h_0(\mu))$ lies in $[\tfrac25,\tfrac12]$, with
$c(\mu)=\tfrac25$ only for $\mu=(\tfrac25)^5$ and $c(\mu)=\tfrac12$ exactly for
the $45$ noncompact systems.  In the rows $(2,3,3,3,9)/10$ and $(3,3,3,3,8)/10$
the table uses the improved bound $c=27/80$.
\end{corollary}

\begin{proof}
The general bound is \Cref{cor:C}.  The range and the extreme cases
for $c(\mu)$ follow from the column $h_0$ of \Cref{tab:DM}, computed as described in
\Cref{ss:DM-results}, since noncompactness
is equivalent to $h_0=0$ in this list.  The two improved entries
follow from \Cref{thm:two-rows}.
\end{proof}

\begin{remark}\label{rem:CvsA}
For $N=5$ and $\mu=(\tfrac25)^5$, every stable partition has angle $\tfrac15$, and
$L_\mu=\tfrac1{10}D$ with $H_\mu=H+O(1)$.  Theorem~C(a),(b) for these weights has the angular
defect $J_\mu$ on the right-hand side, where Theorem~A has $\tfrac45\Rs$.  The proof of
Theorem~A in \Cref{sec:proofA} does not use the material of
\Cref{sec:prop2,sec:gain,sec:localform,sec:transfer}.
\end{remark}

\section{Vojta's inequality with a normal crossings boundary}
\label{sec:prop2}

\subsection{Counting functions}
Let $Z$ be a smooth projective variety over a number field $k$, and fix a finite set $S$ of
places of $k$ containing the archimedean ones and a projective model $\mathcal Z$ of $Z$ over
the ring $\cO_{k,S}$ of $S$-integers.  For a number field $K\supseteq k$, a point
$x\in Z(K)$ extends to a section $\bar x$ of $\mathcal Z$ over $\cO_{K,S}$.  For an effective
divisor $E$ on $Z$ let $\mathcal E$ be its scheme-theoretic closure
in $\mathcal Z$, with ideal $\mathcal I_{\mathcal E}$.  For $w\nmid S$
and $x\notin\operatorname{supp}E$ define $i_w(x,E)$ by
\[
 \mathcal I_{\mathcal E}\cO_{K,w}
   =\mathfrak m_w^{\,i_w(x,E)}
\]
under $\bar x$, where $\mathfrak m_w$ is the maximal ideal of
$\cO_{K,w}$.  The image ideal is nonzero since $x$ avoids $E$.  Put
\[
N_K(E,x)=\sum_{w\nmid S}i_w(x,E)\,\lambda_w,\qquad
N^{(1)}_K(E,x)=\sum_{w\nmid S,\ i_w(x,E)>0}\lambda_w ,
\]
with $\lambda_w=\log Nw/[K:\Q]$.  So $N^{(1)}_K$ counts each place at which the reduction of $x$
meets $\mathcal E$ once, even when it meets several components.  A different choice of
$(S,\mathcal Z)$ changes $N^{(1)}_K(E,x)$ by at most $\sum_{p\in S'}\log p$, where $S'$ is a
finite set of rational primes independent of $K$ and $x$, because two models agree over
$\cO_{k,S''}$ for a finite $S''$ and $\sum_{w\mid p}\lambda_w\le\log p$.

\begin{lemma}\label{lem:Nh}
For an effective divisor $E$ on $Z$ there is a constant $C_E$ such that
$N^{(1)}_K(E,x)\le N_K(E,x)\le h_E(x)+C_E$ for all number fields $K\supseteq k$ and all
$x\in Z(K)\smallsetminus\operatorname{supp}E$.
\end{lemma}

\begin{proof}
The first inequality follows from integrality of the positive orders.
For the second, keep $S$ fixed and choose a closed immersion
$\iota\colon\mathcal Z\hookrightarrow\PP^r_{\cO_{k,S}}$ and write
$H$ for the hyperplane class on $Z$.  We may take $r\ge1$ and
repeat a form if needed to have $t\ge1$ below.  Take homogeneous generators of
the ideal of $E$ as a closed subscheme of $\PP^r_k$.  Multiply each
by all monomials of the complementary degree to bring them to one
degree $d>0$, and clear denominators to obtain forms $G_0,\ldots,G_t$
over $\cO_k$.  They still generate the twisted ideal sheaf on
$\PP^r_k$, as one coordinate is invertible on each standard chart.
On $Z$ their images therefore generate $\cO_Z(dH-E)$, viewed inside
$\cO_Z(dH)$.  Here $E$ is Cartier on the smooth generic fibre.
These sections give a morphism $g\colon Z\to\PP^t_k$ with
$g^*\cO(1)=\cO_Z(dH-E)$.  Off $E$ we have
$g(x)=[G_0(X):\cdots:G_t(X)]$ for $\iota_k(x)=[X]$.

Write $\|\,\cdot\,\|_w$ for the coordinate maximum, using absolute
values extending the usual ones on $\Q$, and put
$u_w=[K_w:\Q_v]/[K:\Q]$ for $w\mid v$ on $\Q$.  The expression
\[
 D_w=d\log\|X\|_w-\log\|G(X)\|_w
\]
is invariant under scaling $X$.  At each finite $w$ take primitive
local coordinates, so $\|X\|_w=1$ and $D_w\ge0$.  If $w\nmid S$,
these coordinates represent the section in the fixed model.
On a chart with $X_j$ a unit, each $G_i/X_j^d$ vanishes on
$\mathcal E$ by the definition of scheme-theoretic closure.
Thus all $G_i(X)$ belong to $\mathfrak m_w^{\,i_w(x,E)}$.
For $w\mid p$ this gives
\[
 u_w D_w\ \ge
 \frac{[K_w:\Q_p]}{[K:\Q]}\frac{\log p}{e(K_w/\Q_p)}\,i_w(x,E)
 =\lambda_w i_w(x,E) \qquad(w\nmid S).
\]
At infinity $D_w\ge-\log C$, where $C\ge1$ bounds the sums of the
absolute values of the coefficients of each form under every embedding
of $k$.  Since $\sum_{w\mid\infty}u_w=1$, summing gives
\[
 N_K(E,x)\le d\,h(\iota_k(x))-h(g(x))+\log C=h_E(x)+O(1).
\]
Here $h$ on each projective space is the absolute logarithmic
coordinate height, and the last equality uses
\ref{W:funct} and~\ref{W:add} with the projective normalization
of~\cite[(2.4)--(2.6), (9.2), Definition~9.6 and
Theorem~9.7(a),(b),(e)]{VojtaCIME}, dividing heights relative to
$k$ by $[k:\Q]$.
All choices precede $K$ and $x$.
\end{proof}

\subsection{The statement}

\begin{proposition}\label{prop:logvojta}
Let $Z$ be a smooth projective geometrically integral variety of dimension $n\ge1$ over a
number field $k$, let $B=B_1+\dots+B_b$ be a reduced divisor with simple normal crossings
($b=0$ is allowed), let $A$ be an ample divisor on $Z$, let $r\ge1$ be an integer and
$\varepsilon>0$ rational.  There are a proper Zariski-closed subset $W\subsetneq Z$ containing
$\operatorname{supp}B$ and a constant $C$ such that
\begin{equation}\label{eq:logvojta}
h_{K_Z+B}(x)\le d(K)+N^{(1)}_K(B,x)+\varepsilon\,h_A(x)+C
\end{equation}
for every number field $K\supseteq k$ with $[K:k]\le r$ and every $x\in Z(K)\smallsetminus W$.
\end{proposition}

For $b=0$ this is \Cref{thm:vojta} together with \Cref{lem:disc}(i), since $k(x)\subseteq K$.
We assume $b\ge1$ from now on.  The proof is by a covering of $Z$ ramified along $B$ and along
auxiliary divisors whose contribution cancels.

The full boundary version of the truncated inequality and its field-change
comparison are given in~\cite[Theorem~A and Corollary~1.1]{OpenAIVojta}.
Vojta~\cite[Theorem~3.1 and Lemmas~3.3--3.5]{Vojta98} used ramified covers
and discriminant control to pass from untruncated pair inequalities to
truncated ones.  The argument here starts with the empty-boundary inequality
and cancels the auxiliary divisor against its tame different contribution.
We give this derivation so that the only input taken from~\cite{OpenAIVojta} is the
empty-boundary case, \Cref{thm:vojta}.
For the stack version of the covering comparison see
\cite[Propositions~2.3 and 3.2]{AbramovichVarillyLevel}.
For a comparison of truncated and weighted counts on Campana points,
see \Cref{ss:transfer}.

\subsection{The covering}
\label{ss:kawamata}
Let $m\ge2$ be an integer, fixed in \Cref{ss:proofprop2}.  Take $H$
a sufficiently large multiple of a very ample divisor on $Z$ so
that every $mH-B_i$ is very ample.  Indeed, for a fixed very
ample embedding with hyperplane class $H_0$, the homogeneous
equations of $B_i$ multiplied by coordinate monomials to a common
degree $d$ generate $\cO_Z(dH_0-B_i)$ for all sufficiently large
$d$, as in the proof of \Cref{lem:Nh}.  Tensoring with
$\cO_Z(H_0)$ gives a very ample bundle by the product morphism
and the Segre embedding.  Take $H=lH_0$ with $ml-1$ large enough
for all $i$.

Choose $n$ members $A_{i1},\ldots,A_{in}$ of
$|mH-B_i|$ for each $i$, successively over $k$, as follows.

In the corresponding very ample embedding, work first over $\bar k$.
Apply hyperplane Bertini~\cite[Chapter~II, Theorem~8.18]{Hartshorne}
to $Z_{\bar k}$ and to every positive-dimensional irreducible
component of every nonempty intersection of the geometric boundary
components already present, including single components.  Initially
the boundary is $B$.  Each such variety is smooth and projective.
Require that the hyperplane contain none of these varieties and
that its section on each be smooth of codimension one or empty.
Also avoid all zero-dimensional intersections.  These are finitely
many dense open conditions in the same dual projective space.
Their intersection contains a $k$-point, since $k$ is infinite
and $k$-points are Zariski dense even after extension to $\bar k$
(a polynomial vanishing on $k^d$ vanishes identically by induction
on $d$).  At a point on the new section the differential of its
equation is nonzero on the tangent space to the old intersection
through the point, or to $Z_{\bar k}$ if there is no old component.
Thus the new differential and the differentials of the old local
equations are linearly independent there.  This
preserves simple normal crossings and prevents shared components.

Consequently $B+A'$, with $A'=\sum_{i,j}A_{ij}$, is reduced with
simple normal crossings.  Each $A_{ij}$ is smooth but may be
disconnected.  In dimension one it is a reduced divisor disjoint
from all earlier marks.  At a geometric point each smooth divisor
$B_i$ or $A_{ij}$ has at most one branch.  Multiply a defining
$k$-section of $A_{ij}$ by the canonical section of $\cO_Z(B_i)$
to get $s_{ij}\in H^0(Z,\cO_Z(mH))$ with
$\operatorname{div}(s_{ij})=B_i+A_{ij}$.  Let $Y_{ij}\to Z$ be
the cyclic covering defined by
\begin{equation}\label{eq:yij}
y_{ij}^{\,m}=s_{ij},\qquad
Y_{ij}=\operatorname{Spec}_Z\bigoplus_{l=0}^{m-1}\cO_Z(-lH),
\end{equation}
let $Y'$ be the fibre product of all the $Y_{ij}$ over $Z$, and let $\pi\colon Y\to Z$ be the
normalization of $Y'$.  We adapt the auxiliary hyperplanes and
root equations in the proof of Kawamata's covering theorem
\cite[\S2, Theorem~17 and its proof, p.~262; \S0, p.~253, for the ground field $\C$]{Kawamata}.  That theorem works
over $\C$ and prescribes divisibility of the multiplicities above
the given divisor.  We prove the following properties of our
simultaneous construction over $k$.

\begin{lemma}\label{lem:cover}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\pi$ is finite of degree $m^{bn}$, every irreducible component of $Y$ dominates $Z$, and
$\pi$ is \'etale over $U'=Z\smallsetminus\operatorname{supp}(B+A')$.
\item $Y$ is smooth over $k$.
\item Every prime divisor of $Y$ lying over a component of $B+A'$ has ramification index
exactly $m$.
\item $mK_Y\sim\pi^*\bigl(mK_Z+(m-1)(B+A')\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each $Y_{ij}\to Z$ is finite and locally free of rank $m$, so $Y'\to Z$ is finite and
locally free of rank $m^{bn}$, and normalization is finite.  Over $U'$ every $s_{ij}$ is a
nowhere vanishing section, so $Y_{ij}|_{U'}$ and hence $Y'|_{U'}$ are \'etale over $U'$
(characteristic zero), and in particular normal; therefore $Y|_{U'}=Y'|_{U'}$ and $\pi$ has degree
$m^{bn}$.  Since $Y'$ is flat over the integral scheme $Z$, every associated point of $Y'$ lies
over the generic point of $Z$, so every irreducible component of $Y'$, and of $Y$, dominates
$Z$.

(b) Smoothness may be checked over $\bar k$.  The finite locally
free algebra defining $Y'$ embeds in its generic algebra, which is
finite \'etale, so $Y'$ is reduced.  On a nonempty affine of $Z$
the two finite algebras for $Y'$ and $Y$ are torsion-free over the
base and agree after inverting a nonzero base element, since they
agree over $U'$.  After extension to $\bar k$, and then after localization and flat
completion of the local base at a closed point, both remain
torsion-free and have the same generic algebra, a product of fields.
Indeed a torsion-free finite module embeds in a finite free module,
and the base rings here remain domains by geometric integrality and
smoothness of $Z$.  The algebra for $Y$ stays normal after the
field extension by~\cite[Corollary~(6.14.2)]{EGAIV2}.  Over the
completed local base it is a product of completed normal local
rings, still normal by excellence~\cite[(7.8.3)(ii), (iii), (v)]{EGAIV2}.
It is therefore the integral closure of the algebra for $Y'$ in
their common total ring of fractions.  Regularity can be checked
on these completions.

Let $p$ be a closed point of
$Z_{\bar k}$ and $R=\hat\cO_{Z,p}=\bar k[[x_1,\dots,x_n]]$, where $\{x_1=0\},\dots,\{x_c=0\}$
($c\le n$) are the components of $B+A'$ through $p$; this is possible because $B+A'$ has simple
normal crossings.
After trivializing $\cO_Z(H)$, write
$s_{ij}=u_{ij}\prod_{a\in T_{ij}}x_a$ with $u_{ij}\in R^\times$,
where $T_{ij}$ consists exactly of the indices of the branches
through $p$ of $B_i$ and $A_{ij}$, omitting either that misses $p$.
Each unit has an $m$-th root by Hensel's lemma since the residue
field is algebraically closed of characteristic zero.  Divide
$y_{ij}$ by that root.
Fix $i$.  If $p\in B_i$, with coordinate $x_1$ say, then at most
$n$ components of $B+A'$ pass through $p$, so at most $n-1$ of $A_{i1},\dots,A_{in}$ contain $p$;
choose $j_0$ with $p\notin A_{ij_0}$, so that $y_{ij_0}^m=x_1$.  For $j\ne j_0$ the element
$w_{ij}=y_{ij}/y_{ij_0}$ of the total ring of fractions satisfies $w_{ij}^m=x_{a(ij)}$ if
$p\in A_{ij}$, with $x_{a(ij)}$ the coordinate of $A_{ij}$, and $w_{ij}^m=1$ otherwise, so it is
integral and lies in the normalization.  If $p\notin B_i$, then $y_{ij}^m=x_{a(ij)}$ or
$y_{ij}^m=1$ for each $j$.
Each of the $c$ branch coordinates now occurs on the right of
exactly one root equation.  For each $B_i$ through $p$ we used the root
$y_{ij_0}$, and each auxiliary branch occurs for just its own
pair $(i,j)$.  The other $bn-c$ equations have right side $1$.
Over $\Frac(R)$ the changes of generators are reversible, since
$y_{ij_0}^m$ is a nonzero coordinate.  The algebra over $R$
presented by the new equations is free by monicity, hence embeds
in this common generic algebra.  It contains the original algebra
by the inverse substitutions $y_{ij}=y_{ij_0}w_{ij}$ where ratios
were taken, and is finite over it.  Splitting the equations with
right side $1$ gives a product of $m^{bn-c}$ copies of
\[
 R[t_1,\ldots,t_c]/(t_1^m-x_1,\ldots,t_c^m-x_c)
 \cong\bar k[[t_1,\ldots,t_c,x_{c+1},\ldots,x_n]] .
\]
The isomorphism follows by grouping power series according to the
first $c$ exponents modulo $m$.  This product is normal, hence is
the normalization.  Each factor is regular.

(c) At a general point of a component $\Gamma$ of $B+A'$ we have $c=1$, and by the computation
in~(b) the map $\pi$ is given in formal coordinates by $\pi^*x_1=t_1^m$, so the
ramification index of every prime divisor over $\Gamma$ is $m$.

(d) For a finite surjective morphism of smooth varieties in characteristic zero,
$K_Y=\pi^*K_Z+R_\pi$, where $R_\pi$ is the divisor of zeros of the Jacobian determinant; its
multiplicity along a prime divisor $E$ is $e_E-1$, computed at a general point of $E$ in the
formal coordinates of~(c).  By~(a) and~(c), $R_\pi=(m-1)\sum_\Gamma\Gamma'$, the sum over the
components $\Gamma$ of $B+A'$, where $\Gamma'$ is the reduced inverse image, and
$\pi^*\Gamma=m\Gamma'$.  Hence $mR_\pi=(m-1)\pi^*(B+A')$ and
$mK_Y\sim\pi^*(mK_Z+(m-1)(B+A'))$.
\end{proof}

\subsection{The fibres and their discriminants}
Fix finitely many rational sections $\tau$ of $\cO_Z(H)$ whose loci of zeros and poles have
empty common intersection, and for each $(i,j)$ and each $\tau$ put
$f_{ij}=s_{ij}/\tau^m$, a rational function with divisor $B_i+A_{ij}-m\operatorname{div}(\tau)$.
Over the open set where $\tau$ has neither zero nor pole,
$Y_{ij}=\operatorname{Spec}\cO[t]/(t^m-f_{ij})$; another choice of $\tau$ multiplies $f_{ij}$ by
an $m$-th power.

\begin{lemma}\label{lem:fibre}
Let $K\supseteq k$ be a number field, $x\in Z(K)$ with $x\in U'$, and $y\in Y(\Qbar)$ with
$\pi(y)=x$.  Then $[K(y):K]\le m^{bn}$, and $K(y)$ is contained in the field generated over $K$
by the $m$-th roots of unity and $m$-th roots of the numbers $f_{ij}(x)$, for any choices of
$\tau$ defined and nonzero at $x$.
\end{lemma}

\begin{proof}
By \Cref{lem:cover}(a), $Y=Y'$ over $U'$, and the fibre of $Y'$ over $x$ is the spectrum of the
finite \'etale $K$-algebra $\bigotimes_{i,j}K[t_{ij}]/(t_{ij}^m-f_{ij}(x))$ of degree $m^{bn}$.
Its residue fields are generated over $K$ by $m$-th roots of the $f_{ij}(x)$.
\end{proof}

\begin{lemma}\label{lem:tamedisc}
There is a constant $C_1$ such that for every number field $K\supseteq k$ with $[K:k]\le r$,
every $x\in Z(K)\cap U'$ and every $y\in Y(\Qbar)$ over $x$,
\[
d(K(y))\le d(K)+\bigl(1-\tfrac1m\bigr)N^{(1)}_K(B+A',x)+C_1 .
\]
\end{lemma}

\begin{proof}
Let $S_0$ be a finite set of rational primes containing the primes dividing $m$, the primes
below the places of $S$, the primes below the places of $k$ over which $\mathcal Z$ is not smooth
or the closures of the $B_i$ and $A_{ij}$ do not form a relative divisor with simple normal
crossings, the primes below the places over which the divisor of some $f_{ij}$ on $\mathcal Z$
has a vertical component, and the primes below the places over which the closures in $\mathcal Z$ of the
loci of zeros and poles of the finitely many sections $\tau$ have a common point (finitely many, since these
loci have no common point on $Z$).  So at every place not above $S_0$ some $\tau$ has neither zero nor pole
at the reduction of $x$, and we use the functions $f_{ij}$ built from such a $\tau$.  Let $L=K(y)$ and let $v$ be a place of $K$ above a prime $p\notin S_0$.
The local ring of $\mathcal Z$ at the reduction of $x$ is regular, hence factorial, and there the
divisor of $f_{ij}$ is congruent modulo $m$ to the closure of $B_i+A_{ij}$; so
\[
v\bigl(f_{ij}(x)\bigr)\equiv i_v(x,B_i)+i_v(x,A_{ij})\pmod m .
\]
Write $f_{ij}(x)=\epsilon\varpi^a$ with $\epsilon$ a unit and $\varpi$ a uniformizer of $K_v$.
Since $p\nmid m$, the unit $\epsilon$ and the roots of unity of order $m$ lie, up to $m$-th
powers, in the maximal unramified extension $K_v^{\mathrm{ur}}$, so every embedding of $L$ over $K$
into an algebraic closure of $K_v$ has image in $K_v^{\mathrm{ur}}(\varpi^{1/m})$ by
\Cref{lem:fibre}.  Hence every place $w\mid v$ of $L$ is tamely ramified with ramification index
$e_w$ dividing $m$, and if the reduction of $x$ lies on none of the closures of the $B_i$,
$A_{ij}$, all the $a$ are divisible by $m$ and $L/K$ is unramified at $v$.  This holds for the
compositum of all the roots at once; so a place at which the reduction of $x$ meets several
components is still charged once.  For tame $w$ the different exponent is $e_w-1$, so
\[
\frac1{[L:K]}\sum_{w\mid v}f_{w/v}\,v_w(\mathfrak D_{L/K})
=\frac1{[L:K]}\sum_{w\mid v}e_{w}f_{w/v}\Bigl(1-\frac1{e_w}\Bigr)\le1-\frac1m ,
\]
and the left side is $0$ if $L/K$ is unramified at $v$.  For a place $v$ above $p\in S_0$, the
bound $v_w(\mathfrak D)\le e_w-1+v_w(e_w)$~\cite[Chapter~III, \S6, Proposition~13 and Remark~1]{SerreLF} and
$e_w\le[L:K]\le m^{bn}$ give
$\frac1{[L:K]}\sum_{w\mid v}f_{w/v}v_w(\mathfrak D_{L/K})\le1+e(K_v/\Q_p)\log_p(m^{bn})$, and
summing $\lambda_v$ times this over $v\mid p$ gives at most $\log p+bn\log m$.  The tower
formula~\eqref{eq:tower} now gives the claim with
$C_1=\sum_{p\in S_0}(\log p+bn\log m)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{prop:logvojta}}{the proposition}}
\label{ss:proofprop2}
Fix $c_B$ such that $c_BA-B$ is ample; then $h_B\le c_Bh_A+O(1)$ on all of $Z(\Qbar)$, because
heights attached to ample divisors are bounded below.  Put $m=\max(2,\lceil2c_B/\varepsilon\rceil)$
and $\varepsilon_1=\varepsilon/2$, and construct $\pi\colon Y\to Z$ as in \Cref{ss:kawamata}.

Since $Y$ is smooth, its connected components $Y_1,\dots,Y_q$ are its irreducible components.
Each $Y_c$ is smooth, projective and integral over $k$, and finite and surjective over $Z$ by
\Cref{lem:cover}(a).  Let $k_c$ be the algebraic closure of $k$ in the function field of $Y_c$;
then $Y_c$ is a smooth projective geometrically integral variety over $k_c$, and
$[k_c:k]\le m^{bn}$, since $k$ is algebraically closed in $k(Z)$ and $k_c\otimes_kk(Z)$ embeds in
$k(Y_c)$.  Apply \Cref{thm:vojta} to $Y_c$ over $k_c$, with the ample divisor $\pi^*A|_{Y_c}$
(the pullback of an ample divisor by a finite morphism is ample), the degree bound
$r_c=r\,m^{bn}$ and $\varepsilon_1$.  This gives a proper closed subset $W_c\subsetneq Y_c$ and a
constant $C_c$.  A $\Qbar$-point $y$ of the $k$-scheme $Y_c$ lies over an embedding
$\sigma\colon k_c\to\Qbar$ extending the fixed embedding of $k$; composing with an element of
$\mathrm{Gal}(\Qbar/k)$ moves it to the fixed embedding of $k_c$, and changes neither the heights
of $y$ nor the discriminant of the field it generates, and $W_c$, being a closed subset of the
scheme $Y_c$, is stable under this operation.  So \Cref{thm:vojta} applies to every $\Qbar$-point
of $Y_c$.

Put $W=\operatorname{supp}B\cup\operatorname{supp}A'\cup\bigcup_c\pi(W_c)$, a proper closed
subset of $Z$, since $\pi$ is finite and each $W_c$ is a proper closed subset of an irreducible
component dominating $Z$.  Let $K\supseteq k$ with $[K:k]\le r$ and $x\in Z(K)\smallsetminus W$.
Choose $y\in Y(\Qbar)$ with $\pi(y)=x$, lying in some $Y_c$, and put $L=K(y)$.  By
\Cref{lem:fibre}, $[L:k]\le r\,m^{bn}$, so $[k_c(y):k_c]\le r_c$, and $y\notin W_c$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item By the choice of $W_c$ and \Cref{lem:disc}(i) (as $k_c(y)\subseteq L$),
$h_{K_{Y_c}}(y)\le d(L)+\varepsilon_1h_{\pi^*A}(y)+C_c$.
\item By \Cref{lem:cover}(d), $K_{Y_c}=K_Y|_{Y_c}$, and~\ref{W:funct}, \ref{W:add},
$h_{K_Z+(1-1/m)(B+A')}(x)\le d(L)+\varepsilon_1h_A(x)+O(1)$.
\item By \Cref{lem:tamedisc} and $N^{(1)}_K(B+A',x)\le N^{(1)}_K(B,x)+N^{(1)}_K(A',x)$ (a place at
which the reduction of $x$ meets $B+A'$ meets $B$ or $A'$),
$d(L)\le d(K)+(1-\tfrac1m)N^{(1)}_K(B,x)+(1-\tfrac1m)N^{(1)}_K(A',x)+C_1$.
\item By \Cref{lem:Nh}, $(1-\tfrac1m)N^{(1)}_K(A',x)\le(1-\tfrac1m)h_{A'}(x)+O(1)$, and by~\ref{W:add}
$h_{K_Z+(1-1/m)(B+A')}=h_{K_Z+(1-1/m)B}+(1-\tfrac1m)h_{A'}+O(1)$.  The terms
$(1-\tfrac1m)h_{A'}(x)$ cancel, and
\[
h_{K_Z+(1-1/m)B}(x)\le d(K)+\bigl(1-\tfrac1m\bigr)N^{(1)}_K(B,x)+\varepsilon_1h_A(x)+O(1).
\]
\item Finally $h_{K_Z+B}=h_{K_Z+(1-1/m)B}+\tfrac1mh_B+O(1)$, with
$\tfrac1mh_B\le\tfrac{c_B}mh_A+O(1)\le\tfrac\varepsilon2h_A+O(1)$, and
$(1-\tfrac1m)N^{(1)}_K(B,x)\le N^{(1)}_K(B,x)$.
\end{enumerate}
Together these give~\eqref{eq:logvojta}.  All constants depend only on $Z$, $B$, $A$, $r$,
$\varepsilon$ and the fixed choices ($H$, the $A_{ij}$, the sections $\tau$, the model, $S_0$ and
$m$), and not on $K$ or $x$; the integer $m$ is chosen after $\varepsilon$ and before $x$. \qed

\section{The boundary gain}
\label{sec:gain}

\subsection{The statement}
Let $\mu$ be a weight system with $N\ge4$, $U=M_{0,N}$ and $X=X_N\otimes\C$.  Let
$V\subseteq X$ be an irreducible closed subvariety of dimension $s\ge1$ meeting $U$, and let
$Z\to V$ be a resolution: $Z$ is a smooth projective variety, $Z\to V$ is proper and
birational, and the reduced inverse image $B$ of $\partial X$ is a divisor with simple normal
crossings.  Such resolutions exist for every $V$ (see \Cref{ss:sorted}; the argument there works over $\C$).  For a component $F$ of $B$ let $m_{F,A}=\ord_F(D_A|_Z)$, the multiplicity of $F$ in
the pullback of $D_A$ to $Z$, and put
\begin{equation}\label{eq:deltaF}
\delta_F=\min\Bigl(1,\ \min_{A:\,m_{F,A}>0}\alpha_Am_{F,A}\Bigr).
\end{equation}
We say that $F$ is \emph{resonant} if $\alpha_A=0$ for some $A$ with $m_{F,A}>0$; then
$\delta_F=0$.

\begin{theorem}\label{thm:gain}
The $\Q$-divisor $K_Z+B-\sum_F\delta_FF-(s+1)\,L_\mu|_Z$ is pseudo-effective.
\end{theorem}

When no subset has mass one, the ambient case on $X$ follows from the
log canonical class formula of Koziarz and Nguyen
\cite[Theorems~1.1 and 1.3 and Proposition~7.3]{KoziarzNguyen}.
The minimum in~\eqref{eq:deltaF} is the one associated with the
nonclassical pullback of orbifold multiplicities in Campana's convention
\cite[Definition~3.4 and Example~3.5]{CampanaSpecial}.
For pseudo-effectivity estimates using parabolic Hodge lines, see
Brunebarbe~\cite[Theorems~1.6 and 3.1]{Brunebarbe}.  For adjoint bigness
on resolutions of subvarieties of bounded-domain quotients, see
Cadorel, Diverio and Guenancia~\cite[Theorem~B]{CadorelDiverioGuenancia}.

The proof constructs a singular Hermitian metric with plurisubharmonic local weights on this
$\Q$-line bundle, from the period map of Deligne and Mostow.  We first state the classical
inputs, and prove the description~\ref{KK} of the boundary charts from two basic facts about
$\overline M_{0,N}$.

\subsection{Classical inputs}
\label{ss:inputs}
For $z=(z_1,\dots,z_N)\in\C^N$ with distinct coordinates let
$\omega_z=\prod_i(x-z_i)^{-\mu_i}\,dx$, a multivalued form on $\PP^1\smallsetminus\{z_1,\dots,z_N\}$;
since $\sum_i\mu_i=2$, the point $\infty$ is not a singularity of $\omega_z$.  The
\emph{marks} are the points $z_i$.
\begin{enumerate}[label=\textup{(DM\arabic*)},leftmargin=*]
\item\label{DM1} The homology of $\PP^1\smallsetminus\{z_i\}$ with coefficients dual to the rank-one
local system of branches of $\omega_z$ (locally finite chains) has rank $N-2$.  The integral of
$\omega_z$ over an arc between two marks converges, because $\mu_i<1$.  For every simple arc
through all the marks, the arcs between consecutive marks span this homology.  A continuous
family of such loaded arcs avoiding the marks is a horizontal family for the flat structure of
these homology groups, so its period is the analytic continuation of the period at one
parameter.
\item\label{DM2} The dual space $\mathbb V_z$ of this homology carries a Hermitian form $H$ of
signature $(1,N-3)$, invariant under monodromy, such that the period vector $P(z)\in\mathbb V_z$
of $\omega_z$ satisfies $H(P(z),P(z))=c_0\,I(z)$, where $c_0>0$ and
$I(z)=\int_\C\prod_i|x-z_i|^{-2\mu_i}\,dA(x)$.
\item\label{DM3} The projective period map $z\mapsto[P(z)]$ to the ball
$\mathbb B=\{H>0\}/\C^\times$ is a multivalued local biholomorphism on $U$; under a M\"obius
transformation of the configuration, the class of $\omega_z$ is multiplied by a nonzero
scalar.
\end{enumerate}
For the twisted homology see~\cite[(2.3.1), (2.4), (2.5.1)]{DeligneMostow}.
Deleting an end edge of the path isolates a single mark $z_k$.  Apply
\cite[Proposition~(2.5.1), p.~12]{DeligneMostow} with $T_2=\{z_k\}$ and $T_1$ the
path through the other marks: its hypothesis holds, because the product of the local
monodromies $\exp(2\pi i\mu_s)$ over $s\ne k$ is $\exp(-2\pi i\mu_k)\ne1$, as
$\sum_i\mu_i=2$ and $0<\mu_k<1$.  So the remaining $N-2$ edges give a basis, and
all $N-1$ edges span.  The integral pairing and signature
are in~\cite[(2.18)--(2.21), (3.10)]{DeligneMostow}, and the moving
periods, projective descent and local isomorphism are
in~\cite[(3.3)--(3.9)]{DeligneMostow}.  For the linear realization we fix a
three-mark normalization and take local branches of the factors of $\omega_z$
in that normalization, using the dual system for the loaded chains
\cite[(3.13)--(3.15), pp.~26--28]{DeligneMostow}.  In the cone metric description
the area of $|\omega_z|^2$ gives the Hermitian form, with curvature
deficits $2\pi\mu_i$ at the labelled marks~\cite[Theorem~0.2,
Proposition~3.3 and Theorem~3.4]{Thurston}.  The homotopy invariance in~\ref{DM1}
is the flatness of the local system of twisted homology groups.  None of these statements requires an
integrality condition on $\mu$, discreteness of the monodromy group, or a global ball-quotient
structure.

\begin{enumerate}[label=\textup{(KK)},leftmargin=*]
\item\label{KK} \emph{Boundary charts.}  Let $x_0\in\partial X$, with stable tree $T$, and let $v_0$
be a vertex of $T$.  Let $\mathcal C$ be the set of the sides away from $v_0$ of the edges of $T$
(a laminar family of subsets of $\{1,\dots,N\}$, the \emph{clusters}), so that the boundary
divisors through $x_0$ are the $D_A$, $A\in\mathcal C$.  Fix three marks $i_1,i_2,i_3$ lying in three
distinct branches of $T$ at $v_0$.  There are a constant $c_*\in\C\smallsetminus\{0,1\}$, a polydisc
$\Lambda_0$ centred at $x_0$ with coordinates $(u_A)_{A\in\mathcal C}$ and $y=(y_1,\dots,y_{n-|\mathcal C|})$,
all of modulus less than one, with $D_A\cap\Lambda_0=\{u_A=0\}$ and $\partial X\cap\Lambda_0=\{\prod_Au_A=0\}$,
and holomorphic functions $c_P$ and $\xi^{(P)}_i$ on $\Lambda_0$, for $P\in\mathcal C\cup\{A_0\}$
($A_0=\{1,\dots,N\}$) and $i\in P$, with the following properties.  On
$\Lambda_0\smallsetminus\partial X$, the configuration of the point $\lambda$, normalized by $\mathrm{PGL}_2$ so
that $z_{i_1}=0$, $z_{i_2}=1$, $z_{i_3}=c_*$ (the \emph{root normalization}), satisfies
\[
z_i=c_P+\rho_P\,\xi^{(P)}_i\quad(i\in P),\qquad\rho_P=\prod_{A\in\mathcal C,\ A\supseteq P}u_A ,
\]
with $c_{A_0}=0$, $\rho_{A_0}=1$; the root-level positions $z_i=\xi_i^{(A_0)}$ are holomorphic on
all of $\Lambda_0$; and at $x_0$ the points $\xi^{(P)}_i(x_0)$ and $\xi^{(P)}_{i'}(x_0)$ are distinct
whenever $i$, $i'$ lie in distinct \emph{children} of $P$ (the maximal clusters properly
contained in $P$, and the singletons $\{k\}$ of the marks of $P$ in no such cluster).
\end{enumerate}
This is the plumbing description of the boundary of $\overline M_{0,N}$.  We derive it from two basic
facts~\cite[pp.~548--552, Facts~1--3]{Keel},~\cite[Theorems~2.1 and~4.3]{Hassett}:
\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=*]
\item\label{M1} $X_N$ is smooth and projective, $\partial X$ is a divisor with simple normal crossings
whose components are the $D_A$, and a point with stable tree $T$ lies on $D_A$ if and only if
$\{A,A^c\}$ is the partition of the marks cut by an edge of $T$;
\item\label{M2} for distinct marks $a,b,a',b'$ the cross-ratio $[a,b;a',b']=g(z_{b'})$, where $g$ is the
M\"obius transformation with $g(z_a)=0$, $g(z_b)=1$, $g(z_{a'})=\infty$, is the pullback by the forgetful
morphism $\pi_{\{a,b,a',b'\}}\colon X_N\to\overline M_{0,4}$ of an isomorphism $\overline M_{0,4}\cong\PP^1$, and
the pullbacks of the points $0$, $1$, $\infty$ are the reduced divisors $\sum D_A$ over the stable partitions
separating $\{a,b'\}$ from $\{b,a'\}$, $\{b,b'\}$ from $\{a,a'\}$, and $\{a',b'\}$ from $\{a,b\}$
respectively.
\end{enumerate}
Here a partition $\{A,A^c\}$ \emph{separates} two sets if one lies in $A$ and the other in $A^c$.

\begin{proof}[Proof of~\ref{KK}]
By~\ref{M1} the boundary divisors through $x_0$ are the $D_A$ with $A\in\mathcal C$.  A cluster is the
side away from $v_0$ of an edge, so it lies in one branch of $T$ at $v_0$; in particular it contains
marks of at most one branch, and at most one of $i_1,i_2,i_3$.

\emph{Step 1 (coordinates).}  Since $\partial X$ has simple normal crossings, there are local equations
$u_A$ of the $D_A$, $A\in\mathcal C$, at $x_0$, which extend to a system of coordinates $(u,y)$ on a polydisc
$\Lambda_0$ centred at $x_0$; shrinking it, all coordinates have modulus less than one, and no other boundary
divisor meets $\Lambda_0$.

\emph{Step 2 (four marks).}  For distinct marks $a,b,a',b'$ let $\sigma=[a,b;a',b']$.  By~\ref{M1} and~\ref{M2},
near $x_0$ the function $\sigma$, as a map to $\PP^1$, has zero divisor $\sum D_A$ over the clusters $A$
separating $\{a,b'\}$ from $\{b,a'\}$, polar divisor $\sum D_A$ over those separating $\{a',b'\}$ from
$\{a,b\}$, and $\sigma-1$ has zero divisor $\sum D_A$ over those separating $\{b,b'\}$ from $\{a,a'\}$.  In
particular, if no cluster contains two of the four marks while missing the other two, then $\sigma$ is
holomorphic near $x_0$ and $\sigma(x_0)\notin\{0,1,\infty\}$.

\emph{Step 3 (root positions).}  For a mark $i\notin\{i_1,i_2,i_3\}$ put $\tau_i=[i_1,i_2;i_3,i]$, a map to
$\PP^1$ near $x_0$.  Choose $c_*\in\C\smallsetminus\{0,1\}$ with $1-c_*\notin\{\tau_i(x_0)\}$, a finite set of
conditions.  Let $h(\tau)=c_*\tau/(\tau+c_*-1)$, the M\"obius transformation with $h(0)=0$, $h(1)=1$,
$h(\infty)=c_*$.  In the root normalization $\tau_i$ is the value at $z_i$ of the M\"obius transformation
sending $0,1,c_*$ to $0,1,\infty$, which is $h^{-1}$; so $z_i=h(\tau_i)$.  The only pole of $h$ is at
$\tau=1-c_*\ne\tau_i(x_0)$, so $z_i$ is holomorphic near $x_0$, with a finite value; and $z_{i_1}$, $z_{i_2}$,
$z_{i_3}$ are the constants $0$, $1$, $c_*$.

\emph{Step 4 (distinct branches have distinct root positions).}  Let $j$ lie in a branch $\beta$ at $v_0$.  If
$\beta$ contains $i_a$ and $j\ne i_a$, the cluster formed by the marks of $\beta$ contains $j$ and $i_a$ and
misses the other two normalizing marks, so by Step~2 $\tau_j(x_0)$ is the value $0$, $1$ or $\infty$
corresponding to $a=1,2,3$, and $z_j(x_0)=h(\tau_j(x_0))=z_{i_a}$.  If $\beta$ contains none of $i_1,i_2,i_3$,
then $i_1,i_2,i_3,j$ lie in four distinct branches and no cluster contains two of them, so
$\tau_j(x_0)\notin\{0,1,\infty\}$ and $z_j(x_0)\notin\{0,1,c_*\}$, $h$ being a bijection of $\PP^1$ with
$h(\{0,1,\infty\})=\{0,1,c_*\}$.  Now let $j,j'$ lie in distinct branches $\beta\ne\beta'$.  If both
branches contain normalizing marks, these are different, and $z_j(x_0)\ne z_{j'}(x_0)$ because $0,1,c_*$ are
distinct.  If exactly one does, one position lies in $\{0,1,c_*\}$ and the other does not.  If neither does,
let $w=[i_1,i_2;j,j']$; the four marks lie in four distinct branches, so $w$ is holomorphic near $x_0$
with $w(x_0)\ne\infty$.  In the root normalization $w=z_{j'}(1-z_j)/(z_{j'}-z_j)$ off $\partial X$.  If
$z_{j'}(x_0)=z_j(x_0)$, then, since $z_j(x_0)\notin\{0,1\}$, the numerator tends to a nonzero limit and
the denominator to $0$ as $\lambda\to x_0$, so $w(\lambda)\to\infty$, a contradiction.  Hence marks in
distinct branches have distinct positions at $x_0$; shrinking $\Lambda_0$, $z_j-z_{j'}$ has no zero on
$\Lambda_0$ for every such pair.

\emph{Step 5 (marks in one branch).}  Let $i\ne i'$ and let $P$ be the smallest frame containing both,
where the frames are the clusters and $A_0$.  If $P=A_0$, then $i,i'$ lie in distinct branches and
$z_{i'}-z_i$ is a unit on $\Lambda_0$ by Step~4.  Otherwise $P$ is a cluster, contained in one branch
$\beta$; choose two normalizing marks $a,b$ not in $\beta$, and let
$\sigma=[i,a;b,i']=\dfrac{(z_{i'}-z_i)(z_a-z_b)}{(z_{i'}-z_b)(z_a-z_i)}$.  A cluster containing two of
$i,a,b,i'$ while missing the other two must contain $i$ and $i'$ and miss $a$ and $b$, because $a$, $b$ and
$\beta$ are in three distinct branches; the clusters containing $i$ and $i'$ are those containing $P$.  By
Step~2, $\sigma$ is holomorphic near $x_0$ with divisor $\sum_{A\in\mathcal C,\,A\supseteq P}D_A$, so
$\sigma=\epsilon\prod_{A\supseteq P}u_A=\epsilon\rho_P$ with $\epsilon$ a holomorphic unit, the local
ring being factorial and the $u_A$ being the local equations of the $D_A$.  Since $z_a-z_b$ is a nonzero
constant and $z_{i'}-z_b$, $z_a-z_i$ are units by Step~4,
\[
z_{i'}-z_i=\sigma\,\frac{(z_{i'}-z_b)(z_a-z_i)}{z_a-z_b}=\rho_P\cdot(\text{a holomorphic unit}).
\]

\emph{Step 6 (the functions $c_P$, $\xi^{(P)}$).}  Put $c_{A_0}=0$ and $\xi^{(A_0)}_i=z_i$.  For a cluster $P$
fix $k_P\in P$, and put $c_P=z_{k_P}$ and $\xi^{(P)}_i=(z_i-z_{k_P})/\rho_P$ for $i\in P$.  If $i\ne k_P$,
the smallest frame $Q$ containing $i$ and $k_P$ is contained in $P$, so
$\rho_Q=\rho_P\prod_{A\in\mathcal C,\,Q\subseteq A\subsetneq P}u_A$, and by Step~5 $\xi^{(P)}_i$ is this
monomial times a unit, hence holomorphic on $\Lambda_0$.  By construction $z_i=c_P+\rho_P\xi^{(P)}_i$.  If
$i,i'$ lie in distinct children of $P$, then $P$ is the smallest frame containing both, and
$\xi^{(P)}_i-\xi^{(P)}_{i'}=(z_i-z_{i'})/\rho_P$ is a unit by Step~5 (or Step~4 for $P=A_0$), so it does not
vanish at $x_0$.  Only finitely many shrinkings of $\Lambda_0$ were made.
\end{proof}

\begin{enumerate}[label=\textup{(GH)},leftmargin=*]
\item\label{GH} \emph{Curvature decreases in holomorphic subbundles.}  If $S\subseteq E$ is a
holomorphic subbundle of a Hermitian holomorphic vector bundle, with the induced metric, write
$i\Theta=i\sum_{j,k}R_{j\bar k}\,dz^j\wedge d\bar z^k$ and
$R(v,\bar v)=\sum_{j,k}R_{j\bar k}v^j\bar v^k$.  Then
$\langle R_S(v,\bar v)\xi,\xi\rangle
=\langle R_E(v,\bar v)\xi,\xi\rangle-|\beta(v)\xi|^2$
for $\xi\in S$, where $\beta$ is the second fundamental
form~\cite[Chapter~0, \S5, pp.~78--79]{GriffithsHarris}.  For $T_S\subseteq T_M|_S$, with $S$ a complex submanifold of a Kähler
manifold $M$, this is the Gauss equation
$R^S(\xi,\bar\xi,v,\bar v)=R^M(\xi,\bar\xi,v,\bar v)-|\sigma(v,\xi)|^2$.
\end{enumerate}
\begin{enumerate}[label=\textup{(GR\alph*)},leftmargin=*]
\item\label{GRa} A plurisubharmonic function on the complement of a closed analytic subset of
codimension at least one of a complex manifold, locally bounded above near that subset,
extends uniquely to a plurisubharmonic function on the manifold~\cite[Chapter~I, \S5.F, Theorem~5.24]{DemaillyCADG} (a proper analytic subset is pluripolar).
\item\label{GRb} A plurisubharmonic function on the complement of a closed analytic subset of
codimension at least two extends~\cite[pp.~175--176, I--II]{GrauertRemmert}.
\end{enumerate}
\begin{enumerate}[label=\textup{(D)},leftmargin=*]
\item\label{Dem} On a smooth projective variety, a $\Q$-line bundle carrying a singular
Hermitian metric whose local weights are plurisubharmonic is
pseudo-effective~\cite[Proposition~4.2(a)]{DemaillySHM},~\cite[Proposition~1.2 of the preprint]{BDPP}.
\end{enumerate}

We write a singular metric on a line bundle as $\|\sigma\|^2=e^{-\varphi}$ for a local frame
$\sigma$; $\varphi$ is the local weight and $i\partial\bar\partial\varphi$ the curvature current.
In local coordinates $(z_1,\dots,z_s)$ on $Z$ with $B=\{z_1\cdots z_b=0\}$: a Hermitian metric $g$
on $T_Z$ induces on $K_Z$ the metric with $\|dz_1\wedge\dots\wedge dz_s\|^2=1/\det g$, of weight
$\log\det g$; on $K_Z+B$, in the frame
$\tfrac{dz_1}{z_1}\wedge\dots\wedge\tfrac{dz_b}{z_b}\wedge dz_{b+1}\wedge\dots\wedge dz_s$, it has
weight $\log\det g_{\log}$, where $\det g_{\log}=|z_1\cdots z_b|^2\det g$ is the determinant of $g$
in the frame $(z_1\partial_1,\dots,z_b\partial_b,\partial_{b+1},\dots,\partial_s)$; if $e_L$ is a
local frame of a line bundle $L$ with a metric, $-(s+1)L$ has weight $(s+1)\log\|e_L\|^2$; and the
canonical singular metric on $\cO(-\delta F)$ has weight $-\delta\log|z_F|^2$, with $z_F$ a local
equation of $F$.  Hence the weight of $K_Z+B-\sum_F\delta_FF-(s+1)L$ is
\begin{equation}\label{eq:weight}
\varphi=\psi_{\log}-\sum_F\delta_F\log|z_F|^2,\qquad
\psi_{\log}=\log\det g_{\log}+(s+1)\log\|e_L\|^2 .
\end{equation}

\subsection{Clusters and frames}
\label{ss:frames}
Let $x_0\in\partial X$ with stable tree $T$; each mark $i$ is a leaf of mass $\mu_i$, and the total
mass is $2$.  There is a vertex $v_0$ of $T$ at which every branch has mass at most $1$: starting
at any vertex, step into a branch of mass greater than $1$ as long as one exists; one never steps
back, because the branch behind then has mass less than $1$, so the walk ends.  We fix such a
$v_0$, the \emph{centroid vertex}, and use it in~\ref{KK}.  Every cluster $A\in\mathcal C$ is
contained in a branch at $v_0$, so $\mu_A\le1$: the clusters are the light sides of the edges of
$T$, and $\alpha_A=1-\mu_A\in[0,1)$.  At most one cluster has $\mu_A=1$: if $A\subsetneq A'$ were
clusters with $\mu_A=1$ then $\mu_{A'}>1$, and if $A$, $A'$ were disjoint clusters of mass $1$ then
$A\cup A'$ would contain every mark, while $v_0$, of valence at least three, has a third branch
containing a mark.

The \emph{frames} are the clusters and the root $A_0$; the children of a frame partition it, and a
frame has at least two children.  For a cluster $D$ let $T(D)$ be the set of clusters strictly
contained in $D$, and $T(A_0)=\mathcal C$.  For a frame $P$ and a mark $j\notin P$, the smallest frame
$Q$ containing $P$ and $j$ has $j\in Q\smallsetminus Q^-$, where $Q^-$ is the child of $Q$
containing $P$.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:facts}
Let $P$ be a frame.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a cluster child $D$ of $P$ the function $\xi^{(P)}_D=\xi^{(P)}_i-u_D\xi^{(D)}_i$ does not
depend on $i\in D$, is holomorphic on $\Lambda_0$, and satisfies $c_D=c_P+\rho_P\xi^{(P)}_D$ and
$\xi^{(P)}_i=\xi^{(P)}_D+u_D\xi^{(D)}_i$ for $i\in D$.  For a singleton child $\{i\}$ put
$\xi^{(P)}_{\{i\}}=\xi^{(P)}_i$.  The points $e^P_D=\xi^{(P)}_D(x_0)$, for the children $D$ of $P$,
are pairwise distinct.
\item Let $Q\supsetneq P$ be a frame, $Q^-$ the child of $Q$ containing $P$, and
$j\in Q\smallsetminus Q^-$.  For every $R>0$ there are a neighbourhood $\Lambda_R$ of $x_0$ and a
holomorphic function $w_{P,j}(\xi;\lambda)$ on $\{|\xi|\le R\}\times\Lambda_R$, nowhere zero, such
that $x-z_j=\rho_Q\,w_{P,j}(\xi;\lambda)$ for $x=c_P+\rho_P\xi$ and
$\lambda\in\Lambda_R\smallsetminus\partial X$.
\item For $\lambda\in\Lambda_{3R}\smallsetminus\partial X$ and $x=c_P+\rho_P\xi$ with $|\xi|\le3R$,
\[
\omega_z=\kappa\,\rho_P^{1-\mu_P}\prod_{Q\supsetneq P}\rho_Q^{-\mu(Q\smallsetminus Q^-)}\,
U_P(\xi;\lambda)\prod_{k\in P}\bigl(\xi-\xi^{(P)}_k\bigr)^{-\mu_k}\,d\xi,
\]
where $|\kappa|=1$, the product runs over the frames $Q\supsetneq P$, and
$U_P=\prod_{Q\supsetneq P}\prod_{j\in Q\smallsetminus Q^-}w_{P,j}^{-\mu_j}$ is holomorphic and
nowhere zero on $\{|\xi|\le3R\}\times\Lambda_{3R}$.
\item If $P=Q_0\subsetneq Q_1\subsetneq\dots\subsetneq Q_m$ is the chain of clusters containing $P$
(for $P$ a cluster), then
$\rho_P^{1-\mu_P}\prod_{Q\supsetneq P}\rho_Q^{-\mu(Q\smallsetminus Q^-)}=\prod_{a=0}^mu_{Q_a}^{\alpha_{Q_a}}$,
up to a constant of modulus one; for $P=A_0$ this prefactor is $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $i\in D$, subtract the two instances of~\ref{KK}, using $\rho_D=\rho_Pu_D$:
$0=(c_P-c_D)+\rho_P(\xi^{(P)}_i-u_D\xi^{(D)}_i)$ on $\Lambda_0\smallsetminus\partial X$.  So
$\xi^{(P)}_i-u_D\xi^{(D)}_i=(c_D-c_P)/\rho_P$ there, which does not depend on $i$; the left side is
holomorphic on $\Lambda_0$, so independence of $i$ and the identity $c_D=c_P+\rho_P\xi^{(P)}_D$
extend to $\Lambda_0$ by continuity.  At $x_0$, $u_D=0$ and $\xi^{(P)}_D(x_0)=\xi^{(P)}_i(x_0)$ for
every $i\in D$; these points are distinct for distinct children by~\ref{KK}.

(b) Let $P=Q'_0\subsetneq Q'_1\subsetneq\dots\subsetneq Q'_{l}=Q^-\subsetneq Q'_{l+1}=Q$ be the frames
between $P$ and $Q$, each the parent of the previous.  Applying~(a) at each step,
$c_P=c_Q+\rho_Q\eta$ with
$\eta=\sum_{a=0}^{l}(\rho_{Q'_{a+1}}/\rho_Q)\,\xi^{(Q'_{a+1})}_{Q'_a}$.  Each ratio
$\rho_{Q'_{a+1}}/\rho_Q=\prod_{A\in\mathcal C,\,Q'_{a+1}\subseteq A\subsetneq Q}u_A$ is a monomial,
equal to $1$ for $a=l$ and vanishing at $x_0$ for $a<l$; so $\eta$ is holomorphic with
$\eta(x_0)=e^Q_{Q^-}$.  By~\ref{KK} for the frame $Q$,
$x-z_j=\rho_Q\bigl(\eta-\xi^{(Q)}_j+(\rho_P/\rho_Q)\xi\bigr)=:\rho_Qw_{P,j}$.  At $x_0$ the monomial
$\rho_P/\rho_Q$ vanishes (it contains $u_{Q^-}$, and $Q^-$ is a cluster since it contains $P$ with
$|P|\ge2$, or $P$ itself is $Q^-$), and $\xi^{(Q)}_j(x_0)=e^Q_{D_j}$ for the child $D_j\ni j$ of $Q$, with
$D_j\ne Q^-$.  So $w_{P,j}(\xi;x_0)=e^Q_{Q^-}-e^Q_{D_j}\ne0$ for all $|\xi|\le R$, and by continuity
and compactness $w_{P,j}\ne0$ on $\{|\xi|\le R\}\times\Lambda_R$ for a neighbourhood $\Lambda_R$.

(c) For $k\in P$, $x-z_k=\rho_P(\xi-\xi^{(P)}_k)$, and $dx=\rho_P\,d\xi$; for $j\notin P$ use~(b) for
the unique frame $Q$ with $j\in Q\smallsetminus Q^-$.  The set $\{|\xi|\le3R\}\times\Lambda_{3R}$ is
simply connected and $w_{P,j}$ does not vanish there, so $U_P$ has a holomorphic branch.

(d) The variable $u_{Q_a}$ divides $\rho_{Q_b}$ exactly when $b\le a$.  Its exponent on the left side
is therefore $(1-\mu_P)-\sum_{b=1}^a\mu(Q_b\smallsetminus Q_{b-1})=1-\mu(Q_a)=\alpha_{Q_a}$, since
the sets $Q_b\smallsetminus Q_{b-1}$ partition $Q_a\smallsetminus P$; the remaining frame $A_0$ has
$\rho_{A_0}=1$.  For $P=A_0$ the product is empty.
\end{proof}

\paragraph{Constants.}  For each frame $P$ fix $R_P>0$ with $|e^P_D|<R_P/8$ for all children $D$ of
$P$.  Fix also a complex number $\omega_P$ of modulus one such that the real numbers
$h_P(e^P_D)=\operatorname{Re}(e^P_D\bar\omega_P)$, for the children $D$ of $P$, are pairwise distinct, and list
the children as $D_1,\dots,D_m$ ($m\ge2$) in increasing order of $h_P(e^P_D)$; write $e_a=e^P_{D_a}$.
Then fix $r_P>0$ with $8r_P<|e^P_D-e^P_{D'}|$ for distinct children $D\ne D'$, $3r_P<R_P/8$, and
\begin{enumerate}[label=\textup{(R3)},leftmargin=*]
\item\label{R3} $12r_P<\operatorname{dist}(e_c,[e_a,e_{a+1}])$ for all $a$ and all $c\notin\{a,a+1\}$, and
$12r_P<h_P(e_{a+1})-h_P(e_a)$ for all $a$.
\end{enumerate}
This is possible: the segments $[e_a,e_{a+1}]$ are monotone for $h_P$, so for $c\notin\{a,a+1\}$ the value
$h_P(e_c)$ lies outside the interval $[h_P(e_a),h_P(e_{a+1})]$ and $e_c$ is not on the segment.
Fix a polydisc $\Lambda_1\subseteq\Lambda_0$ centred at $x_0$ so small that for all frames $P$, all
children $D'$ of $P$, all clusters $D$ and all $k\in D$:
\begin{enumerate}[label=\textup{(N\arabic*)},leftmargin=*]
\item\label{N1} $|\xi^{(P)}_{D'}-e^P_{D'}|<r_P/4$;
\item\label{N2} $|\xi^{(D)}_k|<R_D/4$;
\item\label{N3} $|u_D|R_D<r_P/4$ whenever the cluster $D$ is a child of the frame $P$;
\item\label{N4} $\Lambda_1\subseteq\Lambda_{3R_P}$ for every frame $P$, with $\Lambda_{3R_P}$ as
in \Cref{lem:facts}(b);
\end{enumerate}
and fix a closed polydisc $\Lambda'\subseteq\Lambda_1$ centred at $x_0$, with interior $\mathcal N$.
These are finitely many open conditions satisfied at $x_0$ (for~\ref{N2}, $\xi^{(D)}_k(x_0)$ is the
position of the child of $D$ containing $k$; for~\ref{N3}, $u_D(x_0)=0$).  For a singleton
child $D=\{k\}$ of a frame $P$, \ref{N1} gives $|\xi^{(P)}_k-e^P_D|<r_P/4$.
For a cluster child $D$ and $k\in D$, \Cref{lem:facts}(a) and \ref{N1}--\ref{N3} give
\begin{equation}\label{eq:21}
|\xi^{(P)}_k-e^P_D|\le|\xi^{(P)}_D-e^P_D|+|u_D||\xi^{(D)}_k|
<r_P/4+r_P/16<r_P/2 .
\end{equation}
Thus $|\xi^{(P)}_k-e^P_D|<r_P/2$ in both cases.

\subsection{The Hodge line}
\label{ss:hodge}
On $U$ let $\mathcal L$ be the line subbundle of $\mathbb V\otimes\cO_U$ spanned by the class of
$\omega_z$; by~\ref{DM3} it does not depend on the normalization of the configuration, and we give it
the Hodge metric $\|\sigma\|^2=H(\sigma,\sigma)$.  Fix a rational coupling $(c_{ij})$ for $\mu$ and let $q$
be a common denominator of the $\mu_i$ and the $c_{ij}$.  For $x_0\in\partial X$ with a chart
of~\ref{KK} (for some choice of the centroid vertex), let $e_{x_0}$ be the local branch frame of $\mathcal L$
on $\Lambda_0\smallsetminus\partial X$ given by the class of $\omega_z$ in the root normalization.
The choice of branches changes $e_{x_0}$ by a root of unity of order dividing $q$, so
$e_{x_0}^{\otimes q}$ is a single-valued frame of $\mathcal L^{\otimes q}$ there.
By~\ref{DM2}, $\|e_{x_0}\|^2=c_0I(z)$.

The section obtained by taking products of two-pole differentials with
nonnegative pair weights occurs in Koziarz and Nguyen
\cite[\S\S8.1--8.3, (22) and the following paragraph]{KoziarzNguyen}.
Here the coupling may be signed, and the powered frames are compared
also at balanced edges.

\begin{lemma}\label{lem:Lgood}
Let $\Omega_z=\omega_z\prod_{i<j}(z_i-z_j)^{c_{ij}}$, computed in any normalization with all marks finite.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Omega$ is invariant under $\mathrm{PGL}_2$ up to a root of unity of order dividing $q$, so $\Omega^q$
is a nowhere vanishing section of $\mathcal L^{\otimes q}$ over $U$.
\item In every chart of~\ref{KK}, at any point $x_0\in\partial X$ and for any choice of the centroid vertex,
$(\Omega/e_{x_0})^q=\prod_{A\in\mathcal C}u_A^{q\ell_A}\cdot\varepsilon_{x_0}$ on $\Lambda_0\smallsetminus\partial X$, with
$\varepsilon_{x_0}$ holomorphic and nowhere zero on $\Lambda_0$ (after shrinking $\Lambda_0$), and $q\ell_A\in\Z$.
\item The powered frames $e_{x_0}^{\otimes q}$, together with $\mathcal L^{\otimes q}$ on $U$,
define the $q$-th power of a $\Q$-line bundle $L^{\mathrm{good}}$ on $X$ extending $\mathcal L$;
this $\Q$-line bundle does not depend on the coupling.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x=M(x')=(\alpha x'+\beta)/(\gamma x'+\delta)$ with $z_i=M(z'_i)$.  Then
$x-z_i=(\alpha\delta-\beta\gamma)(x'-z'_i)/((\gamma x'+\delta)(\gamma z'_i+\delta))$ and
$dx=(\alpha\delta-\beta\gamma)\,dx'/(\gamma x'+\delta)^2$, so, using $\sum_i\mu_i=2$,
$\omega_z=(\alpha\delta-\beta\gamma)^{-1}\prod_i(\gamma z'_i+\delta)^{\mu_i}\omega_{z'}$.  Also
$z_i-z_j=(\alpha\delta-\beta\gamma)(z'_i-z'_j)/((\gamma z'_i+\delta)(\gamma z'_j+\delta))$, so, using
$\sum_{i<j}c_{ij}=1$ and $\sum_{j\ne i}c_{ij}=\mu_i$,
$\prod_{i<j}(z_i-z_j)^{c_{ij}}=(\alpha\delta-\beta\gamma)\prod_i(\gamma z'_i+\delta)^{-\mu_i}\prod_{i<j}(z'_i-z'_j)^{c_{ij}}$.
The factors cancel in the product, up to the choices of branches of powers with exponents $\mu_i$ and
$c_{ij}$, that is up to roots of unity of order dividing $q$.

(b) In the root normalization $(\Omega/e_{x_0})^q=\prod_{i<j}(z_i-z_j)^{qc_{ij}}$, a product with integer
exponents.  For $i\ne j$ let $P(i,j)$ be the smallest frame containing both; then $i$, $j$ lie in distinct
children of $P(i,j)$, and by~\ref{KK}, $z_i-z_j=\rho_{P(i,j)}(\xi^{(P(i,j))}_i-\xi^{(P(i,j))}_j)$, where the
second factor does not vanish at $x_0$; shrink $\Lambda_0$ so that none of these finitely many factors
vanishes on $\Lambda_0$.  So $(\Omega/e_{x_0})^q=\prod_P\rho_P^{qL_P}\cdot\varepsilon_{x_0}$ with
$L_P=\sum\{c_{ij}:i<j,\ P(i,j)=P\}$ and $\varepsilon_{x_0}=\prod_{i<j}(\xi^{(P(i,j))}_i-\xi^{(P(i,j))}_j)^{qc_{ij}}$
holomorphic and nowhere zero.  The coordinate $u_A$, $A\in\mathcal C$, divides $\rho_P$ exactly when
$P\subseteq A$, and $P(i,j)\subseteq A$ exactly when $i,j\in A$, $A$ being a frame.  So the exponent of $u_A$
is $q\sum_{i<j,\ i,j\in A}c_{ij}=q\ell_A$, computed on $A$, which is a light side since clusters have mass at
most $1$ (\Cref{ss:frames}).  Finally $q\ell_A\in\Z$ since $q$ is a common denominator of the $c_{ij}$.

(c) It suffices to show that for two charts, $\Lambda_0$ at $x_0$ and $\tilde\Lambda_0$ at $\tilde x_0$ (possibly
$\tilde x_0=x_0$ with another centroid vertex, which happens when a cluster has mass exactly $1$), the
function $(e_{x_0}/e_{\tilde x_0})^q$ on $(\Lambda_0\cap\tilde\Lambda_0)\smallsetminus\partial X$ extends to a
holomorphic nowhere vanishing function on $\Lambda_0\cap\tilde\Lambda_0$.  By~(a) and~(b),
\[
\Bigl(\frac{e_{x_0}}{e_{\tilde x_0}}\Bigr)^q=\frac{(\Omega/e_{\tilde x_0})^q}{(\Omega/e_{x_0})^q}
=\frac{\prod_{\tilde A}\tilde u_{\tilde A}^{\,q\ell_{\tilde A}}\,\varepsilon_{\tilde x_0}}{\prod_Au_A^{q\ell_A}\,\varepsilon_{x_0}} .
\]
Let $x$ be a point of the overlap.  A boundary divisor $D$ through $x$ meets both charts, so it is $D_A$ for a
cluster $A$ of $x_0$ and $D_{\tilde A}$ for a cluster $\tilde A$ of $\tilde x_0$, with
$\{\tilde A,\tilde A^c\}=\{A,A^c\}$; both $u_A$ and $\tilde u_{\tilde A}$ are local equations of $D$ near $x$,
so $\tilde u_{\tilde A}/u_A$ is a holomorphic unit near $x$; and $\ell_{\tilde A}=\ell_A$, because either
$\tilde A=A$, or $\tilde A=A^c$, in which case both $A$ and $A^c$ are light sides, $\mu_A=1$, and
$\ell_A=\ell_{A^c}$ (\Cref{ss:weights}).  The coordinates of the other clusters of either chart do not vanish
near $x$, so their integral powers are holomorphic units near $x$.  Hence the ratio is a holomorphic unit near
$x$.  The branch frames $e_{x_0}$ do not involve the coupling, so neither does $L^{\mathrm{good}}$.
\end{proof}

\begin{lemma}\label{lem:L-good}
The section $\Omega$ of \Cref{lem:Lgood} is a meromorphic section of $L^{\mathrm{good}}$ (up to roots of unity)
with divisor $\sum_A\ell_AD_A$.  Consequently $L^{\mathrm{good}}\cong L_\mu$ in $\Pic(X)_\Q$, and the class of
$L_\mu$ does not depend on the coupling.
\end{lemma}

\begin{proof}
By \Cref{lem:Lgood}(a), $\Omega^q$ has neither zeros nor poles on $U$.  Near a point $x_0\in\partial X$, in a chart
of~\ref{KK}, $\Omega^q=\prod_{A\in\mathcal C}u_A^{q\ell_A}\varepsilon_{x_0}\,e_{x_0}^q$ by \Cref{lem:Lgood}(b), with
$\varepsilon_{x_0}$ a unit and $e_{x_0}^q$ a local frame of $(L^{\mathrm{good}})^{\otimes q}$, and $u_A$ is a reduced
local equation of $D_A$.  So the divisor of $\Omega^q$ is $q\sum_A\ell_AD_A$ near every boundary point, hence
everywhere.  This gives $L^{\mathrm{good}}\cong\cO(L_\mu)$ in $\Pic(X)_\Q$.  Since $L^{\mathrm{good}}$ does not depend on the
coupling, neither does the class of $L_\mu$.
\end{proof}

\subsection{The curvature constant}
\label{ss:curvconst}
On $\{p\in\mathbb V:H(p,p)>0\}$ the form $i\partial\bar\partial(-\log H(p,p))$ is invariant under
rescaling $p$, so it defines a form $\omega_{\mathbb B}$ on $\mathbb B$, invariant under the unitary
group of $H$, in particular under monodromy.  The pullback of $\omega_{\mathbb B}$ by the period map
is therefore a well-defined form on $U$, and since the period vector of $e_{x_0}$ is $P(z)$,
\begin{equation}\label{eq:omegaL}
f^*\omega_{\mathbb B}=-i\partial\bar\partial\log\|e_{x_0}\|^2=:\omega_L
\end{equation}
is the curvature form of $\mathcal L$ with the Hodge metric; here and below $f$ denotes the period
map on $U$, or on $Z\smallsetminus B$, and $g=f^*\omega_{\mathbb B}$ the pulled-back (possibly
degenerate) metric.

The induced curvature estimate for the ball, expressed as a ratio of
the intrinsic and ambient constants, appears in
Cadorel~\cite[Propositions~2.4 and 3.1]{Cadorel}.

\begin{lemma}\label{lem:ric}
Let $S\subseteq\mathbb B$ be a complex submanifold of dimension $s\ge1$ with the Kähler metric
$g_S$ induced by $\omega_{\mathbb B}$.  Then $i\partial\bar\partial\log\det g_S\ge(s+1)\,\omega_{\mathbb B}|_S$,
with equality at a point if and only if the second fundamental form of $S$ vanishes there.
\end{lemma}

\begin{proof}
Choose a basis of $\mathbb V$ in which $H=|p_0|^2-\sum_{j\ge1}|p_j|^2$; in the affine coordinates
$w_j=p_j/p_0$, $\mathbb B$ is the unit ball and $\omega_{\mathbb B}=i\partial\bar\partial(-\log(1-|w|^2))$.
The unitary group of $H$ acts transitively on $\mathbb B$ preserving $\omega_{\mathbb B}$, so it
suffices to compute at $w=0$.  There
$g_{j\bar k}=\delta_{jk}/(1-|w|^2)+\bar w_jw_k/(1-|w|^2)^2=\delta_{jk}+O(|w|^2)$, so the first
derivatives of $g$ vanish at $0$ and $\partial_l\partial_{\bar m}g_{j\bar k}(0)=\delta_{jk}\delta_{lm}+\delta_{jm}\delta_{kl}$.
The Chern curvature of $T\mathbb B$ at $0$ is therefore
$R(\xi,\bar\xi,v,\bar v)=-(|\xi|^2|v|^2+|\langle\xi,v\rangle|^2)$.  Let $e_1,\dots,e_s$ be an
orthonormal basis of $T_S$ at the point and $v\in T_S$.  By~\ref{GH},
\[
\mathrm{Ric}_S(v,\bar v)=\sum_aR^S(e_a,\bar e_a,v,\bar v)\le\sum_aR(e_a,\bar e_a,v,\bar v)
=-\Bigl(s|v|^2+\sum_a|\langle e_a,v\rangle|^2\Bigr)=-(s+1)|v|^2,
\]
the last step because $v\in T_S$, with equality if and only if the second fundamental form vanishes.
Since $\mathrm{Ric}_S=-i\partial\bar\partial\log\det g_S$ and $|v|^2=\omega_{\mathbb B}(v,\bar v)$ (as
Hermitian forms), this is the claim.
\end{proof}

\begin{corollary}\label{cor:psh}
On the open subset of $Z\smallsetminus B$ where $f|_Z$ is an immersion, the functions
$\psi=\log\det g+(s+1)\log\|e\|^2$ and $\psi_{\log}$ of~\eqref{eq:weight} are plurisubharmonic, for every
local frame $e$ of $L^{\mathrm{good}}$.
\end{corollary}

\begin{proof}
Near such a point, $f|_Z$ maps a neighbourhood biholomorphically onto a complex submanifold $S$ of
dimension $s$, and in coordinates on $Z$, $\det g=|\mathrm{Jac}|^2\det g_S\circ f$ with $\log|\mathrm{Jac}|^2$
pluriharmonic.  By~\eqref{eq:omegaL}, $-(s+1)i\partial\bar\partial\log\|e\|^2=(s+1)f^*\omega_{\mathbb B}$
(a change of frame adds a pluriharmonic function).  So
$i\partial\bar\partial\psi=f^*\bigl(i\partial\bar\partial\log\det g_S-(s+1)\omega_{\mathbb B}\bigr)\ge0$ by
\Cref{lem:ric}; and $\psi_{\log}-\psi=\log|z_1\cdots z_b|^2$ is pluriharmonic off $B$.
\end{proof}

\subsection{An upper bound at every boundary point}

\begin{lemma}\label{lem:schwarz}
Let $F\colon\Delta\to\mathbb B$ be holomorphic on the unit disc.  Then
$F^*\omega_{\mathbb B}\le\omega_\Delta=i\partial\bar\partial(-\log(1-|\zeta|^2))$.  The same holds for
holomorphic maps from the upper half-plane $\mathbb H$, with $\omega_{\mathbb H}=i\partial\bar\partial(-\log\operatorname{Im}\tau)$.
\end{lemma}

\begin{proof}
Both forms are invariant under the respective automorphism groups, which act transitively, so we
may assume $F(0)=0$ and compare at $\zeta=0$, where both metrics are Euclidean.  For every unit
vector $e$ of $\C^n$, the function $\langle F,e\rangle$ maps $\Delta$ to $\Delta$ and fixes $0$, so
$|\langle F'(0),e\rangle|\le1$ by Schwarz's lemma; hence $|F'(0)|\le1$.  The map
$\tau\mapsto(\tau-i)/(\tau+i)$ is an isomorphism $\mathbb H\to\Delta$ carrying $\omega_\Delta$ to
$\omega_{\mathbb H}$, because $1-|(\tau-i)/(\tau+i)|^2=4\operatorname{Im}\tau/|\tau+i|^2$ and
$\log|\tau+i|^2$ is harmonic.
\end{proof}

\begin{corollary}\label{cor:bdrybound}
Let $p\in B$ and let $(t_1,\dots,t_b,w)$ be coordinates on a polydisc around $p$ with
$B=\{t_1\cdots t_b=0\}$, $|t_j|<1$, $|w_l|<1$.  On $\{|t_j|<\tfrac12,|w_l|<\tfrac12\}\smallsetminus B$,
\[
g(t_j\partial_{t_j},t_j\partial_{t_j})\le\frac1{4\log^2(1/|t_j|)},\qquad g(\partial_{w_l},\partial_{w_l})\le2,
\]
and hence $\det g_{\log}\le C$ for a constant $C$.
\end{corollary}

\begin{proof}
Restrict $f$ to the disc $w_l\mapsto(t,w)$, the other coordinates fixed: it lies in $Z\smallsetminus B$ and
is simply connected, so $f$ has a branch on it, and \Cref{lem:schwarz} gives
$g(\partial_{w_l},\partial_{w_l})\le(1-|w_l|^2)^{-2}\le2$.  Restrict $f$ to $0<|t_j|<1$, the other
coordinates fixed, and lift to $\mathbb H$ by $t_j=e^{2\pi i\tau}$; the lift is single-valued.  Since
$t_j\partial_{t_j}=(2\pi i)^{-1}\partial_\tau$ and $\omega_{\mathbb H}$ has
$\omega_{\mathbb H}(\partial_\tau,\partial_{\bar\tau})=1/(4(\operatorname{Im}\tau)^2)$ with
$\operatorname{Im}\tau=\log(1/|t_j|)/2\pi$, \Cref{lem:schwarz} gives
$g(t_j\partial_{t_j},t_j\partial_{t_j})\le(2\pi)^{-2}\cdot\pi^2/\log^2(1/|t_j|)=1/(4\log^2(1/|t_j|))$.  By
Hadamard's inequality the determinant of a positive semidefinite Hermitian matrix is at most the
product of its diagonal entries.
\end{proof}

\subsection{The Hodge norm near the boundary}

\begin{lemma}\label{lem:norm}
Let $x_0\in\partial X$ with the chart of~\ref{KK} and the constants of \Cref{ss:frames}.  There are
constants $c,C>0$ such that for $\lambda\in\mathcal N\smallsetminus\partial X$
\[
c\le I(z)\le C\Bigl(1+\sum_{A\in\mathcal C,\ \mu_A=1}\log\frac1{|u_A|}\Bigr),
\]
$z$ the root normalization; the sum has at most one term.
\end{lemma}

\begin{proof}
For a frame $P$ let $\Omega_P$ be the set of $x=c_P+\rho_P\xi$ with $|\xi|\le R_P$ and
$|\xi-\xi^{(P)}_D|\ge R_D|u_D|$ for every cluster child $D$ of $P$.  By \Cref{lem:facts}(a), for a
cluster child $D$ the disc $\{|\xi-\xi^{(P)}_D|<R_D|u_D|\}$ of the frame $P$ is the disc
$\{|\zeta|<R_D\}$ of the frame $D$ ($x=c_D+\rho_D\zeta$ with $\xi=\xi^{(P)}_D+u_D\zeta$).  By~\ref{N1},
\ref{N3} these discs lie in $D(e^P_D,r_P/2)\subseteq\{|\xi|\le R_P\}$ and are pairwise disjoint.
Proceeding from the root down the laminar family, the $x$-plane is therefore, up to finitely many
circles, the disjoint union of $\{|x|>R_{A_0}\}$ and of the sets $\Omega_P$ for the frames $P$.

On $|x|>R_{A_0}$ we have $|z_k|<R_{A_0}/4$ by~\eqref{eq:21}, so $|x-z_k|\ge\tfrac34|x|$ and the
integrand of $I$ is at most $(4/3)^4|x|^{-4}$; the integral over this region is bounded.  On
$\Omega_P$, by \Cref{lem:facts}(c) and $dA(x)=|\rho_P|^2dA(\xi)$, the integrand of $I$, written as a density against
$dA(\xi)$ (the factor $|\rho_P|^2$ coming from $dA(x)$ is included in the prefactor), is
\[
\Bigl|\rho_P^{1-\mu_P}\prod_{Q\supsetneq P}\rho_Q^{-\mu(Q\smallsetminus Q^-)}\Bigr|^2|U_P|^2
\prod_{k\in P}|\xi-\xi^{(P)}_k|^{-2\mu_k}\,dA(\xi).
\]
The prefactor is $\prod_a|u_{Q_a}|^{2\alpha_{Q_a}}\le1$ by \Cref{lem:facts}(d), since $\alpha\ge0$ and
$|u_A|<1$ on $\Lambda_0$ by~\ref{KK}, and $|U_P|^2$ is bounded on $\{|\xi|\le R_P\}\times\Lambda'$, a compact set on which $U_P$ is
continuous.  For $\xi\in\Omega_P$ outside all the discs $D(e^P_D,r_P)$ every factor
$|\xi-\xi^{(P)}_k|$ is at least $r_P/2$ by~\eqref{eq:21}.  In $D(e^P_D,r_P)$, the factors with $k\notin D$
are at least $8r_P-r_P-r_P/2>r_P$.  If $D=\{k\}$ is a singleton, the remaining factor is
$|\xi-\xi^{(P)}_k|^{-2\mu_k}$, integrable since $\mu_k<1$.  If $D$ is a cluster, put
$s=\xi-\xi^{(P)}_D$; on $\Omega_P$ we have $|s|\ge R_D|u_D|$ and, for $k\in D$,
$\xi-\xi^{(P)}_k=s-u_D\xi^{(D)}_k$ with $|u_D\xi^{(D)}_k|\le|u_D|R_D/4\le|s|/4$ by~\ref{N2}, so
$\prod_{k\in D}|\xi-\xi^{(P)}_k|^{-2\mu_k}\le(4/3)^{2\mu_D}|s|^{-2\mu_D}$, and
\[
\int_{R_D|u_D|\le|s|\le2r_P}|s|^{-2\mu_D}\,dA(s)=2\pi\int_{R_D|u_D|}^{2r_P}\rho^{1-2\mu_D}\,d\rho
\le
\begin{cases}\dfrac{2\pi(2r_P)^{2-2\mu_D}}{2-2\mu_D},&\mu_D<1,\\[2mm]
2\pi\log\dfrac{2r_P}{R_D|u_D|},&\mu_D=1.\end{cases}
\]
Summing over the finitely many frames gives the upper bound.  For the lower bound, on
$R_{A_0}\le|x|\le2R_{A_0}$ every $|x-z_k|\le3R_{A_0}$, so the integrand is at least $(3R_{A_0})^{-4}$, and
$I(z)\ge3\pi R_{A_0}^2(3R_{A_0})^{-4}$.  The last assertion was shown in \Cref{ss:frames}.
\end{proof}

\subsection{The local form of the period map}
\label{ss:localformstatement}
Let $x_0\in\partial X$ lie on no resonant divisor, so that $0<\alpha_A<1$ for every cluster $A$.  For a
set $\mathcal S\subseteq\mathcal C$ let
$\mathcal N_{\mathcal S}=\{\lambda\in\mathcal N:u_A\ne0,\ |\arg u_A|<\pi/2\text{ for }A\in\mathcal S\}$, on which
the powers $u_A^\gamma$ are defined with the principal logarithm, and let
$\mathcal A_{\mathcal S}(\mathcal N)$ be the ring of functions on $\mathcal N_{\mathcal S}$ of the form
$\Phi\bigl((u_A^{\alpha_A})_{A\in\mathcal S},\lambda\bigr)$ with $\Phi(v,\lambda)$ holomorphic on the product
of a polydisc in $v\in\C^{\mathcal S}$ and $\mathcal N$.
The local plumbing construction of Koziarz and Nguyen
\cite[Lemmas~5.3, 5.5--5.6 and Proposition~5.7]{KoziarzNguyen}
gives period blocks with monomial factors in the fractional powers of
the node parameters.  Their Propositions~6.1--6.2 give the corresponding
limiting norm of the principal block.  The formulation below uses the
edges of the tree at $x_0$ and the root-normalized frame.  In
\Cref{sec:localform} we prove:

\begin{theorem}\label{thm:localform}
Let $x_0\in\partial X$ lie on no resonant divisor.  After shrinking the polydisc $\mathcal N$, there is a
basis of the twisted homology of~\ref{DM1}, continued over the simply connected set
$\mathcal N_{\mathcal C}$, whose period vector satisfies $P\in\mathcal A_{\mathcal C}(\mathcal N)^{N-2}$.  The same
holds for the chart obtained by replacing each $u_A$ by $e^{i\theta_A}u_A$ for any real constants
$\theta_A$.
\end{theorem}

\begin{corollary}\label{cor:gain}
In the situation of \Cref{thm:localform}, write $P=\Phi(v,\lambda)$ with $v_A=u_A^{\alpha_A}$, and let
$P^0=\Phi(0,x_0)$.  Then $H(P^0,P^0)>0$, so $[P^0]\in\mathbb B$; and in an affine chart of $\mathbb B$
around $[P^0]$ the period map is $\tilde\Phi(v,\lambda)$ with $\tilde\Phi$ holomorphic on the product of a
polydisc and a neighbourhood of $x_0$.
\end{corollary}

\begin{proof}
By~\ref{DM2} and \Cref{lem:norm}, $H(P(\lambda),P(\lambda))=c_0I(z)\ge c_0c>0$ on
$\mathcal N_{\mathcal C}$, and $P(\lambda)\to P^0$ as $\lambda\to x_0$ in $\mathcal N_{\mathcal C}$, because
$v\to0$; so $H(P^0,P^0)\ge c_0c>0$.  Choose a basis of $\mathbb V$, orthonormal for $H$ with signature
$(1,N-3)$, whose first vector is a multiple of $P^0$; then the first coordinate $p_0(P)$ is the
function $p_0\circ\Phi$, which is a unit of the ring of holomorphic functions of $(v,\lambda)$ near
$(0,x_0)$, since $p_0(P^0)\ne0$.  So $w_j=p_j(P)/p_0(P)$ are holomorphic functions of $(v,\lambda)$ near
$(0,x_0)$.
\end{proof}

\subsection{The local bound}

\begin{proposition}\label{prop:localbound}
Let $F$ be a component of $B$ and $p\in F$ a general point: $p$ lies on no other component of $B$,
and its image in $X$ lies on exactly the divisors $D_A$ with $m_{F,A}>0$.  Let $(t,w)$ be
coordinates near $p$ with $F=\{t=0\}$, and let $e$ be a local frame of $L^{\mathrm{good}}$ near the
image of $p$.  On a punctured neighbourhood of $p$ (that is, off $F$):
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $F$ is not resonant, $\psi_{\log}\le\delta_F\log|t|^2+O(1)$;
\item in all cases, $\psi_{\log}\le(s+1)\log\bigl(1+\log(1/|t|)\bigr)+O(1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $x_0$ be the image of $p$ in $X$, with the chart of~\ref{KK}; its clusters are the $A$ with
$m_{F,A}>0$, and near $p$ we have $u_A|_Z=t^{m_A}\epsilon_A$ with $m_A=m_{F,A}\ge1$ and $\epsilon_A$ a
holomorphic unit, because $p$ lies on no other component of $B$ and $D_A$ meets a neighbourhood of
$p$ only in $F$.  We may take $e=e_{x_0}$, since another frame changes $\psi_{\log}$ by a bounded
function near $p$.

(b) By \Cref{cor:bdrybound}, $\log\det g_{\log}\le O(1)$.  By~\ref{DM2} and \Cref{lem:norm},
$\|e\|^2=c_0I(z)\le C(1+\log(1/|u_A|))$ for the resonant cluster $A$, if there is one, and
$\log(1/|u_A|)=m_A\log(1/|t|)+O(1)$.  So $(s+1)\log\|e\|^2\le(s+1)\log(1+\log(1/|t|))+O(1)$.

(a) Now every cluster of $x_0$ is nonresonant.  Shrink the neighbourhood of $p$ so that, for a fixed
continuous branch of $\arg\epsilon_A$, the variation of $\arg\epsilon_A$ is less than a fixed
$\delta<\pi/4$, and let $m_{\max}=\max_Am_A$.  Cover the punctured $t$-disc by finitely many closed
sectors $\Sigma_\sigma$ of opening $\pi/(2m_{\max})$.  On $\Sigma_\sigma\times\{w\}$ the argument
$m_A\arg t+\arg\epsilon_A$ of $u_A|_Z$ varies in an interval of length at most
$m_A\pi/(2m_{\max})+2\delta<\pi$, so there are constants $\theta_{A,\sigma}$ such that
$|\arg(e^{-i\theta_{A,\sigma}}u_A)|<\pi/2$ on $\Sigma_\sigma$.  Apply \Cref{thm:localform} and
\Cref{cor:gain} to the chart with $u_A$ replaced by $e^{-i\theta_{A,\sigma}}u_A$: on $\Sigma_\sigma$
(for $|t|$ and $|w|$ small) the period map is $\tilde\Phi(v,\lambda)$ in an affine chart of $\mathbb B$, with
$v_A=(e^{-i\theta_{A,\sigma}}u_A)^{\alpha_A}$, and takes values in a compact subset of $\mathbb B$, on which
$\omega_{\mathbb B}$ is bounded by a constant times the Euclidean metric of the chart.  On
$\Sigma_\sigma$, $v_A=\exp(\alpha_A\log(e^{-i\theta_{A,\sigma}}t^{m_A}\epsilon_A))$, so
$t\partial_tv_A=\alpha_Av_A(m_A+t\partial_t\epsilon_A/\epsilon_A)$ and $|t\partial_tv_A|\le C|t|^{\alpha_Am_A}$,
while $t\partial_t$ of a holomorphic function of $(t,w)$ is $O(|t|)$ and the $w$-derivatives are
bounded.  By the chain rule $|t\partial_tf|\le C(|t|+\sum_A|t|^{\alpha_Am_A})\le C'|t|^{\delta_F}$, since
$\delta_F=\min(1,\min_A\alpha_Am_A)$ and $|t|<1$, and $|\partial_wf|\le C$.  Hence
$g(t\partial_t,t\partial_t)\le C|t|^{2\delta_F}$ and the other diagonal entries of $g_{\log}$ are bounded, so
$\det g_{\log}\le C|t|^{2\delta_F}$ by Hadamard's inequality.  Since $g$ does not depend on the branch
of $f$, this holds on each of the finitely many sectors, hence on the punctured neighbourhood.
Finally $\|e\|^2=c_0I(z)\le C$ by \Cref{lem:norm}.  So $\psi_{\log}\le\delta_F\log|t|^2+O(1)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:gain}}{the theorem}}
Let $M=K_Z+B-\sum_F\delta_FF-(s+1)L_\mu|_Z$.  By \Cref{lem:L-good} we may replace $L_\mu$ by
$L^{\mathrm{good}}$, with the Hodge metric on $U$.  Give $K_Z+B$ the metric induced by $g$ in
logarithmic frames, and $\cO(-\delta_FF)$ the canonical singular metrics.  In local frames the weight of
$M$ is~\eqref{eq:weight}; frames differ by holomorphic units, so the weights glue to a singular
metric on the $\Q$-line bundle $M$ over $Z\smallsetminus B$, and we show that the weights are
plurisubharmonic on all of $Z$ after extension.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item On the open subset of $Z\smallsetminus B$ where $f|_Z$ is an immersion, $\varphi$ is
plurisubharmonic by \Cref{cor:psh}.
\item The set $\Sigma_0\subseteq Z\smallsetminus B$ where $f|_Z$ is not an immersion is a proper analytic
subset: by~\ref{DM3}, $f$ is a local biholomorphism on $U$, so $f|_V$ is an immersion on the smooth
locus of $V\cap U$, and $Z\to V$ is an isomorphism over a dense open subset of $V$.  Near $\Sigma_0$
the metric $g$ is continuous, so $\log\det g$ is bounded above, and $\|e\|$ is continuous; so $\varphi$
is locally bounded above near $\Sigma_0$ and extends to a plurisubharmonic function on
$Z\smallsetminus B$ by~\ref{GRa}.
\item Let $\Sigma\subseteq B$ be the union over the components $F$ of the points of $F$ that are not
general in the sense of \Cref{prop:localbound}; it is a proper Zariski-closed subset of each $F$ and
contains the intersections $F\cap F'$.  Let $p\in F\smallsetminus\Sigma$.  If $F$ is not resonant,
\Cref{prop:localbound}(a) gives $\varphi=\psi_{\log}-\delta_F\log|t|^2\le O(1)$ on a punctured neighbourhood
of $p$, including at points of $\Sigma_0$, since these are upper bounds.  If $F$ is resonant,
$\delta_F=0$ and \Cref{prop:localbound}(b) gives $\varphi\le(s+1)\log(1+\log(1/|t|))+C$ near $p$.
For $\eta>0$ and fixed $w$, the function $t\mapsto\varphi(t,w)+\eta\log|t|^2$ is subharmonic on
$0<|t|<r_0$, by step~(2), and tends to $-\infty$ as $t\to0$; so it extends subharmonically across
$t=0$, and by the maximum principle
$\varphi(t,w)+\eta\log|t|^2\le\max_{|t'|=r_0}\varphi(t',w)+\eta\log r_0^2$ for $|t|\le r_0$.  Letting
$\eta\to0$ gives $\varphi(t,w)\le\max_{|t'|=r_0}\varphi(t',w)$, which is bounded for $w$ near the
coordinate of $p$, $\varphi$ being upper semicontinuous on the compact set $\{|t'|=r_0\}\times\{|w|\le r'\}$.
In both cases $\varphi$ is bounded above near $p$ off $F$, and by~\ref{GRa} it extends to a
plurisubharmonic function on $Z\smallsetminus\Sigma$.
\item $\Sigma$ has codimension at least two in $Z$, so by~\ref{GRb} the weights extend to
plurisubharmonic functions on $Z$.
\end{enumerate}
So $M$ carries a singular Hermitian metric with plurisubharmonic local weights, and $M$ is
pseudo-effective by~\ref{Dem}. \qed

\section{The local form of the period map}
\label{sec:localform}

We give a direct proof by integration along specified paths.  For the
plumbing construction of the period blocks, see Koziarz and Nguyen
\cite[\S\S5--6 and \S7.2]{KoziarzNguyen}.

Throughout this section $x_0\in\partial X$ lies on no resonant divisor, and we use the chart
of~\ref{KK}, the frames and the constants of \Cref{ss:frames}.  So $0<\mu_A<1$ and
$\alpha_A=1-\mu_A\in(0,1)$ for every cluster $A$.  Rationality of $\mu$ is not used in this section.

\subsection{Rings and two facts about integrals}

\begin{lemma}\label{lem:rings}
Let $\mathcal S\subseteq\mathcal S'\subseteq\mathcal C$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathcal A_{\mathcal S}(\mathcal N)$ is a ring containing the holomorphic functions on $\mathcal N$ and the
functions $u_A^{\alpha_A}$, $A\in\mathcal S$.
\item Restriction from $\mathcal N_{\mathcal S}$ to $\mathcal N_{\mathcal S'}\subseteq\mathcal N_{\mathcal S}$ maps
$\mathcal A_{\mathcal S}(\mathcal N)$ into $\mathcal A_{\mathcal S'}(\mathcal N)$.
\item A series $\sum_\nu h_\nu$ with $h_\nu=\Phi_\nu(v,\lambda)$, where the $\Phi_\nu$ are holomorphic on a common
domain and $\sum_\nu\sup|\Phi_\nu|<\infty$ there, defines an element of $\mathcal A_{\mathcal S}(\mathcal N)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Sums and products of holomorphic functions $\Phi(v,\lambda)$ on a common domain are holomorphic, a
uniformly convergent series of holomorphic functions is holomorphic, and in~(b) the function $\Phi$
does not involve the additional variables.  The polydisc in $v$ may be taken of any radius exceeding
$\sup_{\mathcal N}|u_A|^{\alpha_A}$, and in every use below $\Phi$ is defined for all $v$ in such a polydisc.
\end{proof}

\begin{lemma}\label{lem:holdep}
Let $\mathcal M$ be a parameter polydisc and $\gamma(t,\lambda)$, $0\le t\le1$, a fixed piecewise
$C^1$ path or a straight segment between a holomorphic point $p(\lambda)$ and a fixed point $p_0$,
in either orientation.  Suppose that the value $f(t,\lambda)$ of the chosen integrand along this
parametrization is continuous, locally bounded and holomorphic in $\lambda$ for each $t$.
Then $\lambda\mapsto\int_0^1 f(t,\lambda)\partial_t\gamma(t,\lambda)\,dt$ is holomorphic.
The same conclusion holds for a fixed path with such a segment at either or both ends if the
condition on the integrand holds for each piece.
\end{lemma}

\begin{proof}
For a fixed path the velocity is piecewise continuous and independent of $\lambda$.
For the segment $\gamma(t,\lambda)=(1-t)p(\lambda)+tp_0$ it is $p_0-p(\lambda)$, which is
holomorphic in $\lambda$.  Reversing the segment composes the pullback with $t\mapsto 1-t$ and
reverses the velocity.  On each smooth piece the integrand times the velocity is uniformly
bounded over compact parameter sets.  This gives continuity of the integral and permits
Fubini's theorem in Morera's theorem on each parameter line.  Hartogs' theorem then gives
holomorphy.  Summing the integrals gives the assertion for a concatenation.
\end{proof}

\begin{lemma}\label{lem:branch}
Let $J$ be a connected set and $F_1,F_2$ continuous nowhere zero functions on $[0,1]\times J$
whose ratio takes values in a countable subset of $\C^\times$.  Then $F_1/F_2$ is constant.  In
particular two branches, continuous in the path parameter and in the parameters, of a product of
real powers of nonvanishing functions along a path differ by a constant of modulus one.
\end{lemma}

\begin{proof}
The modulus and the argument (locally) of a continuous function with values in a countable set have
connected countable images, hence are constant on the connected set $[0,1]\times J$.  The ratio of two
branches of $\prod_k h_k^{-\beta_k}$ takes values in $\{e^{-2\pi i\sum_kn_k\beta_k}:n_k\in\Z\}$.
\end{proof}

Every choice of branch below changes the integral by a constant factor of modulus one, which does not
affect membership in the rings $\mathcal A_{\mathcal S}$.

\subsection{The annulus expansion}

\begin{lemma}\label{lem:annulus}
Let $\Lambda$ be a polydisc of parameters with a distinguished coordinate $u$, and
$\Lambda_+=\{\lambda\in\Lambda:u\ne0,\ |\arg u|<\pi/2\}$.  Let $b\in(0,1)$, let $\beta_k>0$ $(k\in\mathcal K$, a
finite set$)$ with $\sum_k\beta_k=b$, let $a_k$ be holomorphic on $\Lambda$ with $|a_k|\le R/4$, let $r>0$
with $R|u|\le r/4$ on $\Lambda$, and let $g(s;\lambda)$ be holomorphic on $D(0,2r)\times\Lambda$ with
$|g|\le M$ on $\bar D(0,3r/2)\times\Lambda$.  For real $\phi$, $\Theta$ and an integer $k_0$ let $\gamma_u$ be
the path $s(t)=\varrho(t)e^{i\theta(t)}$, $t\in[0,1]$, with $\varrho(t)=(1-t)R|u|+tr$ and
$\theta(t)=(1-t)(\arg u+\phi)+t(\Theta+2\pi k_0)$, from $uRe^{i\phi}$ to $re^{i\Theta}$.  Let
$F(s;\lambda)=\prod_k(s-ua_k)^{-\beta_k}g(s;\lambda)$, with a branch continuous along $\gamma_u$ and in
$\lambda\in\Lambda_+$.  Then there are constants $c_1,c_2$ and functions $H_1$, $H_2$ holomorphic on all of
$\Lambda$ such that for $\lambda\in\Lambda_+$
\[
\int_{\gamma_u}F\,ds=c_1H_1(\lambda)+c_2\,u^{1-b}H_2(\lambda)\qquad(\text{principal power}).
\]
\end{lemma}

\begin{proof}
\emph{Step 0.}  On $\gamma_u$, $|s|=\varrho(t)\ge R|u|\ge4|ua_k|$, so $|ua_k/s|\le\tfrac14$ and
$s\ne ua_k$.

\emph{Step 1.}  Along $\gamma_u$ write $s^\gamma=\varrho^\gamma e^{i\gamma\theta}$ for real $\gamma$, with the
lifted angle $\theta$.  For each $k$, the given branch of $(s-ua_k)^{-\beta_k}$ and
$s^{-\beta_k}(1-ua_k/s)^{-\beta_k}$, with the principal power of $1-ua_k/s$, are continuous on
$[0,1]\times\Lambda_+$, and their ratio lies in a countable set; by \Cref{lem:branch} they differ by a
constant.  So $\prod_k(s-ua_k)^{-\beta_k}=c\,s^{-b}\prod_k(1-ua_k/s)^{-\beta_k}$ with $|c|=1$.  The binomial
series $(1-x)^{-\beta}=\sum_\nu\frac{(\beta)_\nu}{\nu!}x^\nu$ has positive coefficients and converges for
$|x|<1$.  Multiplying the series and grouping by total degree,
\[
\prod_k(1-ua_k/s)^{-\beta_k}=\sum_{q\ge0}a_q(\lambda)(u/s)^q,\qquad
a_q=\sum_{|\nu|=q}\prod_k\frac{(\beta_k)_{\nu_k}}{\nu_k!}a_k^{\nu_k},
\]
a polynomial in the $a_k$, holomorphic on $\Lambda$.  Since $\sum_{|\nu|=q}\prod_k(\beta_k)_{\nu_k}/\nu_k!$ is
the coefficient of $x^q$ in $(1-x)^{-b}$, namely $(b)_q/q!=\prod_{l=1}^q(l-1+b)/l\le1$, we get
$|a_q|\le(R/4)^q$.  Write $g=\sum_{j\ge0}g_j(\lambda)s^j$ on $|s|<2r$, with
$g_j=(2\pi i)^{-1}\oint_{|s|=3r/2}gs^{-j-1}ds$ holomorphic in $\lambda$ and $|g_j||s|^j\le M(2/3)^j$ for
$|s|\le r$.  So along $\gamma_u$, with $m=j-q$,
$F=c\sum_{q,j\ge0}a_qg_ju^qs^{m-b}$.

\emph{Step 2.}  On $\gamma_u$, $|a_q||u|^q|s|^{-q}\le4^{-q}$ and $|g_j||s|^j\le M(2/3)^j$, so the sum of the
absolute values of the terms is at most $4M|s|^{-b}$, and
$\int_{\gamma_u}|s|^{-b}|ds|\le\int\varrho^{-b}|\varrho'|dt+\int\varrho^{1-b}|\theta'|dt<\infty$.  By dominated
convergence, $\int_{\gamma_u}F\,ds=c\sum_{q,j}a_qg_ju^q\int_{\gamma_u}s^{m-b}ds$.

\emph{Step 3.}  Since $b\notin\Z$, $m+1-b\ne0$, and $s^{m+1-b}/(m+1-b)$ is an antiderivative of
$s^{m-b}$ along the path, so
\[
\int_{\gamma_u}s^{m-b}ds=\frac{r^{m+1-b}e^{i(m+1-b)(\Theta+2\pi k_0)}-(Re^{i\phi})^{m+1-b}u^{m+1-b}}{m+1-b},
\]
where $u^{m+1-b}=u^mu^{1-b}$ is the principal power, $\arg u\in(-\pi/2,\pi/2)$ being the lifted angle at
the start.  This is the only place where $b\notin\Z$ is used: for $b=1$ the term $m=0$ would be a
logarithm.

\emph{Step 4.}  We have $|m+1-b|\ge\eta=\min(b,1-b)>0$.  Put
\[
H_1=\sum_{q,j}a_qg_ju^q\frac{r^{m+1-b}e^{i(m+1-b)(\Theta+2\pi k_0)}}{m+1-b},\qquad
H_2=\sum_{q,j}a_qg_ju^j\frac{(Re^{i\phi})^{m+1-b}}{m+1-b},
\]
using $u^qu^m=u^j$.  Then $\int F\,ds=cH_1-cu^{1-b}H_2$ on $\Lambda_+$.  On all of $\Lambda$ the terms of
$H_1$ are bounded by $Mr^{1-b}\eta^{-1}16^{-q}(2/3)^j$, because $|a_q||u|^qr^{-q}\le(R|u|/4r)^q\le16^{-q}$
and $|g_j|r^j\le M(2/3)^j$; and the terms of $H_2$ are bounded by $MR^{1-b}\eta^{-1}4^{-q}6^{-j}$, because
$|a_q|R^{-q}\le4^{-q}$ and $|g_j|R^j|u|^j\le M(3r/2)^{-j}(r/4)^j=M6^{-j}$.  Each term is holomorphic on
$\Lambda$ (a polynomial in $u$, the $a_k$ and the $g_j$), so $H_1$, $H_2$ are holomorphic on $\Lambda$ by
uniform convergence.
\end{proof}

\subsection{Tame paths}
\label{ss:tame}
All paths below lie in the $\xi$-plane of a frame $P$, where $x=c_P+\rho_P\xi$.  The \emph{zone} of $P$ is
$Z_P=\{\xi:|\xi|\le R_P,\ |\xi-e^P_D|\ge2r_P\text{ for all children }D\text{ of }P\}$, and a \emph{zone arc}
of $P$ is a fixed piecewise $C^1$ path in $Z_P$, independent of $\lambda$.  For a cluster child $D$ of $P$,
put $s=\xi-\xi^{(P)}_D$; the \emph{annulus path} $\mathfrak a(D;\phi,\Theta,k)$ is the path of
\Cref{lem:annulus} in the $s$-plane with $u=u_D$, $R=R_D$, $r=r_P$, from $u_DR_De^{i\phi}$ to
$r_Pe^{i\Theta}$.

\begin{definition}\label{def:tame}
Let $P$ be a frame and $i\in P$ a mark, lying in the child $D$ of $P$.  The following are defined by
induction on $|T(P)|$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A \emph{tame exit} of $i$ from $D$ in $P$ is: if $D=\{i\}$, the segment from $\xi^{(P)}_i$ to
$\xi^{(P)}_i+r_Pe^{i\Theta}$ ($\Theta\in\R$); if $D$ is a cluster, a tame path $\mathfrak t$ of $i$ to the circle
in the frame $D$ (see~(iii)), transported by $\zeta\mapsto\xi=\xi^{(P)}_D+u_D\zeta$, followed by the annulus
path $\mathfrak a(D;\phi,\Theta,k)$, where $R_De^{i\phi}$ is the end point of $\mathfrak t$.  In both cases it ends
at $q_D=\xi^{(P)}_D+r_Pe^{i\Theta}$.
\item The \emph{connector} is the segment from $q_D$ to $e^P_D+2r_Pe^{i\Theta}$.
\item For $P$ a cluster, a \emph{tame path of $i$ to the circle} in the frame $P$ is a tame exit of $i$
from $D$ in $P$, followed by the connector and a zone arc of $P$ ending on the circle $|\xi|=R_P$.
\item For marks $i\in D$, $i'\in D'$ in distinct children of $P$, a \emph{tame arc at $P$} from $i$ to
$i'$ is a tame exit of $i$ from $D$, the connector to $e^P_D+2r_Pe^{i\Theta}$, a zone arc of $P$ from there
to $e^P_{D'}+2r_Pe^{i\Theta'}$, the reverse of the connector of $i'$ and the reverse of a tame exit of $i'$
from $D'$.
\end{enumerate}
\end{definition}

For $\lambda\in\mathcal N_{T(P)}$ these paths avoid the marks, except at their end points:
\begin{itemize}
\item an exit segment from a singleton child $\{i\}$ lies in $\bar D(\xi^{(P)}_i,r_P)\subseteq D(e^P_D,5r_P/4)$,
while the marks of the other children lie in $D(e^P_{D'},r_P/2)$, and $|e^P_D-e^P_{D'}|>8r_P$;
\item on an annulus path $|s|\ge R_D|u_D|>4|u_D\xi^{(D)}_k|$ for $k\in D$, by~\ref{N2}, and $|s|\le r_P$;
\item a connector lies in $\{3r_P/4\le|\xi-e^P_D|\le2r_P\}$, while the marks of $D$ lie within $r_P/2$ of
$e^P_D$, by~\eqref{eq:21};
\item a zone arc stays at distance at least $2r_P$ from every $e^P_{D'}$;
\item a transported path of the frame $D$ avoids the marks of $D$ by induction, and lies in
$D(\xi^{(P)}_D,R_D|u_D|)$, far from the other marks.
\end{itemize}
Every bound is uniform on $\Lambda_1$.  The paths depend on $\lambda$ through their end points and, for
annulus and transported pieces, through $u_D$.

\subsection{The induction}
For a frame $P$ let $J_P(\xi;\lambda)=\prod_{k\in P}(\xi-\xi^{(P)}_k(\lambda))^{-\mu_k}$.  A \emph{weight on $P$}
is a function $G(\xi;\lambda)$ holomorphic on $D(0,2R_P)\times\Lambda_1$; it may depend on all the
parameters.  For a path $\tau$ of \Cref{def:tame} in the frame $P$ put
$\mathcal I(\tau;G)(\lambda)=\int_{\tau(\lambda)}J_PG\,d\xi$ for $\lambda\in\mathcal N_{T(P)}$, with a branch continuous along
the path and in $\lambda$.

\begin{proposition}\label{prop:induction}
Let $P$ be a frame, $D$ a child of $P$, $i\in D$ and $G$ a weight on $P$.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item[\textup{(X)}] For every tame exit $\tau_x$ of $i$ from $D$ in $P$, $\mathcal I(\tau_x;G)\in\mathcal A_{T(P)}(\mathcal N)$.
\item[\textup{(E)}] If $P$ is a cluster, then for every tame path $\tau$ of $i$ to the circle in the frame $P$,
$\mathcal I(\tau;G)\in\mathcal A_{T(P)}(\mathcal N)$.
\end{enumerate}
\end{proposition}

\begin{proof}
By induction on $n(P)=|T(P)|$; the proof of~(X) for a cluster child $D$ uses~(E) for the frame $D$,
which has $n(D)<n(P)$ since $D\in T(P)\smallsetminus T(D)$.

\emph{The local weight.}  Let $D$ be a child of $P$, $\xi_D=\xi^{(P)}_D(\lambda)$, and for $|s|<2r_P$
\[
\tilde G(s;\lambda)=G(\xi_D+s;\lambda)\prod_{k\in P\smallsetminus D}(\xi_D+s-\xi^{(P)}_k)^{-\mu_k}.
\]
For $k$ in a child $D'\ne D$, by~\ref{N1}, \eqref{eq:21} and $8r_P<|e^P_D-e^P_{D'}|$,
$|\xi_D+s-\xi^{(P)}_k|>8r_P-r_P/4-2r_P-r_P/2>0$, and $>5r_P$ if $|s|\le3r_P/2$; and
$|\xi_D+s|<R_P/8+r_P/4+2r_P<2R_P$.  So $\tilde G$ is holomorphic on $D(0,2r_P)\times\Lambda_1$, a simply
connected set on which the factors do not vanish, and bounded by some $M$ on
$\bar D(0,3r_P/2)\times\Lambda'$.  Along each exit piece away from the marked endpoint, for $|\xi-\xi_D|<2r_P$ we have
\[
J_PG=\prod_{k\in D}(\xi-\xi^{(P)}_k)^{-\mu_k}\tilde G(\xi-\xi_D;\lambda)
\]
up to a constant of modulus one by \Cref{lem:branch}, applied to the products of powers before multiplying
by $G$.  For $k\in D$, $\xi-\xi^{(P)}_k=s-u_D\xi^{(D)}_k$ by
\Cref{lem:facts}(a) when $D$ is a cluster, while $s=\xi-\xi^{(P)}_i$ when $D=\{i\}$.

\emph{(X) for a singleton child $D=\{i\}$.}  The exit is $s=\tau e^{i\Theta}$, $0\le\tau\le r_P$; it avoids
the other marks by \Cref{ss:tame}.  The integrand is $s^{-\mu_i}\tilde G(s;\lambda)$ up to a constant.  With
$\tilde G=\sum_jg_j(\lambda)s^j$, $g_j$ holomorphic on $\Lambda_1$ and $|g_j|r_P^j\le M(2/3)^j$, termwise
integration is justified by
$\sum_jM(2/3)^jr_P^{-j}\int_0^{r_P}\tau^{j-\mu_i}d\tau\le3Mr_P^{1-\mu_i}/(1-\mu_i)$, and
\[
\mathcal I(\tau_x;G)=c\sum_jg_j(\lambda)e^{i\Theta(j+1-\mu_i)}\frac{r_P^{j+1-\mu_i}}{j+1-\mu_i},\qquad|c|=1,
\]
a series converging uniformly on $\Lambda'$, hence a holomorphic function on $\mathcal N$, which lies in
$\mathcal A_{T(P)}(\mathcal N)$ by \Cref{lem:rings}.

\emph{(X) for a cluster child $D$.}  The exit is the transported tame path $\mathfrak t$ of the frame $D$
followed by $\mathfrak a=\mathfrak a(D;\phi,\Theta,k_0)$.  On the transported path $s=u_D\zeta'$, $ds=u_Dd\zeta'$
and $s-u_D\xi^{(D)}_k=u_D(\zeta'-\xi^{(D)}_k)$ for $k\in D$, so by \Cref{lem:branch}
$\prod_{k\in D}(s-u_D\xi^{(D)}_k)^{-\mu_k}=c\,u_D^{-\mu_D}J_D(\zeta';\lambda)$ with the principal power of
$u_D$, defined on $\mathcal N_{T(P)}$ as $D\in T(P)$.  Hence the inner part is
$c\,u_D^{1-\mu_D}\mathcal I(\mathfrak t;G')$ with $G'(\zeta';\lambda)=\tilde G(u_D\zeta';\lambda)$.  The function $G'$ is a
weight on $D$: for $|\zeta'|<2R_D$, $|u_D\zeta'|<2R_D|u_D|<r_P/2$ by~\ref{N3}, on all of $\Lambda_1$.  By~(E)
for the frame $D$, $\mathcal I(\mathfrak t;G')\in\mathcal A_{T(D)}(\mathcal N)\subseteq\mathcal A_{T(P)}(\mathcal N)$, and $u_D^{\alpha_D}$
lies in $\mathcal A_{T(P)}(\mathcal N)$, so the inner part does.  The outer part is
$\int_{\mathfrak a}\prod_{k\in D}(s-u_D\xi^{(D)}_k)^{-\mu_k}\tilde G(s;\lambda)\,ds$.  Apply \Cref{lem:annulus}
with $\Lambda=\mathcal N$, $u=u_D$, $\mathcal K=D$, $\beta_k=\mu_k$, $b=\mu_D\in(0,1)$, $a_k=\xi^{(D)}_k$ (with
$|a_k|<R_D/4$ by~\ref{N2}, whether or not $k$ lies in a cluster contained in $D$), $R=R_D$, $r=r_P$ (with
$R_D|u_D|\le r_P/4$ by~\ref{N3}) and $g=\tilde G$.  Each factor $s-u_D\xi_k^{(D)}$ is nonzero on
$[0,1]\times\Lambda_+$ by Step~0 of \Cref{lem:annulus}.  This product domain is simply connected, so choose
continuous logarithms there.  On $[0,1]\times\mathcal N_{T(P)}$, match the resulting product of powers to the
prescribed branch by \Cref{lem:branch} before multiplying by $\tilde G$.
The lemma gives $c_1H_1+c_2u_D^{\alpha_D}H_2$ with $H_1,H_2$ holomorphic on $\mathcal N$, an
element of $\mathcal A_{T(P)}(\mathcal N)$.  So $\mathcal I(\tau_x;G)\in\mathcal A_{T(P)}(\mathcal N)$.

\emph{(E).}  $\mathcal I(\tau;G)=\mathcal I(\tau_x;G)+\mathcal Z$, where $\mathcal Z$ is the integral over the connector and the
zone arc.  These lie in
$\Omega=\{\xi:|\xi|<2R_P,\ |\xi-e^P_{D'}|>r_P/2\text{ for all children }D'\}$, where by~\eqref{eq:21}
each factor $\xi-\xi^{(P)}_k(\lambda)$ is nonzero for all $\lambda\in\Lambda_1$.  Parametrize the connector
affinely from the holomorphic point $q_D(\lambda)=\xi^{(P)}_D(\lambda)+r_Pe^{i\Theta}$ to its fixed end
point and use a fixed parametrization of the zone arc.  On either piece $\gamma(t,\lambda)$ each
pulled-back factor is continuous and nowhere zero on the contractible set $[0,1]\times\mathcal N$.
Choose a continuous logarithm there.  Near each path point the factor has a holomorphic logarithm
in $(\xi,\lambda)$, whose pullback agrees locally with the chosen logarithm up to a constant
multiple of $2\pi i$.  Thus the powers from these logarithms and the weight $G$, evaluated along
the piece, are continuous and holomorphic in $\lambda$ for each $t$.  On
$[0,1]\times\mathcal N_{T(P)}$ the product of powers agrees with the prescribed branch up to a
constant by \Cref{lem:branch}, applied before multiplying by $G$.  Choose the constant to match
the branch on each piece.  By \Cref{lem:holdep}, $\mathcal Z$ so obtained is holomorphic on
$\mathcal N$ and lies in $\mathcal A_{T(P)}(\mathcal N)$.  By~(X),
$\mathcal I(\tau_x;G)\in\mathcal A_{T(P)}(\mathcal N)$.

If $n(P)=0$, all children of $P$ are singletons, and the proof above uses no induction hypothesis.
\end{proof}

\needspace{6\baselineskip}
\subsection{Periods along tame arcs}

\begin{proposition}\label{prop:tameperiod}
Let $P$ be a frame and $a$ a tame arc at $P$ from a mark $i$ to a mark $i'$.  With a branch of $\omega_z$
along $a$ continuous in $\lambda\in\mathcal N_{\mathcal C}$,
\[
\int_a\omega_z=\Bigl(\prod_{A\in\mathcal C,\ A\supseteq P}u_A^{\alpha_A}\Bigr)\Phi_a,\qquad\Phi_a\in\mathcal A_{T(P)}(\mathcal N),
\]
the product being empty for $P=A_0$.  In particular $\int_a\omega_z\in\mathcal A_{\mathcal C}(\mathcal N)$.
\end{proposition}

\begin{proof}
Let $i\in D$ and $i'\in D'$ for children $D\ne D'$ of $P$, and write
$a=\tau_x(i)\cdot\kappa_D\cdot\zeta_a\cdot\kappa_{D'}^{-1}\cdot\tau_x(i')^{-1}$ as in \Cref{def:tame}(iv), with tame
exits $\tau_x$, connectors $\kappa$ and a zone arc $\zeta_a$.  The arc lies in $|\xi|\le R_P$, so
\Cref{lem:facts}(c) applies there: on $\mathcal N\smallsetminus\partial X$,
$\omega_z=\kappa\,\pi_P\,U_P\,J_P\,d\xi$ with
$\pi_P=\rho_P^{1-\mu_P}\prod_{Q\supsetneq P}\rho_Q^{-\mu(Q\smallsetminus Q^-)}$, and $U_P$ is a weight on $P$
by~\ref{N4}.  By \Cref{lem:facts}(d), $\pi_P=\prod_{A\supseteq P}u_A^{\alpha_A}$ up to a constant of modulus
one.  Put $X=\mathcal I(\tau_x(i);U_P)$, $X'=\mathcal I(\tau_x(i');U_P)$ and
$\mathcal Z=\int_{\kappa_D\cdot\zeta_a\cdot\kappa_{D'}^{-1}}J_PU_P\,d\xi$, with the branches taken as the restrictions
of the branch along $a$.  Then $\int_a\omega_z=\kappa'\pi_P(X+\mathcal Z-X')$ with $|\kappa'|=1$.  By
\Cref{prop:induction}(X), $X,X'\in\mathcal A_{T(P)}(\mathcal N)$ after matching the branches on the exits.
Indeed, the exit factors are nonzero away from the marked end on the product of the path interval
with that end removed and $\mathcal N_{T(P)}$.  This product is simply connected, so continuous
logarithms exist there.  On restriction to $\mathcal N_{\mathcal C}$ use \Cref{lem:branch} to match the
powers with the branches along $a$ by constant factors.  This preserves membership in the ring.

The connectors and the zone arc lie in the set $\Omega$ of the proof of \Cref{prop:induction}(E).
The first connector starts at $q_D(\lambda)$, the zone arc is fixed, and the reversed second
connector ends at $q_{D'}(\lambda)$.  The same logarithm construction on $[0,1]\times\mathcal N$
applies to each piece with $U_P$ as the weight.  Restrict to $\mathcal N_{\mathcal C}$ and apply
\Cref{lem:branch} to match the product of powers with the branch along $a$ on each piece.
The pulled-back integrands therefore satisfy \Cref{lem:holdep}, including for the reversed
connector, and $\mathcal Z$ extends holomorphically to $\mathcal N$.  So
$\Phi_a=\kappa'(X+\mathcal Z-X')\in\mathcal A_{T(P)}(\mathcal N)$.  For $P=A_0$ the prefactor is $1$ and
$T(A_0)=\mathcal C$.  The last assertion follows since each $u_A^{\alpha_A}$ lies in $\mathcal A_{\mathcal C}(\mathcal N)$ and
$\mathcal A_{T(P)}(\mathcal N)\subseteq\mathcal A_{\mathcal C}(\mathcal N)$ (\Cref{lem:rings}).
\end{proof}

\subsection{A simple arc through all the marks}
Fix $\lambda_{\mathrm{ref}}\in\mathcal N_{\mathcal C}$; all marks are distinct there.  For a frame $P$ with children
$D_1,\dots,D_m$ ordered as in \Cref{ss:frames}, write $e_a=e^P_{D_a}$, $\xi_a=\xi^{(P)}_{D_a}(\lambda_{\mathrm{ref}})$,
$\omega=\omega_P$, $h(x)=\operatorname{Re}(x\bar\omega)$, $r=r_P$, $R=R_P$, and $h_a=h(e_a)$.  A
\emph{through-arc} of $P$ is a simple arc $T_P$ in $\{|\xi|\le R\}$ whose two end points $p^{\mathrm{in}}\ne p^{\mathrm{out}}$
lie on $|\xi|=R$ and whose interior lies in the open disc, passing once through each point
$\xi^{(P)}_k(\lambda_{\mathrm{ref}})$, $k\in P$, in an order in which the marks of each child are consecutive and the
children occur in the order $D_1,\dots,D_m$.

\begin{lemma}\label{lem:through}
Every frame $P$ has a through-arc of the form
$T_P=\ell^{\mathrm{in}}\cdot T''_1\cdot E_1\cdot T''_2\cdots E_{m-1}\cdot T''_m\cdot\ell^{\mathrm{out}}$, where, with
$c^{\mathrm{in}}_a=e_a-2r\omega$ and $c^{\mathrm{out}}_a=e_a+2r\omega$:
\begin{itemize}
\item $\ell^{\mathrm{in}}$ is the segment to $c^{\mathrm{in}}_1$ from the point $p^{\mathrm{in}}$ where the ray
$e_1-t\omega$ $(t\ge0)$ meets $|\xi|=R$, and $\ell^{\mathrm{out}}$ the segment from $c^{\mathrm{out}}_m$ to the point
$p^{\mathrm{out}}$ where the ray $e_m+t\omega$ meets $|\xi|=R$;
\item $E_a$ is the segment from $c^{\mathrm{out}}_a$ to $c^{\mathrm{in}}_{a+1}$;
\item $T''_a$ is the segment from $c^{\mathrm{in}}_a$ to $q^{\mathrm{in}}_a=\xi_a-r\omega$, followed by a simple arc
$T'_a$ in $\bar D(\xi_a,r)$ from $q^{\mathrm{in}}_a$ to $q^{\mathrm{out}}_a=\xi_a+r\omega$ meeting the circle
$|\xi-\xi_a|=r$ only at its end points and passing through the marks of $D_a$ and no others, followed by the
segment from $q^{\mathrm{out}}_a$ to $c^{\mathrm{out}}_a$;
\item if $D_a=\{k\}$, $T'_a$ is the broken segment $q^{\mathrm{in}}_a\to\xi^{(P)}_k(\lambda_{\mathrm{ref}})\to q^{\mathrm{out}}_a$; if
$D_a$ is a cluster, with $u=u_{D_a}(\lambda_{\mathrm{ref}})$, then $T'_a$ is the reverse of the annulus path
$\mathfrak a(D_a;\phi^{\mathrm{in}},\pi+\theta_\omega,0)$, followed by the through-arc $T_{D_a}$ of $D_a$ transported by
$\zeta\mapsto\xi_a+u\zeta$, followed by $\mathfrak a(D_a;\phi^{\mathrm{out}},\theta_\omega,0)$.  Here $\theta_\omega=\arg\omega$,
$R_{D_a}e^{i\phi^{\mathrm{in}}}$ and $R_{D_a}e^{i\phi^{\mathrm{out}}}$ are the end points of $T_{D_a}$, and the real
representatives are chosen with $0<\phi^{\mathrm{in}}-\phi^{\mathrm{out}}<2\pi$.
\end{itemize}
\end{lemma}

\begin{proof}
By induction on $n(P)$.  By~\ref{R3}, $h_{a+1}-h_a>12r$.  Consider the closed slabs
$S^{\mathrm{in}}=\{h\le h_1-2r\}$, $S_a=\{h_a-2r\le h\le h_a+2r\}$, $S_{E_a}=\{h_a+2r\le h\le h_{a+1}-2r\}$ and
$S^{\mathrm{out}}=\{h\ge h_m+2r\}$.  Consecutive slabs meet along a line and others are disjoint.  We show that the
pieces $\ell^{\mathrm{in}}$, $T''_a$, $E_a$, $\ell^{\mathrm{out}}$ lie in $S^{\mathrm{in}}$, $S_a$, $S_{E_a}$, $S^{\mathrm{out}}$ and meet the
common lines only at the junction points $c^{\mathrm{in}}_a$, $c^{\mathrm{out}}_a$, and that each piece is simple; then $T_P$
is simple.

\emph{$\ell^{\mathrm{in}}$, $\ell^{\mathrm{out}}$.}  They lie on the rays $e_1-t\omega$, $e_m+t\omega$ with $t\ge2r$, hence in
$S^{\mathrm{in}}$, $S^{\mathrm{out}}$; since $|e_1|,|e_m|<R/8$, each ray leaves the disc exactly once, and
$h(p^{\mathrm{in}})<h_1<h_m<h(p^{\mathrm{out}})$.

\emph{$E_a$.}  It is a segment in $S_{E_a}$.  Its points are within $2r$ of the segment $[e_a,e_{a+1}]$, so for
$c\notin\{a,a+1\}$ their distance to $e_c$ exceeds $12r-2r>2r$ by~\ref{R3}.  Along $E_a$ the function $h$
increases from $h_a+2r$ to $h_{a+1}-2r$, so $E_a$ meets $\bar D(e_a,2r)$ only at its start and
$\bar D(e_{a+1},2r)$ only at its end.  In particular $E_a$ is a zone arc of $P$.

\emph{Connectors.}  Let $p(t)=(1-t)(\xi_a-r\omega)+t(e_a-2r\omega)$ and $\delta=\xi_a-e_a$, $|\delta|<r/4$
by~\ref{N1}.  Then $p(t)-e_a=(1-t)\delta-(1+t)r\omega$, so $3r/4\le|p(t)-e_a|\le2r$ with equality on the right only
at $t=1$, and $h(p(t))-h_a\le-(1+t)r+(1-t)r/4\le-3r/4$.  The out-connector is the mirror image, in
$\{h\ge h_a+3r/4\}$, so the two are disjoint.  Also $p(t)-\xi_a=-(1+t)r\omega-t\delta$ has modulus
$\ge(1+t)r-tr/4>r$ for $t>0$, so the connectors leave $\bar D(\xi_a,r)$ at once.

\emph{$T'_a$.}  For a singleton $D_a=\{k\}$, the two segments from $\xi_k$ to $\xi_k\mp r\omega$ point in opposite
directions, so their union is a simple arc in $\bar D(\xi_k,r)$ through the one mark $k$.  For a cluster
$D=D_a$, with $\varrho(t)=(1-t)R_D|u|+tr$, a common point of the two spirals has the same modulus, hence
the same $t$, and then the difference of their angles is
$(1-t)(\phi^{\mathrm{in}}-\phi^{\mathrm{out}})+t\pi\in(0,2\pi)$, never a multiple of $2\pi$; the end points at $t=0$ and $t=1$
are distinct.  Each spiral meets $|s|=R_D|u|$ only at $t=0$ and $|s|=r$ only at $t=1$, since $\varrho$ is
increasing.  The transported $T_D$ lies in $|s|\le R_D|u|$ and meets $|s|=R_D|u|$ only at its end points, which
are the start points of the spirals, by the induction hypothesis.  Since $R_D|u|<r/4$ by~\ref{N3}, $T'_a$ is a
simple arc in $\bar D(\xi_a,r)$, meeting $|\xi-\xi_a|=r$ only at its end points, through exactly the marks of
$D$, in the order given by $T_D$.

\emph{Assembly.}  $T''_a\subseteq\bar D(e_a,2r)$, since $\bar D(\xi_a,r)\subseteq\bar D(e_a,5r/4)$, and it meets
$|\xi-e_a|=2r$ only at $c^{\mathrm{in}}_a$, $c^{\mathrm{out}}_a$; so $T''_a\subseteq S_a$.  The pieces fit together at the
junction points, and the marks occur child by child in the order $D_1,\dots,D_m$, each child in the order given
by its own arc.
\end{proof}

\begin{proposition}\label{prop:consecutive}
Let $\Gamma=T_{A_0}$, and let $k\prec k'$ be consecutive marks along $\Gamma$.  The segment of $\Gamma$ from $k$
to $k'$ is a tame arc at the smallest frame $P$ containing $k$ and $k'$, with all winding indices zero.
\end{proposition}

\begin{proof}
The marks of each child are consecutive along $\Gamma$ and the children of $P$ occur in order, so $k$ is the
last mark of a child $D_a$ of $P$ and $k'$ the first mark of $D_{a+1}$, and the segment is
(the part of $T''_a$ after $k$)$\cdot E_a\cdot$(the part of $T''_{a+1}$ before $k'$).  Since $E_a$ is a zone arc of
$P$, it suffices to show, by induction on $n(P)$: \emph{for a frame $P$, a child $D_a$ and its last mark $k$, the
part of $T''_a$ after $k$ is a tame exit of $k$ from $D_a$ in $P$ with $\Theta=\theta_\omega$, followed by the
connector}; the statement for the first mark, with $\Theta=\pi+\theta_\omega$ and reversed paths, is symmetric.
If $D_a=\{k\}$, the part of $T'_a$ after $k$ is the segment from $\xi_k$ to $\xi_k+r\omega$, the tame exit with
$\Theta=\theta_\omega$, and the out-connector follows.  If $D_a=D$ is a cluster, the part of $T'_a$ after $k$ is the
transported part of $T_D$ after $k$, followed by $\mathfrak a(D;\phi^{\mathrm{out}},\theta_\omega,0)$.  In
$T_D=\ell^{\mathrm{in}}_D\cdots T''_{D;m'}\cdot\ell^{\mathrm{out}}_D$, the mark $k$ is the last mark of the last child $D'$ of
$D$, so the part of $T_D$ after $k$ is the part of $T''_{D;m'}$ after $k$, which by induction is a tame exit of $k$
from $D'$ in $D$ followed by the connector, followed by $\ell^{\mathrm{out}}_D$.  The segment $\ell^{\mathrm{out}}_D$ runs from
$c^{\mathrm{out}}_{m'}=e^D_{D'}+2r_D\omega_D$ to $p^{\mathrm{out}}_D$ on $|\zeta|=R_D$ and lies in
$\{h_D\ge h_D(e_{m'})+2r_D\}$, so it meets no open disc $D(e^D_{D''},2r_D)$: it is a zone arc of $D$.  So the part
of $T_D$ after $k$ is a tame path of $k$ to the circle in the frame $D$, ending at $R_De^{i\phi^{\mathrm{out}}}$; followed by
$\mathfrak a(D;\phi^{\mathrm{out}},\theta_\omega,0)$ it is a tame exit of $k$ from $D$ in $P$, and the out-connector of
$T''_a$ is the connector of \Cref{def:tame}.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:localform}}{the theorem on the local form}}
By \Cref{prop:consecutive}, the $N-1$ arcs $a_1,\dots,a_{N-1}$ between consecutive marks of the simple arc
$\Gamma$ through all the marks at $\lambda_{\mathrm{ref}}$ are tame arcs.  By~\ref{DM1} they span the twisted
homology at $\lambda_{\mathrm{ref}}$; choose $N-2$ of them forming a basis.  The data of \Cref{def:tame} defining
each $a_s$ (the directions $\Theta$, the winding indices, the angles $\phi$ and the zone arcs) do not depend on
$\lambda$, so they define tame arcs $a_s(\lambda)$ for every $\lambda\in\mathcal N_{\mathcal C}$, depending continuously on
$\lambda$ and avoiding the marks (\Cref{ss:tame}).  By~\ref{DM1} their classes are the horizontal continuations of
the classes at $\lambda_{\mathrm{ref}}$, so they form a basis at every point of the connected set $\mathcal N_{\mathcal C}$,
and the period of $\omega_z$ along $a_s(\lambda)$, with the branch continuous in $\lambda$, is the analytic
continuation of the period at $\lambda_{\mathrm{ref}}$.  By \Cref{prop:tameperiod} each of these periods lies in
$\mathcal A_{\mathcal C}(\mathcal N)$, so $P\in\mathcal A_{\mathcal C}(\mathcal N)^{N-2}$.  Another basis changes $P$ by a constant
invertible matrix.

Finally, if each $u_A$ is replaced by $e^{i\theta_A}u_A$, then $\rho_P$ is multiplied by
$e^{i\Theta_P}$ with $\Theta_P=\sum_{A\supseteq P}\theta_A$, and with $\xi^{(P)}_i$ replaced by
$e^{-i\Theta_P}\xi^{(P)}_i$ and $c_P$ unchanged the new chart again satisfies~\ref{KK}.  The constants $R_P$ and
$r_P$ may be kept, and $\omega_P$ is rotated by $e^{-i\Theta_P}$; all the conditions of \Cref{ss:frames} are
preserved.  So the argument applies to the rotated chart. \qed

\section{Proof of Theorem C}
\label{sec:transfer}

\subsection{Sorted models}
\label{ss:sorted}
Let $V\subseteq X_N\otimes\Qbar$ be an irreducible closed subvariety of dimension $s\ge1$ meeting $U$, and let
$k_V$ be a number field over which $V$ is defined; $V$ is then a geometrically irreducible $k_V$-variety.
Choose a resolution $Z_0\to V$ over $k_V$ with $Z_0$ smooth projective and the reduced inverse image
$B_0$ of $\partial X$ a divisor with simple normal crossings
(this exists by Hironaka's theorem~\cite{Hironaka}: resolve $V$ by a projective
birational morphism from a smooth variety~\cite[Theorem~27, p.~19]{KollarSeattle},
then principalize the ideal sheaf of the inverse image of $V\cap\partial X$, which
is nonzero since $V$ meets $U$, by smooth blow-ups~\cite[Theorem~26, p.~19]{KollarSeattle};
both theorems hold over any field of characteristic zero), and enlarge $k_V$ so that every component of
$B_0$ and every stratum (connected component of an intersection of components) is geometrically
irreducible.  The pullback of $D_A$ to $Z_0$ is a Cartier divisor supported on $B_0$, since $V$ meets $U$,
so near a point of $B_0$ its local equation is a unit times $\prod_F z_F^{m_{F,A}}$ in local equations
$z_F$ of the components $F$ through the point.

For a stratum $\sigma$ with components $F_1,\dots,F_c$ through it, let $C_\sigma=\R^c_{\ge0}$ with basis
$e_1,\dots,e_c$ indexed by these components; the cones $C_\sigma$ glue along faces to the cone complex of
the toroidal embedding $(Z_0,B_0)$, which has no self-intersection.  For each stable partition the function
$\phi_A=\alpha_A\sum_lm_{F_l,A}e_l^*$ is linear on each cone, compatibly with faces, and has rational
coefficients.  Here a boundary stratum is a connected component of an
intersection of one or more boundary components.  The zero cone needs
no comparison.  We use toroidal blow-ups in the sense
of~\cite[\S1]{KollarToroidal} and give the subdivision explicitly.

Fix a common positive denominator $Q$ for the angles.  Treat all
unordered pairs $A,A'$ in succession.  For the pair under consideration
write $E_A,E_{A'}$ for the current total pullbacks of $D_A,D_{A'}$.
On each current boundary component $F$ put the integer
\[
 b_F=Q(\alpha_A m_{F,A}-\alpha_{A'}m_{F,A'}).
\]
It suffices to separate components with strictly opposite signs.
Indeed, when no such components meet, all differences on a cone have
one weak sign.  Equivalently, one local monomial divides the other in
\[
 \cO(-Q\alpha_A E_A)+\cO(-Q\alpha_{A'} E_{A'}),
\]
so this two-generator ideal is locally principal.

Among meeting pairs $F,G$ with $b_F=a>0$ and $b_G=-b<0$ choose one
maximizing $M=a+b$.  If there is none, go to the next comparison.
Blow up the entire smooth intersection $F\cap G$, including all its
disjoint connected components, and take the reduced total boundary.
In local coordinates $x,y$ for $F,G$, the two charts have coordinates
$x,y/x$ and $x/y,y$, with the remaining coordinates unchanged.
Thus the boundary stays simple normal crossings and the strict
transforms of $F,G$ are disjoint.  This projective blow-up subdivides
each affected cone by the ray through the sum of the two generators,
replacing one or the other by their sum in each new basis, hence
preserving unimodularity.  No third component contains a component of
the centre.  Each exceptional component therefore has multiplicities
$m_{F,A}+m_{G,A}$ for each $A$, and label $a-b$ for this comparison.
Strict transforms keep their labels.

If $a>b$, an exceptional component meeting a strict transform of
label $-c<0$ gives a new sum $(a-b)+c<a+c\le M$, since the old
component of label $-c$ met $F$.  If $b>a$, a new opposite pair
with an old positive label $c$ gives $(b-a)+c<b+c\le M$ by
intersection with $G$.  If $a=b$ the new label is zero.
Distinct exceptional components are disjoint, and strict transforms
can meet only if their originals met.  Hence the pair consisting of
$M$ and the number of meeting opposite pairs attaining $M$ decreases
lexicographically whenever opposite pairs remain.  We count pairs of
components once, even for disconnected intersections.  This proves
termination in nonnegative integers.  For every comparison already
treated, the two old labels on a centre have the same weak sign on
each incident cone, so their sum preserves that order throughout the
subdivision.  There are only finitely many comparisons.

All centres are defined over $k_V$.  Indeed the initial strata are
geometrically irreducible over this field.  In the two charts above,
intersections of strict transforms involving at most one of $F,G$
are the strict transforms of the old intersections, obtained by
blowing up their induced centres (possibly empty or Cartier).
Inside the exceptional divisor the other boundary components pull
back from the centre, and the transforms of $F,G$ cut disjoint
sections of its $\PP^1$-bundle.  Thus the new strata are, component
by component, birational transforms of old strata, projective line
bundles over old strata or sections thereof.  This preserves the
stated field and geometric irreducibility property at each step.
The corresponding toroidal modification $Z\to Z_0$ is projective, an isomorphism over $Z_0\smallsetminus B_0$,
defined over $k_V$, and depends only on $\mu$ and $V$; $Z$ is smooth, the reduced inverse image $B$ of
$\partial X$ has simple normal crossings, and the components of $B$ correspond to the rays of the
subdivision.  If $\varrho$ is the primitive integral vector of a ray, in a cone $C_\sigma$, and $F_\varrho$ the
corresponding component, then $m_{F_\varrho,A}=\sum_lm_{F_l,A}\varrho_l$, because the pullback of the local
monomial equation of $D_A$ vanishes to this order along $F_\varrho$; so $\alpha_Am_{F_\varrho,A}=\phi_A(\varrho)$.
Projectivity is needed for~\ref{Dem} and for the height machine.  We call $Z$ the \emph{sorted model}
of $V$.  It has the following property:
\begin{enumerate}[label=\textup{(S)},leftmargin=*]
\item\label{S} for every stratum of $(Z,B)$, with components $F_1,\dots,F_c$ through it, and every two
stable partitions $A$, $A'$, either $\alpha_Am_{F_l,A}\le\alpha_{A'}m_{F_l,A'}$ for all $l$, or
$\alpha_Am_{F_l,A}\ge\alpha_{A'}m_{F_l,A'}$ for all $l$.
\end{enumerate}
Indeed, each comparison has one weak sign on every final cone, hence
on all its rays.  For the minimum below, a partition absent from the
stratum has all its multiplicities there zero and is omitted.  A
partition present with angle zero is included, even though its
linear form also vanishes.  Here and in \Cref{ss:transfer}, $Z$
denotes the sorted model, to which we apply \Cref{thm:gain}.

\begin{lemma}\label{lem:sorting}
Let $Z$ be a sorted model, $F_1,\dots,F_c$ the components through a stratum, and $n_1,\dots,n_c\ge1$
integers.  Put $a_A=\sum_lm_{F_l,A}n_l$.  Then
\[
\sum_ln_l\,\delta_{F_l}\ \ge\ \min\Bigl(1,\ \min_{A:\,a_A>0}\alpha_Aa_A\Bigr).
\]
\end{lemma}

\begin{proof}
Let $\mathcal P=\{A:a_A>0\}$, nonempty since each $F_l$ is a component of the inverse image of $\partial X$.
If some $A\in\mathcal P$ has $\alpha_A=0$, the right side is $0$ and the left side is nonnegative.  Otherwise
let $A^*\in\mathcal P$ minimize $\alpha_Aa_A=\sum_ln_l\phi_A(e_l)$ over $\mathcal P$, where
$\phi_A(e_l)=\alpha_Am_{F_l,A}$.  For $A\in\mathcal P$, by~\ref{S} either $\phi_{A^*}(e_l)\le\phi_A(e_l)$ for all
$l$, or $\phi_{A^*}(e_l)\ge\phi_A(e_l)$ for all $l$; in the second case
$\alpha_{A^*}a_{A^*}\ge\alpha_Aa_A$, so equality holds by minimality, and since all $n_l>0$ the termwise
inequalities are equalities.  In both cases $\phi_{A^*}(e_l)\le\phi_A(e_l)$ for all $l$ and all $A\in\mathcal P$.
Now fix $l$.  If $m_{F_l,A^*}>0$, every $A$ with $m_{F_l,A}>0$ lies in $\mathcal P$, because
$a_A\ge m_{F_l,A}n_l>0$, so
$\delta_{F_l}=\min(1,\min_{m_{F_l,A}>0}\phi_A(e_l))\ge\min(1,\phi_{A^*}(e_l))$.  If $m_{F_l,A^*}=0$, then
$\delta_{F_l}\ge0=\min(1,\phi_{A^*}(e_l))$.  Hence $\sum_ln_l\delta_{F_l}\ge\sum_ln_l\min(1,\phi_{A^*}(e_l))$.  If some
$\phi_{A^*}(e_l)\ge1$, this is at least $n_l\ge1$.  Otherwise it equals
$\sum_ln_l\phi_{A^*}(e_l)=\alpha_{A^*}a_{A^*}=\min_{A\in\mathcal P}\alpha_Aa_A$.  This is where the integrality
$n_l\ge1$ is used.
\end{proof}

\subsection{Change of field}

\begin{lemma}\label{lem:changefield}
Let $K$ be a number field, $K'=Kk_V$ and $P\in M_{0,N}(K)$.  Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $d(K')\le d(K)+d(k_V)\le d(K)+\log|\Disc k_V|$;
\item $J_{\mu,K'}(P)\le J_{\mu,K}(P)+\sum_{p\in S}\log p$, where $S$ is the finite set of rational primes
ramified in $k_V$ together with $S_0$, and the index records the field over which $J_\mu$ is computed.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is \Cref{lem:disc}(ii) for the compositum $Kk_V$, together with $d(k_V)\le\log|\Disc k_V|$.

(ii) Let $v$ be a place of $K$ not above $S$ and $w\mid v$ a place of $K'$.  Since the residue
characteristic is unramified in $k_V$, the extension $K'/K$ is unramified at $v$; so the contact orders are
unchanged, $a_{w,A}=a_{v,A}$, and $\sum_{w\mid v}\lambda_w=\lambda_v\sum_{w\mid v}f_{w/v}/[K':K]=\lambda_v$.
Hence the contributions of the places above $v$ to $J_{\mu,K'}(P)$ add up to the contribution of $v$ to
$J_{\mu,K}(P)$.  The places of $K'$ above a prime $p\in S$ contribute at most $\sum_{w\mid p}\lambda_w\le\log p$,
the integrand of~\eqref{eq:Jmu} being at most $1$.
\end{proof}

Without~(ii) the inequality could not be descended from $K'$ to $K$: contact orders are multiplied by
ramification indices under base change, which lowers $J_\mu$; here the ramification is confined to a finite
set of primes depending only on $k_V$.

\subsection{Bigness of the price class}

\begin{lemma}\label{lem:big}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H_\mu\ge-c$ on $M_{0,N}(\Qbar)$ for a constant $c$.
\item For every irreducible closed $V\subseteq X$ of dimension $s\ge1$ meeting $U$, and every resolution
$Z\to V$, the pullback of $L_\mu$ to $Z$ is big.
\end{enumerate}
\end{lemma}

\begin{proof}
For a four-element set $I\subseteq\{1,\dots,N\}$ let $\pi_I\colon X_N\to\overline M_{0,4}\cong\PP^1$ be the
forgetful morphism~\cite[pp.~548, 550--552]{Keel},~\cite[Theorem~4.3]{Hassett}, and $\Pi=(\pi_I)_I\colon X_N\to(\PP^1)^{\binom N4}$.  On $U$, $\Pi$
is injective: normalizing three marks to $0,1,\infty$, the cross-ratios of these three marks with a fourth
determine the fourth.  Since $\pi_I$ maps $U$ into $M_{0,4}=\PP^1\smallsetminus\{0,1,\infty\}$, the divisor
$E=\sum_I\pi_I^*([0]+[1]+[\infty])=\Pi^*\cO(3,\dots,3)$ is effective and supported on $\partial X$, say
$E=\sum_Ar_AD_A$ with $r_A\ge0$.  Choose a coupling with all $c_{ij}>0$ (\Cref{lem:coupling}); then every
$\ell_A>0$, since a light side has at least two elements.  For $\eta>0$ small,
$G=L_\mu-\eta E=\sum_A(\ell_A-\eta r_A)D_A$ is effective and supported on $\partial X$.

(a) $h_E=h_{\Pi^*\cO(3,\dots,3)}\ge-c$ everywhere, the line bundle being generated by global sections, and
$h_G\ge-c$ off $\operatorname{supp}G\subseteq\partial X$.  So $H_\mu=\eta h_E+h_G+O(1)\ge-c'$ on $U(\Qbar)$.

(b) $\Pi|_V$ is generically finite onto its image, being injective on $V\cap U$, so the pullback of the
ample class $\cO(3,\dots,3)$ to $Z$ is big.  The pullback of $G$ to $Z$ is effective, since $V\not\subseteq\partial X$.
So the pullback of $L_\mu=\eta E+G$ is big.
\end{proof}

\subsection{The inequality on one subvariety}
\label{ss:transfer}

Abramovich and V\'arilly-Alvarado
\cite[Definition~1.1, Lemma~3.2 and Corollary~3.3]{AbramovichVarillyCampana}
compare the truncated count with a weighted count on Campana points,
where a lower bound on a sum of weighted orders controls a contact.
In the comparison in steps~(4)--(5) below, the remainder for arbitrary
points is controlled by the minimum over active contacts.

\begin{proposition}\label{prop:transfer}
Theorem~C(c) holds: for $V$ as there, there are $C_V$ and a proper Zariski-closed $W_V\subsetneq V$ with
$(s+1-\varepsilon)H_\mu(P)\le d(K)+J_\mu(P)+C_V$ for all number fields $K$ with $[K:\Q]\le b$ and all
$P\in M_{0,N}(K)$ in $V\smallsetminus W_V$.
\end{proposition}

\begin{proof}
Let $k_V$, the sorted model $p\colon Z\to V$ (the composite $Z\to Z_0\to V$), and $B$ be as in
\Cref{ss:sorted}; let $L$ be the pullback of $L_\mu$ to $Z$ and $A_Z$ an ample divisor on $Z$.  We may
assume $\varepsilon$ rational.  All constants below depend only on $\mu$, $V$, $b$, $\varepsilon$ and the
choices made.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item By \Cref{thm:gain}, applied to $Z\otimes\C$, the $\Q$-divisor
$M=K_Z+B-\sum_F\delta_FF-(s+1)L$ is pseudo-effective, so $M+e'A_Z$ is big for every rational $e'>0$, a
pseudo-effective class plus an ample class being big (bigness does not change under extension of the base
field).  For any big $\Q$-divisor $D$ on $Z$, clear denominators
and apply Kodaira's lemma~\cite[arXiv version, end of \S1, p.~5]{Vojta98}
with the fixed ample divisor $A_Z$.  This gives $tD\sim A_Z+E$
for a positive integer $t$ and an effective divisor $E$.
Taking $D=M+e'A_Z$ gives such an $E_1$, whence
$h_{M+e'A_Z}\ge-O(1)$ off $\operatorname{supp}E_1$.
\item By \Cref{lem:big}(b), the same argument with $D=L$ gives
$c_0L\sim A_Z+E_2$ for a positive integer $c_0$ and an effective
divisor $E_2$.  Thus $h_{A_Z}\le c_0h_L+O(1)$ off $\operatorname{supp}E_2$.
\item Let $\varepsilon'=e'=\varepsilon/(2c_0)$.  Apply \Cref{prop:logvojta} to $(Z,B,A_Z)$ over $k_V$, with the
degree bound $b$ and $\varepsilon'$.  This gives $W_1\supseteq\operatorname{supp}B$ with
$h_{K_Z+B}(x)\le d(K')+N^{(1)}_{K'}(B,x)+\varepsilon'h_{A_Z}(x)+O(1)$ for $x\in Z(K')\smallsetminus W_1$,
$[K':k_V]\le b$.
\item Off $W_2=W_1\cup\operatorname{supp}E_1\cup\operatorname{supp}E_2$, by~\ref{W:add}, step~(1) and
\Cref{lem:Nh} applied to each $F$ (with $\delta_F\ge0$),
$h_{K_Z+B}=h_M+\sum_F\delta_Fh_F+(s+1)h_L+O(1)\ge-e'h_{A_Z}+\sum_F\delta_FN_{K'}(F,x)+(s+1)h_L-O(1)$, so
\[
(s+1)h_L(x)\le d(K')+\Bigl(N^{(1)}_{K'}(B,x)-\sum_F\delta_FN_{K'}(F,x)\Bigr)+(\varepsilon'+e')h_{A_Z}(x)+O(1).
\]
\item Use the same projective model and closures as in step~(4),
restricted to $\cO_{k_V,S_2}$ for a fixed finite $S_2$ containing
$S$ and all places above $S_0$.  Enlarge $S_2$ so that the model
is smooth with relative simple normal crossings boundary, $p$ followed
by the inclusion in $X_N$ extends to $\mathcal X$, and
$p^*\mathcal D_A=\sum_Fm_{F,A}\mathcal F$ for every $A$, with
$\mathcal F$ the closure of $F$.  Indeed, spread out the morphism and
the finitely many intersections as in \Cref{ss:defects}.  The two
ideals in each asserted divisor equality agree generically, hence
agree after shrinking by coherence and quasi-compactness.  Intersections
empty on the generic fibre remain empty after shrinking by properness.
Thus any set of components meeting in a fibre also meets on the
generic fibre.  Let $w$ be a finite place of $K'$ not above $S_2$,
and put $P=p(x)$.
If the reduction of $x$ at $w$ lies on no component, the
bracket in~(4) has no contribution at $w$, and $P$ has no contact at $w$.  Otherwise let $F_1,\dots,F_c$ be the
components whose closures contain it.  A component of their
intersection on the generic fibre has precisely these boundary
components through its generic point, by simple normal crossings.
Thus we may use this stratum with $n_l=i_w(x,F_l)\ge1$, and
$a_{w,A}=i_w(P,D_A)=\sum_lm_{F_l,A}n_l$.  The contribution of $w$ to the bracket is
$\lambda_w(1-\sum_ln_l\delta_{F_l})$, which by \Cref{lem:sorting} is at most
$\lambda_w(1-\min(1,\min_{a_{w,A}>0}\alpha_Aa_{w,A}))=\lambda_w(1-\min_{a_{w,A}>0}\alpha_Aa_{w,A})_+$, the contribution
of $w$ to $J_{\mu,K'}(P)$; and $w$ is a contact place, since each $F_l$ lies over some $D_A$.
At each finite $w$ above $S_2$ the contribution to the bracket
is at most $\lambda_w$, since only the truncated term enters with
positive sign and $\delta_F\ge0$.  These contributions sum to at most
$\sum_{p\in T}\log p$, where $T$ is the set of rational primes below
the finite places in $S_2$.  Since the omitted terms of $J_{\mu,K'}$
are nonnegative, the bracket is at most $J_{\mu,K'}(P)+O(1)$.
\item With~(2): $(s+1)h_L(x)\le d(K')+J_{\mu,K'}(P)+\varepsilon h_L(x)+O(1)$ off $W_2$, since
$(\varepsilon'+e')c_0=\varepsilon$.
\item The map $p$ is an isomorphism over a dense open subset $V^\circ\subseteq V$.  For $P\in M_{0,N}(K)$ in
$V^\circ$ with $[K:\Q]\le b$, the point $x=p^{-1}(P)$ is defined over $K'=Kk_V$, $[K':k_V]\le b$, and
$h_L(x)=H_\mu(P)+O(1)$ by~\ref{W:funct}.  By \Cref{lem:changefield},
$d(K')\le d(K)+d(k_V)$ and $J_{\mu,K'}(P)\le J_{\mu,K}(P)+O(1)$.
\end{enumerate}
Let $W_V=(V\smallsetminus V^\circ)\cup p(W_2)$, a proper closed subset of $V$, since $p$ is proper and $W_2$ is a
proper closed subset of the irreducible $Z$, of smaller dimension.  For $P\notin W_V$ we have $x\notin W_2$, and
(6), (7) give $(s+1-\varepsilon)H_\mu(P)\le d(K)+J_\mu(P)+C_V$.
\end{proof}

\subsection{Descent: proof of Theorem C}
\label{ss:descent}
Part~(c) is \Cref{prop:transfer}.  Part~(b) is~(c) for $V=X_N\otimes\Qbar$, of dimension $s=n=N-3$, with
$Z$ the union of the conjugates of $W_V\cap M_{0,N}$ under $\operatorname{Gal}(\Qbar/\Q)$.  As
$W_V\cap M_{0,N}$ is defined over a number field, and is proper in
$M_{0,N}\otimes\Qbar$ because $W_V\subsetneq V$ and $M_{0,N}$ is dense in $V$, it has finitely many conjugates, each a proper
closed subset of the irreducible $M_{0,N}\otimes\Qbar$; so $Z$ is a proper Zariski-closed subset
of $M_{0,N}$ defined over $\Q$, and it contains $W_V\cap M_{0,N}$.

For~(a) we show, by induction on $\dim V$, that for every irreducible closed $V\subseteq X_N\otimes\Qbar$ meeting
$U$ there is $C'_V$ with $(2-\varepsilon)H_\mu(P)\le d(K)+J_\mu(P)+C'_V$ for all $P\in M_{0,N}(K)\cap V$ with
$[K:\Q]\le b$; for $V=X_N\otimes\Qbar$ this is~(a).  If $\dim V=0$, $V$ is a point, $H_\mu(P)$ takes one value,
and $d(K)\ge0$, $J_\mu\ge0$.  If $\dim V=s\ge1$, then on $V\smallsetminus W_V$, \Cref{prop:transfer} and
$H_\mu\ge-c$ (\Cref{lem:big}(a)) give $(2-\varepsilon)H_\mu\le(s+1-\varepsilon)H_\mu+(s-1)c\le d(K)+J_\mu+C_V+(s-1)c$.
The points of $W_V$ lie on its finitely many irreducible components, each of dimension less than $s$; those
contained in $\partial X$ contain no point of $M_{0,N}$, and the others satisfy the claim by induction.  The
constant is the maximum over the finitely many subvarieties that occur, and depends only on $\mu$, $b$ and
$\varepsilon$. \qed

\section{Improved coefficients for particular weights}

The stacky-line estimate of Nasserden and Xiao
\cite[Theorem~2.6, \S6, (6.1) and \S6.1]{NasserdenXiao}, applied with
three stack orders equal to five, gives the upper coefficient $1/5$
with arbitrary positive loss over $\Q$ under $abc$.  The upper bound
below uses the logarithmic inequality on the three-marked line, also
the setting of~\cite[Corollary~1.1]{OpenAIVojta}.  Optimality
over a suitable quadratic field uses the elliptic map of \Cref{lem:belyi}.

\begin{theorem}\label{thm:four-weights}
Let $\mu=(1,5,7,7)/10$.  For each fixed number field $K$ and
$\varepsilon>0$, one has
\[
H_\mu(P)\le(\tfrac15+\varepsilon)R_\mu^*(P)+O_{K,\varepsilon}(1)
\qquad(P\in M_{0,4}(K)).
\]
The coefficient $1/5$ is optimal: over $K_0=\Q(\sqrt{70})$ there is a
sequence with unbounded $H_\mu$ and
$R_\mu^*\le 5H_\mu+O(1)$.
\end{theorem}

\begin{proof}
Identify $\overline M_{0,4}$ with $\PP^1$ with boundary
$D_0=[0]$, $D_1=[1]$, $D_\infty=[\infty]$.  In the three
partitions the light pair always contains the mark with weight $1/10$.
Its pair sums with the other marks are $6/10,8/10,8/10$, so the angles
are $2/5,1/5,1/5$.  All three reduced denominators are five.
In the coupling formula the three boundary coefficients are the three
entries incident to the lightest mark and sum to $1/10$.
Consequently $H_\mu(t)=h(t)/10+O(1)$.

At each retained place there is at most one boundary contact.  For a
positive order $a$, the inequality
\[
1\le \tfrac15 a+\tfrac45{\bf1}_{5\nmid a}
\]
holds, since $5\mid a$ implies $a\ge5$, and otherwise $a\ge1$.
With $D=D_0+D_1+D_\infty$ this yields
\[
N_K^{(1)}(D,t)\le \tfrac15N_K(D,t)+\tfrac45R_\mu^*(t)+O(1)
\le \tfrac35h(t)+\tfrac45R_\mu^*(t)+O(1)
\]
by \Cref{lem:Nh}.  In the last inequality $D$ has degree three.
Apply \Cref{prop:logvojta} to $(\PP^1,D)$ with the degree-one ample
class, using a positive rational loss $\delta<2/5$.  The log canonical
class has degree one, so for the fixed field
\[
(\tfrac25-\delta)h(t)\le \tfrac45R_\mu^*(t)+O_{K,\delta}(1).
\]
The finitely many points outside the range of the logarithmic
inequality can be absorbed into the constant.  Dividing and choosing
$\delta$ sufficiently small gives the stated upper bound for any
real $\varepsilon>0$.

For the opposite bound take the multiples $[n]W$ and
$t_n=f([n]W)$ from \Cref{lem:belyi}.  The four-point filtered radical
is $\mathcal R_{\{0,1,\infty\}}(t_n)+O(1)$, so by \Cref{lem:residual}
it is at most $\tfrac12h(t_n)+O(1)=5H_\mu(t_n)+O(1)$.
The height tends to infinity.  For an actual coefficient
$0\le a<1/5$, the difference $H_\mu-aR_\mu^*$ is at least
$(1-5a)H_\mu-O_a(1)$ and is unbounded.  For $a<0$ it is at least
$H_\mu$.  A loss small enough to keep the coefficient below $1/5$
therefore rules out every smaller ceiling.
\end{proof}

The two weight systems in the next theorem each appear in a
commensurability relation with $(1,1,4,7,7)/10$ in the monodromy
classification of Yu and Zheng~\cite[entries~8.1.11--12]{YuZheng}.
The arithmetic bounds use the auxiliary weights specified in the proof.

\begin{theorem}\label{thm:two-rows}
For either $\mu=(2,3,3,3,9)/10$ or $\mu=(3,3,3,3,8)/10$, all
$b\ge1$ and all $\varepsilon>0$, one has on $M_{0,5}(K)$,
for $[K:\Q]\le b$,
\[
(\tfrac83-\varepsilon)H_\mu\le d(K)+W_\mu+O_{b,\varepsilon}(1),
\qquad
(\tfrac83-\varepsilon)H_\mu\le d(K)+\tfrac9{10}R_\mu^*+O_{b,\varepsilon}(1).
\]
In particular, over a fixed $K$,
$H_\mu\le(\tfrac{27}{80}+\varepsilon)R_\mu^*+O_{K,\varepsilon}(1)$.
\end{theorem}

\begin{proof}
We apply Theorem~C(a) to an auxiliary system $\nu$ on the same
moduli space.  Write $\alpha_A^\nu$ for its angle and put
$1/q_A^\mu=0$ for a resonant angle of $\mu$.  We compare the contributions
at a common good place in units of $\lambda_v$.
At a place where the angular charge of $\nu$ is positive, choose
an active divisor $D_A$ attaining that charge and write $a=a_{v,A}$.
If $\mu$ has a resonant contact then its inertia charge is one.
Otherwise
\[
\frac1{e_v^\mu}\le\frac{\gcd(a,q_A^\mu)}{q_A^\mu}
\le\frac a{q_A^\mu}.
\]
Thus $J_\nu$ at that place is at most the inertia charge plus
$a(1/q_A^\mu-\alpha_A^\nu)_+$.  For the filtered radical an
invisible contact has finite $q_A^\mu$ and $q_A^\mu\mid a$, so
$1-a\alpha_A^\nu\le a(1/q_A^\mu-\alpha_A^\nu)$.
At a visible contact the radical contributes one.  For any
$c\in[0,1]$ the remaining deficit relative to $c$ is at most
$a(1-c-\alpha_A^\nu)_+$, since $a\ge1$.
For $F=\sum_A r_A D_A$ with real $r_A\ge0$, put
$N_K(F,P)=\sum_A r_A N_K(D_A,P)$ on the common good model,
using the same retained places throughout.  For the rational
coefficients used below, \Cref{lem:Nh} applied to each $D_A$ and
additivity of heights give $N_K(F,P)\le h_F(P)+O_F(1)$.
Adding nonnegative terms for the other active divisors and summing gives
\[
J_\nu\le W_\mu+N_K(E_{\rm in},P)+O(1),\qquad
J_\nu\le cR_\mu^*+N_K(E_c,P)+O(1),
\]
where the coefficient of $D_A$ in $E_{\rm in}$ is
$(1/q_A^\mu-\alpha_A^\nu)_+$ and in $E_c$ it is
$\max\{0,1/q_A^\mu-\alpha_A^\nu,1-c-\alpha_A^\nu\}$.
At places with zero angular charge both comparisons hold by
nonnegativity.  The bounded errors account for finitely many excluded
places, since the local angular, inertia and radical charges are capped
by $\lambda_v$.

Use the plane model of $\overline M_{0,5}$ of \Cref{ss:surface} with
the last mark, labelled $E$, distinguished.  Denote the plane class
by $H_0$, the four exceptional divisors by $E_i=D_{iE}$, and the
other four labels in the first row by $A,B_1,B_2,B_3$.
The line for a collision of finite marks $i,j$ joins the blow-up
points with the two remaining finite labels.  Equivalently the
six lines have classes $H_0-E_i-E_j$ as the two endpoints run over
the finite pairs, and their strict transforms are in the boundary.
If all finite pairs have weight sum at most one for a system $\omega$,
write $t=1-\omega_E$.  In the coupling formula the sum of the
coefficients of the six lines is $t$, since the total sum of the
coupling entries is one and the entries incident to $E$ sum to
$\omega_E$.  The lines through the point $i$ have total
coefficient $t-\omega_i+c_{iE}$.  If $\omega_i\le t$ the exceptional
coefficient in the boundary expression is $c_{iE}$, while if
$\omega_i>t$ it is the sum of couplings on the complementary triple,
equal to $t-\omega_i+c_{iE}$.  This proves
\[
L_\omega\sim_{\Q} tH_0-\sum_{i\ne E}(t-\omega_i)_+E_i .
\]

For the first row take $\nu=(4,11,11,11,23)/30$.
The collision types $AB_i,B_iB_j,AE,B_iE$ have old reciprocal
denominators $1/2,1/5,1/10,1/5$, respectively.  The corresponding
new angles are $1/2,8/30,1/10,4/30$.  For $c=9/10$ this gives
\[
E_{\rm in}=E_c=\tfrac2{30}\sum_i E_{B_i},\qquad
L_\mu\sim_{\Q}\tfrac1{10}H_0,\qquad
L_\nu\sim_{\Q}\tfrac7{30}H_0-\tfrac3{30}E_A .
\]
For the second row take $\nu=(11,11,11,11,16)/30$.
The old reciprocal denominators are $1/5$ at finite collisions
and $1/10$ on the exceptional divisors, and the new angles are
$8/30$ and $1/10$, respectively.  Hence
\[
E_{\rm in}=E_c=0,\qquad L_\mu\sim_{\Q}\tfrac15 H_0,\qquad
L_\nu\sim_{\Q}\tfrac{14}{30}H_0-\tfrac3{30}\sum_i E_i .
\]
In both rows the finite-pair condition used to calculate the price
classes follows by adding the displayed weights.

The heights of effective boundary lines are bounded below on the
interior.  In the first row the three lines through $A$ give
$\sum_i h_{E_{B_i}}\le3(h_{H_0}-h_{E_A})+O(1)$, hence
\[
2H_\nu-h_{E_c}
\ge \tfrac{14}{30}h_{H_0}-\tfrac6{30}h_{E_A}
       -\tfrac6{30}(h_{H_0}-h_{E_A})-O(1)
=\tfrac83 H_\mu-O(1).
\]
In the second row take the lines for two disjoint pairs of
endpoints.  They give $\sum_i h_{E_i}\le2h_{H_0}+O(1)$, hence
\[
2H_\nu-h_{E_c}\ge
\tfrac{28}{30}h_{H_0}-\tfrac6{30}\,2h_{H_0}-O(1)
=\tfrac83 H_\mu-O(1).
\]
Also $H_\nu\le C_0H_\mu+O(1)$ for some $C_0>0$: the displayed
price classes for $\nu$ subtract effective exceptional divisors
whose heights are bounded below on the interior.

By Theorem~C(a) with a small positive rational loss $\delta$,
$(2-\delta)H_\nu\le d(K)+J_\nu+O_{b,\delta}(1)$.
Substitute the two estimates for $J_\nu$ separately, and bound
the corresponding full count by its height using \Cref{lem:Nh}.
Choose $\delta$ small enough to absorb $\delta H_\nu$ into
$\varepsilon H_\mu+O(1)$, using also the lower bound for the
plane height.  This gives the two bounded-degree inequalities.
Over fixed $K$ the discriminant is constant, and the quotient
$(9/10)/(8/3-\delta')$ tends to $27/80$ as the positive loss
$\delta'$ tends to zero.  Taking $\delta'$ sufficiently small
gives the fixed-field ceiling.
\end{proof}

\section{The Deligne--Mostow weight systems}
\label{sec:DM}

The surface of \Cref{sec:proofA} is the case $N=5$, $\mu=(\tfrac25)^5$ of the
ball-quotient uniformizations of moduli of points on $\PP^1$ found by Deligne and
Mostow~\cite{DeligneMostow} and Mostow~\cite{MostowSigma}.  We record the smallest cone angle $h_0$,
compactness, the numbers $V_\mu$ and $\chi_\mu$ defined in~\eqref{eq:Vmu} and~\eqref{eq:chimu},
and the ceilings of \Cref{cor:catalogue} for the systems satisfying $\Sigma$INT found in the
search with $5\le N\le20$ and least common denominator $m\le400$.  Section~\ref{ss:DM-results}
compares $V_\mu$ with the self-intersection of the price class for the five-point rows.
The classification of the systems with $N\ge5$ is given by Deligne and
Mostow~\cite[\S14.4]{DeligneMostow} and Mostow~\cite[\S5]{MostowSigma}.
The $94$ systems in \Cref{tab:DM} match the list in McMullen~\cite[\S8, Table~3]{McMullen}
up to permutation of the weights.  The geometric data in the table are computed from the weights.

\subsection{Definitions}
Let $N\ge5$ and let $\mu$ be a weight system, with the notation of \Cref{ss:weights}.  For a cluster $A$ with $\mu_A<1$ the full labelled collision has
transverse scalar rotation through $2\pi(1-\mu_A)$, before any
identification by permutations~\cite[\S3, Propositions~3.5--3.6]{Thurston}.
The system is \emph{compact} if $h_0(\mu)>0$, that is, if no stable
partition has $\mu_A=1$.  For $i\ne j$ with $\mu_i+\mu_j<1$ put
$q_{ij}=(1-\mu_i-\mu_j)^{-1}$.  The condition \emph{INT} requires
$q_{ij}\in\Z$ for each such pair~\cite[(3.11)]{DeligneMostow}.
For \emph{$\Sigma$INT} one chooses a single subset $S_1$ of marks of
equal weight and takes $\Sigma$ to be its permutation group, fixing
the other marks.  We require $q_{ij}\in\tfrac12\Z$ if both indices
belong to $S_1$ and $q_{ij}\in\Z$ otherwise, for one such choice
of $S_1$~\cite[\S2, (2.2), pp.~92--93]{MostowSigma}.
We write $\mu=b/m$ with $m$ the least common denominator and $b=(b_1,\dots,b_N)$ the
numerators, listed in increasing order.  We put $n=N-3$ and define
\begin{align}
V_\mu&=-\frac12\sum_{A\subseteq\{1,\dots,N\}}(-1)^{|A|}\,\max(0,1-\mu_A)^{n},\label{eq:Vmu}\\
\chi_\mu&=\sum_{\mathcal P}(-1)^{|\mathcal P|-3}\,(|\mathcal P|-3)!\prod_{A\in\mathcal
P}(1-\mu_A)^{|A|-1},\label{eq:chimu}
\end{align}
where $\mathcal P$ runs over the partitions of $\{1,\dots,N\}$ into at least three blocks,
each of mass $\mu_A<1$.

For generic lengths $r_i=\mu_i/2$ (equivalently, $\mu_A\ne1$
for every subset $A$), let $M(r)$ be the moduli space of spatial
polygons with these lengths.  In Mandini's
symplectic normalization~\cite[Theorem~3.4, p.~12]{Mandini},
$V_\mu=n!\operatorname{vol}(M(r))/(2\pi)^n$.
Indeed, her long sets $I$ correspond to $A=I^c$ with $\mu_A<1$,
and then $\varepsilon_I(r)=1-\mu_A$ and $N-|I|=|A|$.
See also the even and odd formulas for Euclidean polygons in
Vu The Khoi~\cite[Proposition~3.1, p.~6]{VuTheKhoi}.

The sum~\eqref{eq:chimu} is McMullen's normalized Euler number
$\operatorname{vol}(P(\mu))/C_n$ of the ordered space of cone metrics,
where $C_n=(-4\pi)^n/(n+1)!$~\cite[Theorems~1.2 and~8.1,
(8.1) and Table~3]{McMullen}.  The singleton partition contributes
$(-1)^{N-3}(N-3)!$ and a block $A$ contributes the density
$(1-\mu_A)^{|A|-1}$.  For the quotient $M(\mu)$ by the group of
permutations preserving the weights, divide this number by the order
of that group.  In the orbifold case the corresponding normalized
volume is the orbifold Euler characteristic.  For the ordered space,
the normalization of Koziarz and Nguyen~\cite[Remark~1.4, \S7.4 and
Corollary~7.5, pp.~1552, 1585]{KoziarzNguyen} gives
$\chi_\mu=(-1)^n(n+1)\int_{M_{0,N}}\Omega_\mu^n$,
with the volume formula understood by continuity when some $\mu_A=1$.

For $N=5$ we compare $V_\mu$ with a self-intersection number on the surface $X$ of
\Cref{ss:surface}.  Label its ten boundary curves by pairs of indices according to the
points that collide along them in the coordinates $(0,1,\infty,x,y)$:
\[
\begin{gathered}
\tilde\ell_1=D_{14},\quad \tilde\ell_2=D_{15},\quad \tilde\ell_3=D_{12},\quad \tilde\ell_4=D_{24},\quad
\tilde\ell_5=D_{25},\quad \tilde\ell_6=D_{45},\\
E_1=D_{34},\quad E_2=D_{35},\quad E_3=D_{23},\quad E_4=D_{13}.
\end{gathered}
\]
(For instance along $\tilde\ell_1=\{x=0\}$ the points $p_1=0$ and $p_4=x$ coincide, and along
$E_3$, above $x=y=0$, the three points $p_1,p_4,p_5$ come together, which is a collision of
the complementary pair $p_2,p_3$.)  By \Cref{lem:X}(b), $D_{ij}^2=-1$, and $D_{ij}$ meets
$D_{kl}$, transversally in one point, exactly when $\{i,j\}\cap\{k,l\}=\emptyset$.  With this
labelling, the price class of \Cref{ss:weights} is $L_\mu=\sum_{i<j}\ell_{ij}D_{ij}$, where for a pair
$\{i,j\}$ with complement $T$ one has $\ell_{ij}=c_{ij}$ if $\mu_i+\mu_j\le1$ and
$\ell_{ij}=\sum_{\{a,b\}\subseteq T}c_{ab}$ otherwise.

\subsection{Results of the computation}
\label{ss:DM-results}
A computer search over all weight systems with $5\le N\le20$ and least common denominator
$m\le400$ finds exactly $94$ systems satisfying $\Sigma$INT.
The search lists the multisets of numerators $b_i\in[1,m-1]$ with $\sum b_i=2m$ and
$\gcd(m,b_1,\dots,b_N)=1$, and discards a partial multiset as soon as one pair fails the
condition ``$\mu_i+\mu_j\ge1$, or $q_{ij}\in\Z$, or $\mu_i=\mu_j$ and $q_{ij}\in\tfrac12\Z$'',
which every system satisfying $\Sigma$INT meets for all pairs; each remaining system is then
tested against the definitions.  An enumeration of all partitions with $m\le42$, without this
pruning, gives the same list.  The scripts and their outputs are provided as ancillary files.
The $94$ systems have $N\le12$ and $m\le42$;
by $N=5,6,\dots,12$ their numbers are $54,18,9,6,3,2,1,1$.  Of them $36$ satisfy INT and $49$
are compact.  For each of the $58$ systems passing the pairwise test but failing INT,
all pairs with nonintegral $q_{ij}$ lie in one equal-weight block.
That block supplies $S_1$, so each system passes the single-block test.  For all
$94$ systems we computed $h_0(\mu)$, $c(\mu)=\tfrac12(1-h_0(\mu))$, $V_\mu$ and $\chi_\mu$ in exact
rational arithmetic, and found:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\chi_\mu=(-1)^n(n+1)\,V_\mu$ for all $94$ systems;
\item for the $54$ systems with $N=5$, $L_\mu^2=V_\mu$, computed from the intersection numbers
above, for two different choices of the coupling $(c_{ij})$.
\end{enumerate}
The ancillary files reproduce these counts, identities~(i) and~(ii) and every column of
\Cref{tab:DM}.  In the column $c$ the two entries $27/80$ are inserted from
\Cref{thm:two-rows} and are not computed; in these two rows the computation gives
$\tfrac12(1-h_0(\mu))=\tfrac9{20}$.
For $\mu=(\tfrac25)^5$ the entries are $h_0=\tfrac15$, $V_\mu=\tfrac15=(\tfrac1{10}D)^2$ and
$\chi_\mu=\tfrac35=e_{\mathrm{orb}}$, in agreement with \Cref{rem:DM}.
For a compact ball quotient of dimension $n$, Hirzebruch
proportionality gives $K^n=(-1)^n(n+1)^{n-1}c_n$
\cite[\S7.4, p.~1585, (20) and the following paragraph]{KoziarzNguyen},
using the invariant Chern forms.  Thus $K=(n+1)L$ gives
$c_n=(-1)^n(n+1)L^n$.  Identity~(i) has this numerical form.
In dimension two the Chern number relation is the Miyaoka--Yau
equality $K^2=3c_2$.
The results are listed in \Cref{tab:DM}.
For each row, each fixed number field $K$ and every $\varepsilon>0$,
\Cref{cor:catalogue} gives
$H_\mu\le(c+\varepsilon)R^*_\mu+O_{\mu,K,\varepsilon}(1)$
on $M_{0,N}(K)$, where $c$ is the entry in that row.
The two improved entries come from \Cref{thm:two-rows}.
The monodromy comparison of their rows is recorded in
\cite[entries~8.1.11--12]{YuZheng}.  In decreasing order of weights,
both rows have $\mu_2+\mu_3=6/10<1$ and $\mu_1+\mu_5=11/10>1$.
The first case of Koziarz and Nguyen~\cite[Appendix~B,
p.~1593]{KoziarzNguyen} gives
$\int_{M_{0,5}}\Omega_\mu^2=(1-\mu_1)^2$.
The two integrals are $1/100$ and $1/25$, respectively, in
agreement with the listed values of $V_\mu$.
The equality
of $L_\mu^n$ and $V_\mu$ is checked here only for $N=5$; for $N\ge6$ the column $V_\mu$ is the
number~\eqref{eq:Vmu}.

{\small
\begin{longtable}{rrllllrrr}
\caption{The $94$ weight systems satisfying $\Sigma$INT found in the search with
$5\le N\le20$ and least common denominator $m\le400$ (\Cref{ss:DM-results}; ancillary
files).  Columns: number of points $N$;
least common denominator $m$; numerators $b$ (exponents denote repetition); INT, or
$\Sigma$INT if the system satisfies $\Sigma$INT but not INT; compactness; smallest angle
$h_0$; the ceiling $c$ of \Cref{cor:catalogue} (the two entries $27/80$ are taken from
\Cref{thm:two-rows}); the numbers
$V_\mu$ and $\chi_\mu$ of~\eqref{eq:Vmu} and~\eqref{eq:chimu}.}
\label{tab:DM}\\
\toprule
$N$ & $m$ & $b$ & type & compact & $h_0$ & $c$ & $V_\mu$ & $\chi_\mu$\\
\midrule
\endfirsthead
\toprule
$N$ & $m$ & $b$ & type & compact & $h_0$ & $c$ & $V_\mu$ & $\chi_\mu$\\
\midrule
\endhead
\bottomrule
\endfoot
5 & 3 & $1^{4},2$ & INT & no & $0$ & $1/2$ & $1/9$ & $1/3$ \\
5 & 4 & $1^{3},2,3$ & INT & no & $0$ & $1/2$ & $1/16$ & $3/16$ \\
5 & 4 & $1^{2},2^{3}$ & INT & no & $0$ & $1/2$ & $1/8$ & $3/8$ \\
5 & 5 & $2^{5}$ & INT & yes & $1/5$ & $2/5$ & $1/5$ & $3/5$ \\
5 & 6 & $1^{3},4,5$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/36$ & $1/12$ \\
5 & 6 & $1^{2},2,3,5$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/36$ & $1/12$ \\
5 & 6 & $1^{2},2,4^{2}$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/18$ & $1/6$ \\
5 & 6 & $1^{2},3^{2},4$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/18$ & $1/6$ \\
5 & 6 & $1,2^{3},5$ & INT & no & $0$ & $1/2$ & $1/36$ & $1/12$ \\
5 & 6 & $1,2^{2},3,4$ & INT & no & $0$ & $1/2$ & $1/12$ & $1/4$ \\
5 & 6 & $1,2,3^{3}$ & INT & no & $0$ & $1/2$ & $1/9$ & $1/3$ \\
5 & 6 & $2^{3},3^{2}$ & INT & no & $0$ & $1/2$ & $1/6$ & $1/2$ \\
5 & 8 & $1,3^{3},6$ & INT & yes & $1/8$ & $7/16$ & $3/64$ & $9/64$ \\
5 & 8 & $2^{3},5^{2}$ & INT & yes & $1/8$ & $7/16$ & $3/32$ & $9/32$ \\
5 & 8 & $3^{4},4$ & INT & yes & $1/8$ & $7/16$ & $3/16$ & $9/16$ \\
5 & 9 & $2,4^{4}$ & INT & yes & $1/9$ & $4/9$ & $13/81$ & $13/27$ \\
5 & 10 & $1,4^{3},7$ & INT & yes & $1/10$ & $9/20$ & $1/20$ & $3/20$ \\
5 & 10 & $2,3^{3},9$ & $\Sigma$INT & yes & $1/10$ & $27/80$ & $1/100$ & $3/100$ \\
5 & 10 & $2,3^{2},6^{2}$ & $\Sigma$INT & yes & $1/10$ & $9/20$ & $1/10$ & $3/10$ \\
5 & 10 & $3^{4},8$ & $\Sigma$INT & yes & $1/10$ & $27/80$ & $1/25$ & $3/25$ \\
5 & 10 & $3^{3},5,6$ & $\Sigma$INT & yes & $1/10$ & $9/20$ & $13/100$ & $39/100$ \\
5 & 12 & $1,5^{3},8$ & INT & yes & $1/12$ & $11/24$ & $7/144$ & $7/48$ \\
5 & 12 & $2^{3},7,11$ & $\Sigma$INT & yes & $1/12$ & $11/24$ & $1/144$ & $1/48$ \\
5 & 12 & $2^{3},9^{2}$ & $\Sigma$INT & yes & $1/12$ & $11/24$ & $1/24$ & $1/8$ \\
5 & 12 & $2^{2},4,7,9$ & $\Sigma$INT & yes & $1/12$ & $11/24$ & $7/144$ & $7/48$ \\
5 & 12 & $2^{2},6,7^{2}$ & $\Sigma$INT & yes & $1/12$ & $11/24$ & $1/18$ & $1/6$ \\
5 & 12 & $2,4^{2},7^{2}$ & INT & yes & $1/12$ & $11/24$ & $7/72$ & $7/24$ \\
5 & 12 & $3^{3},5,10$ & INT & yes & $1/12$ & $11/24$ & $1/36$ & $1/12$ \\
5 & 12 & $3^{3},7,8$ & INT & yes & $1/12$ & $11/24$ & $13/144$ & $13/48$ \\
5 & 12 & $3^{2},5^{2},8$ & INT & yes & $1/12$ & $11/24$ & $7/72$ & $7/24$ \\
5 & 12 & $3^{2},5,6,7$ & INT & no & $0$ & $1/2$ & $17/144$ & $17/48$ \\
5 & 12 & $3,5^{3},6$ & INT & yes & $1/12$ & $11/24$ & $1/6$ & $1/2$ \\
5 & 12 & $4^{3},5,7$ & INT & no & $0$ & $1/2$ & $11/72$ & $11/24$ \\
5 & 12 & $4^{2},5^{2},6$ & INT & yes & $1/12$ & $11/24$ & $13/72$ & $13/24$ \\
5 & 12 & $4,5^{4}$ & INT & yes & $1/6$ & $5/12$ & $7/36$ & $7/12$ \\
5 & 14 & $2,5^{3},11$ & $\Sigma$INT & yes & $1/14$ & $13/28$ & $2/49$ & $6/49$ \\
5 & 14 & $5^{4},8$ & $\Sigma$INT & yes & $1/14$ & $13/28$ & $8/49$ & $24/49$ \\
5 & 15 & $4,6^{3},8$ & INT & yes & $1/15$ & $7/15$ & $37/225$ & $37/75$ \\
5 & 18 & $1,8^{3},11$ & INT & yes & $1/18$ & $17/36$ & $13/324$ & $13/108$ \\
5 & 18 & $2,7^{3},13$ & $\Sigma$INT & yes & $1/9$ & $4/9$ & $4/81$ & $4/27$ \\
5 & 18 & $2,7^{2},10^{2}$ & $\Sigma$INT & yes & $1/18$ & $17/36$ & $13/162$ & $13/54$ \\
5 & 18 & $3^{3},13,14$ & $\Sigma$INT & yes & $1/18$ & $17/36$ & $13/324$ & $13/108$ \\
5 & 18 & $5,7^{3},10$ & $\Sigma$INT & yes & $1/18$ & $17/36$ & $13/81$ & $13/27$ \\
5 & 18 & $7^{4},8$ & $\Sigma$INT & yes & $1/6$ & $5/12$ & $16/81$ & $16/27$ \\
5 & 20 & $5^{3},11,14$ & INT & yes & $1/20$ & $19/40$ & $33/400$ & $99/400$ \\
5 & 20 & $6^{3},9,13$ & $\Sigma$INT & yes & $1/20$ & $19/40$ & $23/200$ & $69/200$ \\
5 & 20 & $6^{2},9^{2},10$ & $\Sigma$INT & yes & $1/20$ & $19/40$ & $33/200$ & $99/200$ \\
5 & 24 & $4^{3},17,19$ & $\Sigma$INT & yes & $1/24$ & $23/48$ & $11/288$ & $11/96$ \\
5 & 24 & $7,9^{3},14$ & INT & yes & $1/24$ & $23/48$ & $11/72$ & $11/24$ \\
5 & 30 & $5^{3},19,26$ & $\Sigma$INT & yes & $1/30$ & $29/60$ & $4/225$ & $4/75$ \\
5 & 30 & $5^{3},22,23$ & $\Sigma$INT & yes & $1/15$ & $7/15$ & $37/900$ & $37/300$ \\
5 & 30 & $9^{3},11,22$ & $\Sigma$INT & yes & $1/30$ & $29/60$ & $16/225$ & $16/75$ \\
5 & 42 & $7^{3},29,34$ & $\Sigma$INT & yes & $1/42$ & $41/84$ & $61/1764$ & $61/588$ \\
5 & 42 & $13,15^{3},26$ & $\Sigma$INT & yes & $1/42$ & $41/84$ & $61/441$ & $61/147$ \\
6 & 3 & $1^{6}$ & INT & no & $0$ & $1/2$ & $1/9$ & $-4/9$ \\
6 & 4 & $1^{5},3$ & INT & no & $0$ & $1/2$ & $1/64$ & $-1/16$ \\
6 & 4 & $1^{4},2^{2}$ & INT & no & $0$ & $1/2$ & $1/16$ & $-1/4$ \\
6 & 6 & $1^{4},3,5$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/216$ & $-1/54$ \\
6 & 6 & $1^{4},4^{2}$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/54$ & $-2/27$ \\
6 & 6 & $1^{3},2^{2},5$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/216$ & $-1/54$ \\
6 & 6 & $1^{3},2,3,4$ & $\Sigma$INT & no & $0$ & $1/2$ & $5/216$ & $-5/54$ \\
6 & 6 & $1^{3},3^{3}$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/36$ & $-1/9$ \\
6 & 6 & $1^{2},2^{3},4$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/36$ & $-1/9$ \\
6 & 6 & $1^{2},2^{2},3^{2}$ & $\Sigma$INT & no & $0$ & $1/2$ & $5/108$ & $-5/27$ \\
6 & 6 & $1,2^{4},3$ & INT & no & $0$ & $1/2$ & $5/72$ & $-5/18$ \\
6 & 8 & $1,3^{5}$ & INT & yes & $1/8$ & $7/16$ & $33/512$ & $-33/128$ \\
6 & 10 & $2,3^{4},6$ & $\Sigma$INT & yes & $1/10$ & $9/20$ & $13/250$ & $-26/125$ \\
6 & 10 & $3^{5},5$ & $\Sigma$INT & yes & $1/10$ & $9/20$ & $17/200$ & $-17/50$ \\
6 & 12 & $2^{4},7,9$ & $\Sigma$INT & yes & $1/12$ & $11/24$ & $23/1728$ & $-23/432$ \\
6 & 12 & $2^{3},4,7^{2}$ & $\Sigma$INT & yes & $1/12$ & $11/24$ & $23/864$ & $-23/216$ \\
6 & 12 & $3^{4},5,7$ & INT & no & $0$ & $1/2$ & $31/576$ & $-31/144$ \\
6 & 12 & $3^{3},5^{3}$ & INT & yes & $1/12$ & $11/24$ & $23/288$ & $-23/72$ \\
7 & 4 & $1^{6},2$ & INT & no & $0$ & $1/2$ & $5/128$ & $25/128$ \\
7 & 6 & $1^{5},2,5$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/1296$ & $5/1296$ \\
7 & 6 & $1^{5},3,4$ & $\Sigma$INT & no & $0$ & $1/2$ & $11/1296$ & $55/1296$ \\
7 & 6 & $1^{4},2^{2},4$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/108$ & $5/108$ \\
7 & 6 & $1^{4},2,3^{2}$ & $\Sigma$INT & no & $0$ & $1/2$ & $11/648$ & $55/648$ \\
7 & 6 & $1^{3},2^{3},3$ & $\Sigma$INT & no & $0$ & $1/2$ & $11/432$ & $55/432$ \\
7 & 6 & $1^{2},2^{5}$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/24$ & $5/24$ \\
7 & 10 & $2,3^{6}$ & $\Sigma$INT & yes & $1/10$ & $9/20$ & $293/5000$ & $293/1000$ \\
7 & 12 & $2^{5},7^{2}$ & $\Sigma$INT & yes & $1/12$ & $11/24$ & $115/10368$ & $575/10368$ \\
8 & 4 & $1^{8}$ & INT & no & $0$ & $1/2$ & $5/128$ & $-15/64$ \\
8 & 6 & $1^{7},5$ & $\Sigma$INT & no & $0$ & $1/2$ & $1/7776$ & $-1/1296$ \\
8 & 6 & $1^{6},2,4$ & $\Sigma$INT & no & $0$ & $1/2$ & $13/3888$ & $-13/648$ \\
8 & 6 & $1^{6},3^{2}$ & $\Sigma$INT & no & $0$ & $1/2$ & $11/1296$ & $-11/216$ \\
8 & 6 & $1^{5},2^{2},3$ & $\Sigma$INT & no & $0$ & $1/2$ & $91/7776$ & $-91/1296$ \\
8 & 6 & $1^{4},2^{4}$ & $\Sigma$INT & no & $0$ & $1/2$ & $13/648$ & $-13/108$ \\
9 & 6 & $1^{8},4$ & $\Sigma$INT & no & $0$ & $1/2$ & $7/5832$ & $49/5832$ \\
9 & 6 & $1^{7},2,3$ & $\Sigma$INT & no & $0$ & $1/2$ & $301/46656$ & $2107/46656$ \\
9 & 6 & $1^{6},2^{3}$ & $\Sigma$INT & no & $0$ & $1/2$ & $91/7776$ & $637/7776$ \\
10 & 6 & $1^{9},3$ & $\Sigma$INT & no & $0$ & $1/2$ & $119/31104$ & $-119/3888$ \\
10 & 6 & $1^{8},2^{2}$ & $\Sigma$INT & no & $0$ & $1/2$ & $287/34992$ & $-287/4374$ \\
11 & 6 & $1^{10},2$ & $\Sigma$INT & no & $0$ & $1/2$ & $5663/839808$ & $5663/93312$ \\
12 & 6 & $1^{12}$ & $\Sigma$INT & no & $0$ & $1/2$ & $5663/839808$ & $-28315/419904$ \\
\end{longtable}
}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\begingroup\raggedright

\endgroup

\end{document}